\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}
\newcommand{\Qlbar}{\overline{\QQ}_\ell}
\newcommand{\Fl}{\FF_\ell}
\newcommand{\Flbar}{\overline{\FF}_\ell}
\newcommand{\GQ}{G_{\QQ}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}

\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\tr}{\mathrm{tr}}

\newcommand{\disc}{\mathrm{disc}}

\newcommand{\rk}{\mathrm{rk}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\CH}{\mathrm{CH}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\lift}{\mathcal{A}_*}
\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\begin{document}

\title[Symplectic lattices and integral cycles]{Integral symplectic tensors for arbitrary elementary divisors and cycles on powers of a reciprocal threefold}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\dedicatory{Research manuscript}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Integral symplectic tensors for arbitrary elementary divisors and cycles on powers of a reciprocal threefold}}
\date{1 January 2027}
\begin{abstract}
We give a basis and an exact index for the integral invariant tensors of a symplectic lattice with arbitrary elementary divisors over $\Zl$. The index is a weighted sum of tableau multiplicities. For the middle lattice of a reciprocal threefold we compute the defect at two and prove integral generation in all tensor degrees, including the gluing between two orthogonal factors. Over the field splitting the boundary the resulting two-adic cycles generate all Tate classes on every power. Transfer gives a bound of eight over the rationals. At odd primes we treat all blocks of full monodromy.
\end{abstract}
\maketitle
\tableofcontents
\section{Main results}\label{sec:main}

The inverse of a symplectic form can have denominators even on a free
lattice. Products of such inverses span all rational invariants, but their
integral linear span can be strictly larger than the lattice cut out by
the original tensor power. We compute the defect by keeping track of the
weights of standard Pfaffian monomials. The index in \cref{eq:thmE}
is intrinsic and makes no reference to the threefold. We specify the
geometric example first to fix the notation for the applications.
\subsection{Setting and standing facts}\label{ss:setting}
The objects and the facts quoted from the earlier papers of the series are fixed here. Let
\begin{equation}\label{eq:lift}
 \lift=\bigl((a_i,b_i)\bigr)_{1\le i\le4}=\bigl((1,2),\ (1,-9),\ (1,\tfrac79),\ (\tfrac17,-\tfrac12)\bigr),
 \qquad A_i=a_ib_i,\qquad \prod_{i=1}^4A_i=1 ,
\end{equation}
and $f_i(z)=(1-a_iz)(1-b_iz)$. Let $X$ be the smooth projective toric threefold of~\cite[Section~4]{SevenVIII}, a
small resolution of the closure in $(\mathbb P^1)^4$ of the torus $z_1z_2z_3z_4=1$, and let $Y\to X$ be the
smooth projective cover with group $\Gamma_0=\{\pm1\}^4$ constructed there, given over the torus by the four
equations $y_i^2=f_i(z_i)$; it is defined over $\QQ$. Let $\chi\colon\Gamma_0\to\{\pm1\}$ be the product of the
four coordinates and $e_\chi=\frac1{16}\sum_{\sigma\in\Gamma_0}\chi(\sigma)\sigma^*$. The quotient of $Y$ by the
kernel of $\chi$ is the double cover $w^2=f_1(z_1)f_2(z_2)f_3(z_3)f_4(z_4)$ of $X$. In the coordinates
$z_i=x_{i+1}/x_i$ on $\mathbb P^3$, the indices being read modulo four, one has
$\prod_if_i(z_i)=(x_1x_2x_3x_4)^{-2}\prod_i(x_i-a_ix_{i+1})(x_i-b_ix_{i+1})$, so this double cover is birational
to the double octic
\[
 w^2=\prod_{i=1}^4(x_i-a_ix_{i+1})(x_i-b_ix_{i+1}),
\]
which is called \emph{reciprocal} because $\prod_iA_i=1$~\cite{SevenX}. The following facts are used.
\begin{enumerate}[label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)},leftmargin=11mm]
\item\label{F1} \emph{The involution and the two factors}~\cite[Section~3 and Theorems~3.1, 5.1, 6.1]{SevenX}.
 Since $f_i(1/(A_iz))=f_i(z)/(A_iz^2)$, the map $z_i\mapsto1/(A_iz_i)$ preserves the torus and the branch
 locus. It extends to $X$ and lifts to an automorphism $J$ of $Y$ with $J^2=\id$, defined over
 $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$ by $y_i\mapsto y_i/(\gamma_iz_i)$, where $\gamma_i^2=A_i$ and
 $\gamma_1\gamma_2\gamma_3\gamma_4=1$; it commutes with $\Gamma_0$, and its conjugate by an element of
 $\Gal(K/\QQ)$ is $J\circ\sigma$ with $\sigma\in\Gamma_0$, $\chi(\sigma)=1$. The operators
 $e_\pm=\frac12e_\chi(1\pm J^*)$ are therefore orthogonal idempotent correspondences of $Y$ defined over $\QQ$,
 with coefficients in $\ZZ[\frac12]$, and for every prime $\ell$
 \[
  W_\ell:=e_-H^3_{\et}(Y_{\Qbar},\Ql),\qquad U_\ell:=e_+H^3_{\et}(Y_{\Qbar},\Ql)\cong H^1_{\et}(E_{\Qbar},\Ql)(-1)
 \]
 have dimensions $10$ and $2$, where $E\colon y^2=\tfrac{10}{7}\,x(x-1)(x-\tfrac{35}{3})$.
\item\label{F2} \emph{Concentration and Hodge numbers}~\cite[Proposition~4.2]{SevenVIII},
 \cite[Theorem~3.1]{SevenX}. The projector $e_\chi$ is zero on $H^k(Y)$ for $k\ne3$. The Hodge structure
 $e_-H^3(Y(\CC),\QQ)$ has Hodge numbers $h^{3,0}=h^{0,3}=1$, $h^{2,1}=h^{1,2}=4$.
\item\label{F3} \emph{Pairing.} The cup product restricts to a perfect alternating pairing
 $W_\ell\times W_\ell\to\Ql(-3)$, equivariant for $\GQ=\Gal(\Qbar/\QQ)$, and $W_\ell$, $U_\ell$ are orthogonal;
 this follows from \ref{F1}, because automorphisms preserve the cup product (\cref{lem:lat-MWU}).
\item\label{F4} \emph{Good reduction and traces}~\cite[Theorem~A and Proposition~7.1]{SevenIX},
 \cite[Section~4, Theorem~5.1 and Proposition~7.1]{SevenX}. For a prime $p\notin S_0=\{2,3,5,7\}$ the reductions of the rows
 satisfy $a_ib_i\not\equiv0$, $a_i\not\equiv b_i$ and $s_1s_2s_3s_4\not\equiv1$ for all choices
 $s_i\in\{a_i,b_i\}$; under these conditions the construction of $Y$, with the action of $\Gamma_0$, gives a
 smooth projective scheme over $\ZZ_{(p)}$. Here $J$ itself is taken
 after adjoining the $\gamma_i$, a finite \'etale extension at these
 primes since $2$ and the $A_i$ are units. On the two charts of a row
 inversion exchanges $y_i$ and $y_i/z_i$ up to units. On the base
 it interchanges zero and infinity and preserves the resolving fan.
 The sign computation in \ref{F1} descends $e_\chi J^*$ and hence
 both rational projectors to the original base. For $p\notin S_0$, $\ell\ne p$ and $q=p^r$ with $r\ge1$, put
 $a_q(E)=q+1-\#E(\FF_q)$. Then
 \begin{equation}\label{eq:traces}
  \Tr(F_p^r\mid W_\ell)=\tfrac12(D_q-C_q),\qquad \Tr(F_p^r\mid U_\ell)=-\tfrac12(C_q+D_q)=q\,a_q(E),
 \end{equation}
 where $F_p$ is a geometric Frobenius element, $C_q$ is the compact sum of~\cite[Theorem~A and Proposition~7.1]{SevenIX} and
 $D_q$ its twisted analogue~\cite[Section~4]{SevenX}; both are recalled in \cref{ss:data}. The twisted trace identity is proved in \cref{lem:twisted}.
 The untwisted formula of \cite[Proposition~7.1]{SevenIX} also
 holds with $\QQ_2$ coefficients at these odd $p$. Indeed $16e_\chi$
 is a signed sum of graphs. Compose each with the $q$-power Frobenius
 and apply the Lefschetz trace formula. The alternating traces are
 intersection numbers independent of the auxiliary prime. By \ref{F2}
 their signed sum is $-16$ times the middle trace, and we can divide
 in $\QQ_2$.
\end{enumerate}
The open part of $Y$ is geometrically irreducible. Indeed for
each $i$ the valuation along $z_i=1/a_i$ on the three-dimensional
torus is odd on $f_i$ and zero on the other $f_j$, so their square
classes are independent even over $\Qbar$. The four square roots
therefore generate a field of degree $16$ over the function field
of this torus. Its smooth projective model is geometrically
irreducible as well.
These facts are the geometric input for the application below and imply \cref{hyp:lat-geom}. From them and the general
theory one obtains the following properties, which are all that the arguments of
\cref{sec:data,sec:structure} use; the references are given in
\cref{ss:general}.
\begin{enumerate}[label=\textup{(P\arabic*)},ref=\textup{(P\arabic*)},leftmargin=11mm]
\item\label{P1} For $p\notin S_0$ and $\ell\ne p$, $W_\ell$ is unramified at $p$ and
 $P_p(X)=\det(X-F_p\mid W_\ell)\in\ZZ[X]$ does not depend on $\ell$; its roots have complex absolute value
 $p^{3/2}$. The same polynomial is the characteristic polynomial of the crystalline Frobenius on
 $D_{\cris}(W_p)$.
\item\label{P2} $\GQ$ acts on $W_\ell$ through $\GSp(W_\ell)$ with multiplier $\chi_\ell^{-3}$, where
 $\chi_\ell$ is the cyclotomic character; $F_p$ has multiplier $p^3$, and
 \begin{equation}\label{eq:Rp}
  P_p(X)=X^5\,R_p\bigl(X+p^3/X\bigr),\qquad R_p\in\ZZ[Y]\ \text{monic of degree }5 .
 \end{equation}
\item\label{P3} $W_\ell$ is de~Rham at $\ell$ with Hodge--Tate weights (giving $\Ql(1)$ weight $-1$) $0,1,1,1,1,2,2,2,2,3$; in particular
 $\dim_{\Ql}\operatorname{gr}^0D_{\dR}(W_\ell)=1$. For $\ell\notin S_0$ it is crystalline.
\end{enumerate}
Write $\rho_\ell$ for the action of $\GQ$ on $W_\ell$,
$\mu$ for the symplectic multiplier and $w_r(p)=\Tr(F_p^r\mid W_\ell)$
for $p\notin S_0$, $p\ne\ell$. We abbreviate this trace to $w_r$
when $p$ is fixed. The \emph{algebraic monodromy group} $G_\ell$
is the Zariski closure of $\rho_\ell(\GQ)$ in $\GSp(W_\ell)$.
Group equalities in terms of absolutely irreducible summands are
understood after scalar extension to $\Qlbar$.
The Frobenius polynomials $P_p$ were computed for the ten primes $11\le p\le43$ (\cref{tab:frob}).

\subsection{Integral invariant tensors}\label{ss:thmE}
We write $h_\ell$ for the number of irreducible constituents of
$W_\ell\otimes\Qlbar$ counted with multiplicity. Thus $h_\ell=1$
is equivalent to $G_\ell=\GSp_{10}$ by \cref{thm:A}. A Tate class
means a tensor fixed by an open Galois subgroup after twisting by
half its weight. We suppress twists in underlying lattices.
For a prime $\ell$ with $h_\ell=1$, \cref{thm:B} and the first fundamental theorem of invariant theory
show that the Tate classes in the mixed tensor powers of $W_\ell$ and $U_\ell$ are the linear combinations of
products of the two inverse pairings $P_W$, $P_U$. Here the inverse pairing of a symplectic space is the tensor
$\sum_i(x_i\otimes y_i-y_i\otimes x_i)$ in a symplectic basis
with $\langle x_i,y_j\rangle=\delta_{ij}$. The following theorem
gives the integral refinement. Let
$H_\ell=H^3_{\et}(Y_{\Qbar},\Zl)/\text{torsion}$, $M_W=H_\ell\cap W_\ell$, $M_U=H_\ell\cap U_\ell$, and for
$a=2r_W$, $b=2r_U$ let $L^{a,b}$ be the $\Zl$-span of the products of $r_W$ factors $P_W$ and $r_U$ factors
$P_U$ placed in the slots of $W_\ell^{\otimes a}\otimes U_\ell^{\otimes b}$, and
$\Lambda^{a,b}=(M_W^{\otimes a}\otimes M_U^{\otimes b})\cap(W_\ell^{\otimes a}\otimes U_\ell^{\otimes b})^{\Sp(W_\ell)\times\SL(U_\ell)}$.

For the general lattice below, $r\ge0$ and $g\ge1$. A matching is a
partition into pairs. Write each pair in increasing order when inserting
the inverse pairing. Arcs $(i,j)$ and $(k,l)$ are nested if
$i<k<l<j$ or $k<i<j<l$. A partition $\mu\vdash r$ is a weakly
decreasing list of nonnegative parts of sum $r$, padded by zeros.
A standard Young tableau numbers the boxes of the diagram bijectively
from one to its size in increasing order along each row and column.
The empty tableau counts once. The symbol $\mu$ for a partition is
local to the tableau formulas. Invariants for $M$ are taken under the
symplectic group of its rationalisation.

\begin{maintheorem}[Integral tensors]\label{thm:E}
\begin{enumerate}
\item \textup{(General lattices.)} Let $M$ be a free $\Zl$-module of rank $2g$ with a nondegenerate alternating
 form with elementary divisors $\ell^{k_1}\mid\dots\mid\ell^{k_g}$, $\ell$ any prime. The products $P_N$ of
 inverse pairings indexed by the matchings $N$ of $\{1,\dots,2r\}$ without $g+1$ mutually nested arcs form a
 $\Zl$-basis of the $\Zl$-span $L_r$ of products from \emph{all} matchings; the lattice $\Lambda_r$ of invariant tensors lying in
 $M^{\otimes2r}$ is contained in $L_r$, and
 \begin{equation}\label{eq:thmE}
  \boxed{\;v_\ell\bigl[L_r:\Lambda_r\bigr]=\sum_{i=1}^gk_{g+1-i}\,B_i(g,r),\qquad
  B_i(g,r)=\sum_{\mu\vdash r,\ \mu_{g+1}=0}\mu_i\,f^{(\mu_1,\mu_1,\mu_2,\mu_2,\dots)},\;}
 \end{equation}
 where $f^\lambda$ counts standard tableaux of shape $\lambda$ and
 $v_\ell$ is normalised by $v_\ell(\ell)=1$. If the form is perfect,
 $\Lambda_r=L_r$.
\item \textup{(Odd primes.)} For odd $\ell$ the forms on $M_W$ and $M_U$ are perfect, $\Lambda^{a,b}=L^{a,b}$
 is a direct summand of the cohomology of $Y^{a+b}$ modulo torsion, and it is spanned by classes of algebraic
 cycles defined over $\QQ$ with coefficients in $\Zl$. If $h_\ell=1$, then $\Lambda^{a,b}(\tfrac32(a+b))$ is the
 module of all Tate classes in the block, and there is no nonzero Tate class in a block with $a$ or $b$ odd.
\item \textup{(The prime $2$.)} For $\ell=2$ let $2^{k^W_1}\mid\dots\mid2^{k^W_5}$ and $2^{k^U}$ be the
 elementary divisors of the forms on $M_W$ and $M_U$; then $(k^W_1,\ldots,k^W_5;k^U)=(0,0,0,0,1;1)$. Then, with $n(g,r)$ the rank of $L_r$,
 \[
  v_2\bigl[L^{a,b}:\Lambda^{a,b}\bigr]=n(1,r_U)\sum_{i=1}^5k^W_{6-i}\,B_i(5,r_W)+n(5,r_W)\,n(1,r_U)\,r_U\,k^U ,
 \]
 and $8\Lambda^{a,b}$ consists of classes of algebraic cycles over $\QQ$ with coefficients
 in $\ZZ_2$ after the indicated Tate twist. Over $K$ no multiple is needed.
\item \textup{(All powers.)} For \eqref{eq:lift}, on every $Y^m$ and in every
 codimension the $2$-adic integral cycle map over $K$ is onto the classes
 fixed by an open Galois subgroup. Over $\QQ$ its cokernel on Galois invariants
 is killed by eight. At odd primes with $h_\ell=1$ it is zero.
\end{enumerate}
\end{maintheorem}

The precise statements are \cref{thm:lat-basis,thm:lat-index,thm:lat-odd} and
\cref{prop:lat-two,thm:boundary,cor:descent-eight,thm:allpairs,cor:glued-basis,cor:allpowers}. Exact algebraicity over $\QQ$
without the descent factor at two remains open.
For the bound by four, \cref{thm:quarticprojection} reduces the search
for a sufficient correspondence to a condition on its middle action.
One may allow any action on the even cohomology. Constructing such a
correspondence for \eqref{eq:lift} remains an open problem.

\emph{Integral invariant theory.} Over a field the invariants of the symplectic group in tensor space are
described by Weyl~\cite{Weyl} and, in every characteristic, by Dipper, Doty and Hu~\cite{DipperDotyHu}. For a
perfect form the equality $\Lambda_r=L_r$ follows from their theorem by reduction modulo $\ell$
(\cref{prop:lat-nakayama}). For saturation by triangular minors in a related geometric
problem, see also the treatment of mirror quintics in
\cite[Section~3]{Mirror}. The point here is to allow an imperfect
alternating form on the original lattice. We have not found in
the literature the basis of the saturated lattice and the
index~\eqref{eq:thmE} for a symplectic lattice with arbitrary elementary divisors.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[font=\footnotesize,box/.style={draw=black!65,rounded corners=2pt,inner sep=4pt,align=center,text width=39mm,minimum height=13mm},e/.style={-{Stealth[length=4pt]},black!75}]
\node[box,dashed,draw=citeblue] (x0) at (0,0.0) {Invariant theory\\\cite{Weyl,DipperDotyHu}};
\node[box] (x1) at (5,0.0) {Pfaffians and triangular\\coordinates, \cref{ss:lat-height}};
\node[box,very thick,fill=black!5] (x2) at (10,0.0) {Integral basis and index\\\cref{thm:lat-index}};
\node[box,dashed,draw=citeblue] (x3) at (0,-1.9) {Cover and involution\\\cite{SevenVIII,SevenX}};
\node[box] (x4) at (5,-1.9) {Boundary lattice and glue\\\cref{thm:boundary,thm:glued}};
\node[box,very thick,fill=black!5] (x5) at (10,-1.9) {All tensor degrees\\\cref{thm:allpairs,cor:allpowers}};

\draw[e](x0)--(x1);\draw[e](x1)--(x2);
\draw[e](x3)--(x4);\draw[e](x4)--(x5);
\end{tikzpicture}
\end{center}
Dashed boxes record inputs. The shaded boxes give the conclusions.

The coefficient argument in \cref{ss:lat-standard} uses only the alternating form.
The geometry enters in the second application, where one must pass from
separate symplectic blocks to their overlattice. The monodromy input
for the example is proved below using the two translated Newton polygons.
\section{Geometric and arithmetic inputs}
\subsection{The structure of the monodromy groups}\label{ss:thmA}
The first result holds for every coefficient prime and involves no hypothesis.

\begin{theorem}[Structure at every prime]\label{thm:A}
Let $\ell$ be a prime.
\begin{enumerate}
\item The representation $W_\ell$ of $\GQ$ is semisimple.
\item There are an integer $h_\ell\ge1$, integers $g_1,\dots,g_{h_\ell}\ge1$ with $g_1+\dots+g_{h_\ell}=5$, and
 an orthogonal decomposition into absolutely irreducible, pairwise non-isomorphic subrepresentations
 \begin{equation}\label{eq:thmA}
 \begin{gathered}
  W_\ell\otimes\Qlbar=\bigoplus_{i=1}^{h_\ell}D_i,\qquad\dim D_i=2g_i,\\
  \boxed{\;G_\ell=\Bigl\{(A_i)\in\prod_{i=1}^{h_\ell}\GSp(D_i)\ :\ \mu(A_1)=\dots=\mu(A_{h_\ell})\Bigr\}.\;}
 \end{gathered}
 \end{equation}
 In particular $G_\ell$ is connected, and $G_\ell=\GSp_{10}$ if and only if $h_\ell=1$, if and only if $W_\ell$
 is irreducible over $\Ql$.
\end{enumerate}
\end{theorem}

\section{Frobenius polynomials and Frobenius tori}\label{sec:data}

The properties \ref{P1}, \ref{P2}, \ref{P3} are derived from the standing facts; the ten Frobenius
polynomials are listed with the checks they were subjected to; and their Galois groups are determined, which
gives Frobenius tori of maximal rank.

\subsection{General facts}\label{ss:general}
The three properties follow from standard theorems.

\emph{Proof of \ref{P1}.} Let $p\notin S_0$ and let $Y_p$ be the reduction modulo $p$ of the smooth projective
model of \ref{F4}. For $\ell\ne p$, smooth and proper base change shows that $H^k_{\et}(Y_{\Qbar},\Ql)$ is
unramified at $p$ and isomorphic, compatibly with $\Gamma_0$, with $J$ and with Frobenius, to
$H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)$. The correspondence $e_-=e_-e_\chi$ is zero on $H^k$ for $k\ne3$ by
\ref{F2}, so by the Lefschetz trace formula for correspondences
\[
 \Tr(F_p^r\mid W_\ell)=-\sum_k(-1)^k\Tr\bigl(F_p^r\circ e_-\mid H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)\bigr)
\]
is, up to the factor $-\frac1{32}$, the intersection number on $Y_p\times Y_p$ of the graph of the $r$-th power
of the Frobenius endomorphism with the transpose of the cycle $E_-$ of \cref{lem:lat-cycle}: a rational number
independent of $\ell$. Hence $P_p\in\QQ[X]$ does not depend on $\ell$. Its roots are eigenvalues of $F_p$ on
$H^3$ of a smooth projective variety over $\FF_p$, so they are algebraic integers of absolute value $p^{3/2}$
by Deligne~\cite{DeligneWeilII}, and $P_p\in\ZZ[X]$.

For the crystalline statement, recall that the crystalline cohomology of $Y_p$ is a Weil cohomology with a
Lefschetz trace formula, and that the K\"unneth projectors $\pi_k$ of $Y_p$ are algebraic, by Katz and
Messing~\cite[Theorem~2]{KatzMessing}. The trace of the idempotent induced by $e_-\circ\pi_k$ on $H^k_{\cris}$ is
$(-1)^k$ times an intersection number, hence equal to the trace of $e_-$ on $H^k_{\et}$, which is zero for
$k\ne3$; an idempotent of trace zero is zero. So $e_-$ vanishes on $H^k_{\cris}$ for $k\ne3$, and the Lefschetz
formula expresses the traces of the powers of the Frobenius endomorphism on $e_-H^3_{\cris}$ by the same
intersection numbers as above. By the crystalline comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $D_{\cris}(W_p)=e_-H^3_{\cris}(Y_p)\otimes\QQ$, with its Frobenius. Hence $P_p$ is the
characteristic polynomial of the crystalline Frobenius on $D_{\cris}(W_p)$.

\emph{Proof of \ref{P2}.} The cup product is $\GQ$-equivariant with values in $\Ql(-3)$, on which $\GQ$ acts by
$\chi_\ell^{-3}$ and $F_p$ by $p^3$. For $A\in\GSp_{10}$ with multiplier $m$, the top exterior
power of the alternating form, taken as the fifth wedge power, gives
$\det A=m^5$. The defining matrix identity conjugates $A$ to
$m\,{}^t A^{-1}$. Hence the eigenvalues of $A$ are permuted
by $\alpha\mapsto m/\alpha$, so $\det(X-A)=\sum_{i=0}^{10}c_iX^{10-i}$ satisfies $c_{10-i}=m^{5-i}c_i$ and
\[
 X^{-5}\det(X-A)=c_5+\sum_{i=0}^4c_i\Bigl(X^{5-i}+\bigl(\tfrac mX\bigr)^{5-i}\Bigr).
\]
Since $X^k+(m/X)^k$ is a monic polynomial of degree $k$ in $Y=X+m/X$ with coefficients in $\ZZ[m]$, this
is $R(Y)$ for a monic quintic $R$ with coefficients in $\ZZ[m,c_1,\dots,c_5]$. With $A=\rho_\ell(F_p)$ and
$m=p^3$ this is~\eqref{eq:Rp}.

\emph{Proof of \ref{P3}.} By the de~Rham comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $W_\ell$ is de~Rham at $\ell$ and $D_{\dR}(W_\ell)=e_-H^3_{\dR}(Y/\QQ)\otimes\Ql$ with its Hodge
filtration, whose graded pieces have the dimensions $1,4,4,1$ given by \ref{F2}. For $\ell\notin S_0$ the
variety $Y$ has good reduction at $\ell$ by \ref{F4}, and $W_\ell$ is crystalline. \qed

\subsection{The ten polynomials}\label{ss:data}
For $q=p^r$ let $\eta_q$ be the quadratic character of $\FF_q^\times$ extended by zero, $f_i(z)=(1-a_iz)(1-b_iz)$,
$\varepsilon_i=\eta_q(A_i)$, $e_k$ the elementary symmetric functions of $\varepsilon_1,\dots,\varepsilon_4$, and
\[
 T_q=\sum_{\substack{z\in(\FF_q^\times)^4\\ z_1z_2z_3z_4=1}}\prod_{i=1}^4\eta_q\bigl(f_i(z_i)\bigr),\qquad
 C_q=T_q+e_1+(q+1)e_2+e_3 .
\]
The sum $D_q$ is the analogue of $T_q$ on the norm-one torus: the $z_i$ run through the elements of
$\FF_{q^2}^\times$ with $z_i^{q+1}=1/A_i$ and $z_1z_2z_3z_4=1$, and the character is $\eta_q$ of the values
$A_i\Tr_{\FF_{q^2}/\FF_q}(z_i)-a_i-b_i\in\FF_q$~\cite[Section~4]{SevenX}. Both sums are fourfold convolutions on
cyclic groups, of orders $q-1$ and $q+1$, and were evaluated for $r\le5$ and $11\le p\le43$
by the programs in \cref{sec:code}. For an exact route it suffices to compute
$T_q$ and $a_q(E)$ and use $w_r=-C_q-q a_q(E)$. The traces~\eqref{eq:traces} for $r\le5$ determine $P_p$ by Newton's
identities and the functional equation.

\begin{lemma}[Twisted trace by fixed points]\label{lem:twisted}
At every odd good reduction and for all extensions of size $q$,
$\Tr(F_q J^*\mid e_\chi H^3)=-D_q$. In $d$ reciprocal rows the alternating
trace on the product-character part is the analogous twisted sum. When that
part is concentrated in the middle its trace has sign $(-1)^{d-1}$.
\end{lemma}
\begin{proof}
Here $F_q=F_p^r$. For the version with $d$ rows use the same product
constraint, $d$ square roots with product of the $\gamma_i$ equal to one,
and the product character on $\{\pm1\}^d$. We assume the same smooth
projective construction with $J$ acting by inversion on the base coordinates.
On geometric points compose the $q$-power endomorphism with $J$ and then
$\sigma\in\Gamma_0$. The trace formula applies over the algebraic closure
even when $J$ is not rational over the base field. All fixed points are simple
because the differential of Frobenius is zero. There are none on the boundary,
since a zero in any row is sent to a pole and conversely. On the torus the
fixed base coordinates satisfy $z_i^{q+1}=1/A_i$ and $\prod z_i=1$.
In particular they are in $\FF_{q^2}$.
If some $y_i=0$, the two choices of $\sigma_i$ cancel in the signed sum.
Otherwise each of the $2^d$ lifts has exactly one choice of signs, since
\[
 \sigma_i=\gamma_i z_i y_i^{q-1},\qquad
 (\gamma_i z_i y_i^{q-1})^2=A_i z_i^2 f_i(z_i^q)/f_i(z_i)=1 .
\]
In fact the fixed-point equation gives $\sigma_i=\gamma_i z_i^q y_i^{1-q}$,
the reciprocal of the displayed sign since $A_i z_i^{q+1}=1$.
The product is $(\prod y_i)^{q-1}$, independent of the lift. Now
$f_i(z_i)/z_i=A_i(z_i+z_i^q)-a_i-b_i$ is rational over $\FF_q$ and
$\prod_i f_i(z_i)=\prod_i(f_i(z_i)/z_i)$. Hence the product of signs equals
the quadratic character in $D_q$. Dividing the weighted count by $2^d$ gives
the alternating trace, by cyclic invariance of trace and the definition of
$e_\chi$. Apply \ref{F2} in four rows. Together with the untwisted identity
of \cite[Proposition~7.1]{SevenIX} this proves the two projector formulas
in \eqref{eq:traces} independently of the identification with $E$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrl@{}}
\toprule
$p$ & $w_1(p)$ & $a_p(E)$ & coefficients of $Y^4,Y^3,Y^2,Y,1$ in $R_p$\\
\midrule
$11$ & $-148$ & $4$ & $(148,\ 5\,280,\ -170\,368,\ -13\,970\,176,\ -224\,885\,760)$\\
$13$ & $-14$ & $2$ & $(14,\ -12\,792,\ -100\,048,\ 37\,436\,880,\ -114\,244\,000)$\\
$17$ & $-2$ & $6$ & $(2,\ -23\,256,\ 4\,624,\ 114\,846\,288,\ -1\,077\,086\,816)$\\
$19$ & $96$ & $0$ & $(-96,\ -20\,064,\ 1\,755\,904,\ 26\,338\,560,\ -2\,668\,974\,080)$\\
$23$ & $-168$ & $8$ & $(168,\ -41\,952,\ -7\,583\,744,\ -65\,409\,792,\ 10\,889\,172\,992)$\\
$29$ & $-150$ & $10$ & $(150,\ -66\,584,\ -9\,109\,712,\ 655\,966\,544,\ 61\,176\,977\,376)$\\
$31$ & $232$ & $-8$ & $(-232,\ -117\,056,\ 24\,109\,568,\ 1\,464\,287\,232,\ -121\,047\,744\,512)$\\
$37$ & $146$ & $2$ & $(-146,\ -222\,296,\ 30\,818\,928,\ 6\,231\,534\,672,\ 199\,290\,784\,096)$\\
$41$ & $6$ & $-2$ & $(-6,\ -279\,128,\ 779\,984,\ 14\,270\,506\,576,\ -281\,310\,159\,072)$\\
$43$ & $264$ & $-8$ & $(-264,\ -360\,512,\ 79\,048\,448,\ 31\,263\,424\,512,\ -5\,881\,431\,736\,320)$\\
\bottomrule
\end{tabular}
\caption{The Frobenius quintics $R_p$ of the fibre $\lift$, with $P_p(X)=X^5R_p(X+p^3/X)$,
$w_1(p)=\Tr(F_p\mid W_\ell)$, and the trace $a_p(E)$ of the elliptic factor.}\label{tab:frob}
\end{table}

\begin{computation}\label{comp:frob}
For the ten primes $11\le p\le43$ and $r\le5$: (a) the two direct sums were compared to an integer
convolution calculation through $p=31$. The direct floating-point calculations are
consistency checks. For the larger primes the integer route uses only $T_q$ and
the elliptic recurrence, avoiding any rounding assumption on $D_q$. (b) the second identity
of~\eqref{eq:traces} holds, with $a_q(E)$ obtained by counting points on $E$; (c) Newton's identities give
integers; (d) all ten roots of $P_p$ have absolute value $p^{3/2}$, verified exactly: the squarefree part of
$R_p$ has all its roots real and in the interval $|Y|\le2p^{3/2}$, by Sturm sequences; (e) the Newton polygon of
$P_p$ at $p$ is the Hodge polygon, with slopes $0,1^4,2^4,3$. Consequently the roots $\alpha+p^3/\alpha$ of
$R_p$ have $p$-adic valuations $0,1,1,1,1$; in particular $p\nmid w_1(p)$, and the coefficient of $Y^{5-i}$ in
$R_p$ is divisible by $p^{i-1}$ for $1\le i\le5$.
\end{computation}

\subsection{Galois groups}\label{ss:galois}
The Galois groups of the polynomials $P_p$ are certified by reductions modulo auxiliary primes.

\begin{lemma}\label{lem:WC5}
Let $m$ be a nonzero integer, $R\in\ZZ[Y]$ a monic quintic and $P(X)=X^5R(X+m/X)$. Assume that there are primes
$a,b,c_1,c_2$ such that
\begin{enumerate}
\item[\textup{(a)}] $R$ is irreducible modulo $a$;
\item[\textup{(b)}] $R$ modulo $b$ is the product of an irreducible quadratic and an irreducible cubic;
\item[\textup{(c)}] $P$ is irreducible modulo $c_1$;
\item[\textup{(d)}] $P$ modulo $c_2$ is squarefree with irreducible factors of degrees $3,3,4$ or $4,6$.
\end{enumerate}
Then the Galois group of $R$ over $\QQ$ is $S_5$, and the Galois group of $P$ is the group
$\mathcal W=(\ZZ/2)^5\rtimes S_5$, of order $3840$, of all permutations of the ten roots of $P$ that commute with
$\alpha\mapsto m/\alpha$.
\end{lemma}
\begin{proof}
By (c), $P$ is irreducible, hence separable. Its roots are $\alpha_i$ and $\alpha_i'=m/\alpha_i$, $1\le i\le5$,
where $x_i=\alpha_i+\alpha_i'$ are the roots of $R$. The Galois group $G$ of $P$ permutes the five pairs
$\{\alpha_i,\alpha_i'\}$, so $G\subset\mathcal W$; let $\pi\colon G\to S_5$ be the action on the pairs, which is
the action on the $x_i$, and $N=\ker\pi\subset(\ZZ/2)^5$, an element of $N$ being recorded by the set of pairs
whose two roots it exchanges.

By (a) and (b), $\pi(G)$ contains a $5$-cycle and an element of cycle type $(2,3)$, whose cube is a
transposition. A subgroup of $S_5$ containing a $5$-cycle and a transposition is $S_5$. Hence $\pi(G)=S_5$.

The subgroup $N$ is normalised by $G$, which acts on $(\ZZ/2)^5=\FF_2^5$ through $\pi(G)=S_5$ by permutation of
the coordinates; so $N$ is an $S_5$-stable subspace of $\FF_2^5$. Such a subspace is $0$, the line spanned by
$\mathbf 1=(1,1,1,1,1)$, the hyperplane $\{\sum v_i=0\}$, or $\FF_2^5$: if it contains a non-constant vector
$v$, say $v_i\ne v_j$, it contains $v+(ij)v=e_i+e_j$, hence all $e_k+e_l$, which span the hyperplane.

By (c) a Frobenius element $\varphi_1$ at $c_1$ acts on the roots as a $10$-cycle. Then $\pi(\varphi_1)$ is a
$5$-cycle, $\varphi_1^5\in N$, and $\varphi_1^5$ has no fixed point; so $\varphi_1^5$ exchanges the two roots of
every pair: $\mathbf 1\in N$. By (d) a Frobenius element $\varphi_2$ at $c_2$ has cycle type $(3,3,4)$ or $(4,6)$
on the roots. An orbit of length $k$ on the roots lies over an orbit of length $k$ or $k/2$ on the five pairs.
In the first case the two orbits of length $3$ lie over the same orbit of length $3$ on the pairs, and the orbit
of length $4$ over an orbit of length $2$, since the lengths on the pairs add up to $5$; in the second case the
orbit of length $6$ lies over one of length $3$ and the orbit of length $4$ over one of length $2$. In both
cases $\varphi_2^6$ is trivial on the pairs, fixes the six roots of the first kind, and acts on the four roots
of the orbit of length $4$ as $\varphi_2^2$, which exchanges the two roots of each of the two pairs. So $N$
contains a vector of weight $2$. A stable subspace containing $\mathbf 1$, of odd weight, and a vector of weight
two is $\FF_2^5$. Hence $N=(\ZZ/2)^5$ and $G=\mathcal W$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rcccclll@{}}
\toprule
$p$ & group & $a,\ b$ & $c_1,\ c_2$ & root$/p$ & $H_p\bmod p$ & over $\QQ_2$ & over $\QQ_3$\\
\midrule
$11$ & split & -- & -- & $4,-4,-4,-4$ & $(1,1,1,1)$ & $(1,1,1,1,1)$ & $(1,1,1,1,1)$\\
$13$ & $S_5$ & $3,\ 7$ & $3,\ 19$ & -- & $(4)$ & $(1,4)$ & $(5)$\\
$17$ & $S_5$ & $7,\ 5$ & $109,\ 107$ & -- & $(1,1,1,1)$ & $(2,3)$ & $(1,4)$\\
$19$ & $S_4$ & $3,\ 7$ & -- & $4$ & $(1,3)$ & $(1,1,1,2)$ & $(1,4)$\\
$23$ & $S_5$ & $5,\ 3$ & $31,\ 3$ & -- & $(4)$ & $(1,1,1,2)$ & $(2,3)$\\
$29$ & $S_4$ & $23,\ 3$ & -- & $-6$ & $(1,1,2)$ & $(1,1,3)$ & $(1,1,3)$\\
$31$ & $S_4$ & $3,\ 7$ & -- & $8$ & $(1,1,2)$ & $(1,2,2)$ & $(1,4)$\\
$37$ & $S_5$ & $7,\ 13$ & $7,\ 13$ & -- & $(1,3)$ & $(2,3)$ & $(1,4)$\\
$41$ & $S_4$ & $3,\ 7$ & -- & $6$ & $(1,1,1,1)$ & $(1,1,1,2)$ & $(1,4)$\\
$43$ & $S_5$ & $17,\ 29$ & $31,\ 47$ & -- & $(4)$ & $(2,3)$ & $(1,2,2)$\\
\bottomrule
\end{tabular}
\caption{For $p=11$: $R_{11}=(Y-44)(Y+44)^3(Y+60)$, and the column ``root$/p$'' lists the roots divisible by
$11$. For $p=13,17,23,37,43$: the Galois group of $R_p$ and the witnesses of \cref{lem:WC5}. For
$p=19,29,31,41$: $R_p=(Y-pc)\,g_p$ with $g_p$ a quartic of Galois group $S_4$, the witnesses being primes modulo
which $g_p$ is irreducible, resp.\ has factor degrees $(1,3)$, and the column ``root$/p$'' gives $c$. The last
three columns give the degrees of the irreducible factors of the slope-one quartic
$H_p(X)=p^{-4}R_p(pX)\bmod p$ over $\FF_p$ and of $R_p$ over $\QQ_2$ and $\QQ_3$.}\label{tab:gal}
\end{table}

\begin{computation}\label{comp:galois}
\textup{(1)} For $p\in\{13,17,23,37,43\}$ the hypotheses of \cref{lem:WC5} hold with the primes of
\cref{tab:gal}; hence $R_p$ has Galois group $S_5$ and $P_p$ has Galois group $\mathcal W$.
\textup{(2)} For $p\in\{19,29,31,41\}$, $R_p=(Y-pc)g_p$ with $c=4,-6,8,6$, and $g_p$ has Galois group $S_4$: it
is irreducible modulo one prime and has factor degrees $(1,3)$ modulo another, and a subgroup of $S_4$
containing a $4$-cycle and a $3$-cycle is $S_4$.
\textup{(3)} The squarefree parts of the discriminants of the nine polynomials $R_p$ ($p=13,17,23,37,43$) and
$g_p$ ($p=19,29,31,41$) are multiplicatively independent modulo squares. Consequently the nine splitting
fields are linearly disjoint over $\QQ$: every nontrivial quotient of $S_5$ or $S_4$ has a quotient of order
two, so a nontrivial intersection of one splitting field with the compositum of the others would contain its
quadratic subfield $\QQ(\sqrt{\disc})$, and the quadratic subfields of the compositum of linearly disjoint
fields with groups $S_5$ or $S_4$ are generated by products of the square roots of their discriminants.
\textup{(4)} $P_{13}$ is irreducible modulo $3$, and
$P_{11}=(X^2+60X+11^3)(X^2-44X+11^3)(X^2+44X+11^3)^3$.
\end{computation}

\subsection{Frobenius tori}\label{ss:tori}
The Galois groups give the multiplicative independence of the Frobenius eigenvalues.

\begin{proposition}[Tori of rank six]\label{prop:torus}
Let $p\in\{13,17,23,37,43\}$ and let $\alpha_i$, $p^3/\alpha_i$ $(1\le i\le5)$ be the roots of $P_p$.
\begin{enumerate}
\item The numbers $\beta_i=\alpha_i^2/p^3$ $(1\le i\le5)$ and $p$ are multiplicatively independent.
\item For every $n\ge1$ the $n$-th powers of the ten roots of $P_p$ are distinct.
\item For every prime $\ell\ne p$ the identity component of the Zariski closure of
 $\{\rho_\ell(F_p)^n:n\in\ZZ\}$ is a maximal torus of $\GSp(W_\ell)$.
\end{enumerate}
Consequently, for every prime $\ell$, the group $G_\ell^\circ$ contains a maximal torus $T_\ell$ of
$\GSp(W_\ell)$; the ten weights of $T_\ell$ on $W_\ell\otimes\Qlbar$ are distinct.
\end{proposition}
\begin{proof}
(1) Let $\Lambda=\{m\in\ZZ^5:\prod_i\beta_i^{m_i}\text{ is a root of unity}\}$. An element of the Galois group
$\mathcal W$ of $P_p$ maps $\beta_i$ to $\beta_j^{\pm1}$, and all signed permutations occur
(\cref{comp:galois}); so $\Lambda$ is stable under signed permutations. If $m\in\Lambda$ and $m_1\ne0$,
changing the sign of the first coordinate and subtracting gives $2m_1e_1\in\Lambda$: $\beta_1$ is a root of
unity, so $|\alpha_1|_v^2=|p^3|_v$ for every absolute value $v$ of $\Qbar$. Applying this to a place above $p$
and to all conjugates of $\alpha_1$, which are all the roots of the irreducible polynomial $P_p$, every root of
$P_p$ has $p$-adic valuation $\frac32$, and $p$ divides $w_1(p)$. This contradicts \cref{comp:frob}(e). Hence
$\Lambda=0$. If $p^a\prod\beta_i^{m_i}$ is a root of unity, taking complex absolute values, where
$|\beta_i|=1$, gives $a=0$, and then $m=0$.

(2) An equality $\alpha_i^n=\alpha_j^n$ with $i\ne j$, $\alpha_i^n=(p^3/\alpha_j)^n$, or
$\alpha_i^n=(p^3/\alpha_i)^n$ gives $(\beta_i\beta_j^{-1})^n=1$, $(\beta_i\beta_j)^n=1$ or $\beta_i^n=1$,
against~(1).

(3) By~(2), $\rho_\ell(F_p)$ has ten distinct eigenvalues and is diagonalisable over $\Qlbar$. The Zariski
closure of the group it generates is a diagonalisable group whose character group is the subgroup of
$\Qbar^\times$ generated by the eigenvalues; this subgroup has rank six by~(1), since $\alpha_i^2=\beta_ip^3$.
Its identity component is a torus of dimension six, the rank of $\GSp_{10}$.

The consequence follows by taking $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$: a connected subgroup of the
Zariski closure of a subgroup of $\rho_\ell(\GQ)$ lies in $G_\ell^\circ$. The weights of a maximal torus of
$\GSp_{10}$ in the standard representation are distinct.
\end{proof}

\section{Semisimplicity and the shape of the monodromy groups}\label{sec:structure}

This section proves parts~(1) and~(2) of \cref{thm:A}. The order is: stable subspaces are nondegenerate
(\cref{ss:semisimple}); a connected group of maximal rank acting irreducibly is everything
(\cref{ss:lie}); the prime $3$ (\cref{ss:three}); the summands are stable under the whole Galois group
(\cref{ss:stable}).

\subsection{Stable subspaces are nondegenerate}\label{ss:semisimple}
The determinant of a stable subspace is a character of known shape, and the independence of the Frobenius
eigenvalues then forces the subspace to be a sum of hyperbolic planes.

\begin{lemma}\label{lem:det}
Let $\ell$ be a prime and $D\subset W_\ell\otimes\Qlbar$ a $\GQ$-stable subspace of dimension $d$. Then $d$ is
even, and for every prime $p\notin S_0\cup\{\ell\}$ there is a root of unity $\zeta_p$ with
\begin{equation}\label{eq:det}
 \det(F_p\mid D)=\zeta_p\,p^{3d/2}.
\end{equation}
\end{lemma}
\begin{proof}
The subspace $D$ is defined over a finite extension $E$ of $\Ql$, and $\psi=\det D\colon\GQ\to E^\times$ is a
continuous character, unramified outside $S_0\cup\{\ell\}$ and de~Rham at $\ell$, being a subquotient of a
tensor power of $W_\ell\otimes E$. A de~Rham character of $\Gal(\Qlbar/\Ql)$ coincides with an integral power
$\chi_\ell^{-k}$ of the cyclotomic character on an open subgroup of the inertia group~\cite[Chapter~III]{Serre68}.
So $\psi\chi_\ell^{k}$ has finite image on the inertia group at $\ell$. At a prime $s\ne\ell$ the image of the
inertia group under any continuous character with values in $E^\times$ is finite: the wild inertia group is a
pro-$s$ group, whose image in the group of units of $E$, which has an open pro-$\ell$ subgroup, is finite; and
on the tame quotient, on which a Frobenius element acts by raising to the power $s$, a
character $\theta$ of the abelianised decomposition group satisfies $\theta(\tau)=\theta(\tau^s)$, hence
$\theta(\tau)^{s-1}=1$. By the Kronecker--Weber theorem the abelianisation of $\GQ$ is the product of the
inertia groups $\ZZ_s^\times$; a continuous character which is trivial on almost all of them and of finite
image on the others has finite image. Hence
\[
 \psi=\chi_\ell^{-k}\cdot\epsilon,\qquad\epsilon\ \text{of finite order},\qquad
 \det(F_p\mid D)=p^{k}\,\epsilon(F_p).
\]
The left side is a product of $d$ roots of $P_p$, of absolute value $p^{3d/2}$ in every complex embedding
by \ref{P1}. Therefore $k=3d/2$ and $d$ is even.
\end{proof}

\begin{proposition}[Semisimplicity]\label{prop:semisimple}
Let $\ell$ be a prime. Every $\GQ$-stable subspace $D$ of $W_\ell\otimes\Qlbar$ is nondegenerate for the
pairing, and $W_\ell\otimes\Qlbar=D\oplus D^\perp$. In particular $W_\ell$ is a semisimple representation of
$\GQ$ and $G_\ell$ is a reductive group.
\end{proposition}
\begin{proof}
Let $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$, and $F=\rho_\ell(F_p)$. By \cref{prop:torus}(2), $F$ has ten
distinct eigenvalues $\alpha_i$, $\alpha_i'=p^3/\alpha_i$, with eigenlines $L_i$, $L_i'$. Since
$\langle Fx,Fy\rangle=p^3\langle x,y\rangle$, two eigenlines are orthogonal unless the product of their
eigenvalues is $p^3$; as the pairing is perfect, $\langle L_i,L_i'\rangle\ne0$ and $L_i\oplus L_i'$ is a
hyperbolic plane orthogonal to the other eigenlines. The subspace $D$ is stable under $F$, hence a sum of
eigenlines; let $u_i,v_i\in\{0,1\}$ record whether $L_i\subset D$, $L_i'\subset D$. Then $d=\sum_i(u_i+v_i)$ and,
by~\eqref{eq:det},
\[
 \prod_{i=1}^5\alpha_i^{u_i}\Bigl(\frac{p^3}{\alpha_i}\Bigr)^{v_i}=\zeta_p\,p^{3d/2}
 \quad\Longrightarrow\quad
 \prod_{i=1}^5\Bigl(\frac{\alpha_i^2}{p^3}\Bigr)^{u_i-v_i}
 =\zeta_p^2\ p^{3d-3\sum_i(u_i-v_i)-6\sum_iv_i}=\zeta_p^2 ,
\]
where the middle expression is obtained by squaring and the exponent of $p$ vanishes because
$d=\sum_i(u_i+v_i)$. By \cref{prop:torus}(1), $u_i=v_i$ for all $i$. So $D$ is the sum of the hyperbolic planes
$L_i\oplus L_i'$ with $u_i=1$: it is nondegenerate, and $D^\perp$, which is $\GQ$-stable because the pairing is
equivariant up to the character $\chi_\ell^{-3}$, is a complement. A representation whose extension of scalars
to $\Qlbar$ is semisimple is semisimple, and the Zariski closure of a group acting semisimply and faithfully is
reductive.
\end{proof}

\subsection{Connected subgroups of maximal rank}\label{ss:lie}
The following elementary lemma replaces the classification of subgroups of maximal rank.

\begin{lemma}\label{lem:maxrank}
Let $V$ be a symplectic space of dimension $2g$ over an algebraically closed field of characteristic zero and
$H\subset\GSp(V)$ a connected closed subgroup which contains a maximal torus $T$ of $\GSp(V)$ and acts
irreducibly on $V$. Then $H\supset\Sp(V)$.
\end{lemma}
\begin{proof}
Let $\Omega=\{\pm e_1,\dots,\pm e_g\}$ be the set of weights of $T\cap\Sp(V)$ on $V$ and $\Phi$ the root system
of $\Sp(V)$, of type $C_g$: its elements are the differences $\omega'-\omega$ of two distinct weights
$\omega,\omega'\in\Omega$, and each root space $\mathfrak g_\alpha$ is a line. For a root $\alpha$ and a weight
$\omega$ such that $\omega+\alpha$ is a weight, $\mathfrak g_\alpha$ maps the weight line $V_\omega$ onto
$V_{\omega+\alpha}$. The Lie algebra $\mathfrak h$ of $H$ is stable under $T$, so
$\mathfrak h\cap\mathfrak{sp}(V)=\mathfrak t\oplus\bigoplus_{\alpha\in\Phi'}\mathfrak g_\alpha$ for a subset
$\Phi'\subset\Phi$. Consider the directed graph on $\Omega$ with an edge $\omega\to\omega'$ whenever
$\omega'-\omega\in\Phi'$. The sum of the weight lines that can be reached from a given $\omega$ is stable under
$\mathfrak h$, hence under $H$; by irreducibility every weight can be reached from every other. Let
$\omega=\omega_0\to\omega_1\to\dots\to\omega_k=\omega'$ be a path without repeated vertices. By induction on
$k$, $\omega_{k-1}-\omega_0\in\Phi'$; also $\omega_k-\omega_{k-1}\in\Phi'$, and the sum $\omega_k-\omega_0$ of
these two roots is a root. In a semisimple Lie algebra
$[\mathfrak g_\alpha,\mathfrak g_\beta]=\mathfrak g_{\alpha+\beta}$ whenever $\alpha,\beta,\alpha+\beta$ are
roots; as $\mathfrak h$ is a Lie algebra, $\omega_k-\omega_0\in\Phi'$. Hence $\Phi'=\Phi$,
$\mathfrak h\supset\mathfrak{sp}(V)$ and $H\supset\Sp(V)$.
\end{proof}

\subsection{The prime 3}\label{ss:three}
At $\ell=3$ two Frobenius polynomials give irreducibility on every open subgroup.

\begin{proposition}\label{prop:three}
$G_3=\GSp_{10}$, and the image of $\GQ$ in $\GSp(W_3)$ is open. More generally, for every prime $\ell$ with
$G_\ell=\GSp_{10}$ the image $\Gamma_\ell=\rho_\ell(\GQ)$ is open in $\GSp(W_\ell)(\Ql)$.
\end{proposition}
\begin{proof}
Let $H\subset\GQ$ be an open subgroup and $n\ge1$ with $F_{13}^n,F_{11}^n\in H$ for suitable Frobenius
elements.

\emph{Irreducibility over $\QQ_3$.} Since $P_{13}$ is irreducible modulo $3$ (\cref{comp:galois}(4)), its roots
generate the unramified extension of degree ten of $\QQ_3$ and are permuted transitively by its Galois group.
The $n$-th powers of the roots are distinct (\cref{prop:torus}(2)) and permuted transitively by the same group,
so the characteristic polynomial of $\rho_3(F_{13})^n$ is irreducible over $\QQ_3$. Hence $W_3$ is an
irreducible representation of $H$ over $\QQ_3$, and $\Delta=\End_H(W_3)$ is a division algebra.

\emph{Absolute irreducibility.} The factor $X^2+60X+11^3$ of $P_{11}$ has discriminant $-4\cdot431$, and
$-431\equiv1$ modulo $3$ is a square in $\QQ_3$: the factor has two roots in $\QQ_3$. One of them, $\alpha$, is an
$11$-adic unit, because $11\nmid60$, and the other nine roots of $P_{11}$ have $11$-adic valuations $1$, $2$ or
$3$. So $\alpha^n$ is a simple eigenvalue of $\rho_3(F_{11})^n$, with an eigenline defined over $\QQ_3$. Every
element of $\Delta$ commutes with $\rho_3(F_{11})^n$ and preserves this line; this gives a homomorphism of
$\QQ_3$-algebras $\Delta\to\QQ_3$, injective because $\Delta$ is a division algebra. Hence $\Delta=\QQ_3$ and
$W_3$ is absolutely irreducible as a representation of $H$.

\emph{Conclusion.} Applying this to $H=\rho_3^{-1}(G_3^\circ)$ shows that $G_3^\circ$ acts irreducibly on
$W_3\otimes\overline{\QQ}_3$. It contains a maximal torus by \cref{prop:torus}. By \cref{lem:maxrank},
$G_3^\circ\supset\Sp_{10}$; the multiplier $\chi_3^{-3}$ has infinite image, so $G_3=\GSp_{10}$.

\emph{Openness.} Let $G_\ell=\GSp_{10}$. The Lie algebra $\mathfrak l$ of the compact $\ell$-adic Lie group
$\Gamma_\ell$ is stable under the adjoint action of $\Gamma_\ell$, hence of its Zariski closure: it is an ideal
of $\mathfrak{gsp}_{10}=\mathfrak{sp}_{10}\oplus\Ql$. If it did not contain $\mathfrak{sp}_{10}$, it would lie in
the centre, the image of $\Gamma_\ell$ in the adjoint group would be finite, and $\Gamma_\ell$ would not be
Zariski dense in $\GSp_{10}$. The multiplier $\chi_\ell^{-3}$ has open image in $\ZZ_\ell^\times$. Hence
$\mathfrak l=\mathfrak{gsp}_{10}$ and $\Gamma_\ell$ is open.
\end{proof}

\subsection{The summands are stable}\label{ss:stable}
It remains to show that $G_\ell$ does not permute the irreducible summands of $G_\ell^\circ$. This is the only
step of the proof of \cref{thm:A}(2) that transfers information from the prime $3$ to another prime.

\begin{lemma}\label{lem:measure}
Let $\ell'$ be a prime with $G_{\ell'}=\GSp_{10}$ and $Z\subsetneq\GSp_{10}$ a Zariski closed subset stable
under conjugation. Then the set of primes $p\notin S_0\cup\{\ell'\}$ with $\rho_{\ell'}(F_p)\in Z$ has natural
density zero.
\end{lemma}
\begin{proof}
The image $\Gamma_{\ell'}$ is open in $\GSp_{10}(\QQ_{\ell'})$ by \cref{prop:three}, and $Z\cap\Gamma_{\ell'}$
is a closed subset of Haar measure zero, since $Z$ has smaller dimension than the connected group $\GSp_{10}$.
The assertion is then the Chebotarev density theorem for infinite extensions unramified outside a finite set,
applied to the closed conjugation-stable set $Z\cap\Gamma_{\ell'}$, whose boundary has measure
zero~\cite[Chapter~I, Section~2.2, Corollary~2]{Serre68}; see also~\cite[Section~4.1]{SerreChebotarev}.
\end{proof}

\begin{proposition}\label{prop:stable}
Let $\ell$ be a prime and let $W_\ell\otimes\Qlbar=\bigoplus_{i=1}^hD_i$ be the decomposition into irreducible
representations of $G_\ell^\circ$. Then the $D_i$ are pairwise non-isomorphic, each $D_i$ is stable under
$\GQ$, the decomposition is orthogonal, and
$G_\ell=\{(A_i)\in\prod_i\GSp(D_i):\mu(A_1)=\dots=\mu(A_h)\}$.
\end{proposition}
\begin{proof}
The torus $T_\ell\subset G_\ell^\circ$ of \cref{prop:torus} has ten distinct weights on $W_\ell\otimes\Qlbar$, so
the decomposition is unique and its summands are pairwise non-isomorphic; the group $G_\ell$ permutes them.

\emph{No permutation.} Suppose that some element of $\rho_\ell(\GQ)$ induces a nontrivial permutation. The set
$\mathcal C\subset\GQ$ of elements inducing a nontrivial permutation is open, closed, stable under conjugation
and nonempty, so the set of primes $p$ with $F_p\in\mathcal C$ has positive density by Chebotarev's theorem. Let
$\tau\in\mathcal C$, $g=\rho_\ell(\tau)$, and let $D_1,gD_1,\dots,g^{m-1}D_1$ be a cycle of length $m\ge2$ of the
permutation. Then $g^m$ stabilises $D_1$ and $gD_1$, and its restriction to $gD_1$ is conjugate by $g$ to its
restriction to $D_1$; so $g^m$, and hence $g^N$ for $N=10!$, has a repeated eigenvalue. The discriminant of
the characteristic polynomial of $g^N$ is a polynomial in the coefficients of the characteristic polynomial of
$g$; it defines a conjugation-stable Zariski closed subset $Z$ of $\GSp_{10}$, proper because a generic element
of a maximal torus has distinct $N$-th powers of eigenvalues. For $p$ with $F_p\in\mathcal C$ the polynomial
$P_p$ satisfies this condition, hence $\rho_3(F_p)\in Z$. This contradicts \cref{lem:measure} with $\ell'=3$.

\emph{Orthogonality.} Each $D_i$ is therefore $\GQ$-stable, hence nondegenerate by \cref{prop:semisimple}; the
pairing induces a $G_\ell^\circ$-equivariant map from $D_i$ to the dual of $D_j$ twisted by the multiplier,
which is isomorphic to $D_j$; for $i\ne j$ this map is zero. So the decomposition is orthogonal and $G_\ell$ is
contained in the group $G(D)$ of the statement.

\emph{Equality.} The group $G(D)$ is connected, being an extension of $\Gm$ by $\prod_i\Sp(D_i)$, and $T_\ell$
is a maximal torus of it. The Lie algebra of $G_\ell^\circ$ is stable under $T_\ell$; the roots of
$\prod_i\Sp(D_i)$ with respect to $T_\ell$ are distinct characters; and $G_\ell^\circ$ acts irreducibly on each
$D_i$. The argument of \cref{lem:maxrank}, applied in each $D_i$ to the root spaces of $\Sp(D_i)$ contained in
the Lie algebra of $G_\ell^\circ$, shows that this Lie algebra contains $\bigoplus_i\mathfrak{sp}(D_i)$. Hence
$G_\ell^\circ\supset\prod_i\Sp(D_i)$, and since the multiplier is surjective, $G_\ell^\circ=G(D)=G_\ell$.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $\ell$ be a prime.
\begin{enumerate}
\item If $W_\ell$ is irreducible over $\Ql$, then it is absolutely irreducible.
\item If $h_\ell\ge2$, there is a nonzero proper $\GQ$-stable subspace $D_0\subset W_\ell$, defined over
 $\Ql$, nondegenerate, of dimension $2$ or $4$; for every $p\notin S_0$ the polynomial $R_p$ has a monic factor
 of degree $\frac12\dim D_0$ with coefficients in $\Zl$.
\item If the dimensions of the summands $D_i$ of \cref{prop:stable} are pairwise distinct, every $D_i$ is
 defined over $\Ql$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The division algebra $\Delta=\End_{\GQ}(W_\ell)$ acts $\Ql$-linearly on $D_{\dR}(W_\ell)$, by functoriality,
and preserves its filtration; it acts on $\operatorname{gr}^0D_{\dR}(W_\ell)$, which has dimension one by
\ref{P3}. This gives an injective homomorphism of $\Ql$-algebras $\Delta\to\Ql$. So $\Delta=\Ql$, and a
semisimple representation with scalar commutant is absolutely irreducible.

(3) The group $\Gal(\Qlbar/\Ql)$ acts on $W_\ell\otimes\Qlbar$ through the second factor, commuting with $\GQ$;
it permutes the summands $D_i$, which are the isotypic components, preserving dimensions. If the dimensions are
distinct each $D_i$ is stable, hence defined over $\Ql$.

(2) By~(1), $W_\ell$ is reducible over $\Ql$; let $D_0$ be a proper nonzero stable subspace over $\Ql$. By
\cref{prop:semisimple} it is nondegenerate and $D_0^\perp$ is a stable complement; replacing $D_0$ by
$D_0^\perp$ if necessary, $\dim D_0\le5$, and the dimension is even by \cref{lem:det}. For $p\notin S_0$,
$p\ne\ell$, the restriction of $F_p$ to $D_0$ is a symplectic similitude of multiplier $p^3$, so its
characteristic polynomial is $X^{d/2}r(X+p^3/X)$ with $d=\dim D_0$ and $r\in\Ql[Y]$ monic of degree $d/2$, as in
the proof of \ref{P2}, and $r$ divides $R_p$; its roots are algebraic integers, so $r\in\Zl[Y]$. For $p=\ell$
the same argument applies to the crystalline Frobenius on $D_{\cris}(D_0)\subset D_{\cris}(W_\ell)$, which is a
symplectic similitude of multiplier $\ell^3$ with characteristic polynomial dividing $P_\ell$ by \ref{P1}.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\textup{(1), (2)}]
Part~(1) is \cref{prop:semisimple}. Part~(2) is \cref{prop:stable}, with $h_\ell=h$ and $2g_i=\dim D_i$; the
summands are absolutely irreducible representations of $\GQ$ because $G_\ell=G(D)$ acts irreducibly on each
$D_i$. The group $G(D)$ equals $\GSp_{10}$ exactly when $h_\ell=1$, and by \cref{lem:descent}(1) this holds
exactly when $W_\ell$ is irreducible over $\Ql$.
\end{proof}

\section{Two-adic monodromy and the joint group}
\begin{theorem}\label{thm:B}
For the tuple \eqref{eq:lift} we have $G_2=G_3=\GSp_{10}$.
Whenever $h_\ell=1$, the joint image on $W_\ell\oplus U_\ell$ is open
and Zariski dense in
$\mathbf G(\Ql)$, where
$\mathbf G=\{(g,h)\in\GSp_{10}\times\GL_2:\mu(g)=\det h\}$.
\end{theorem}
\begin{proof}
$G_3=\GSp_{10}$ is \cref{prop:three}. For a monic $f\in\ZZ[X]$ write
$\mathcal D_2(f)$ for the degrees of its proper nonconstant monic
factors over $\ZZ_2$. For $\ell=2$, the coefficients of $X^0,\dots,X^5$ in the translates
$R_{13}(X+6)$ and $R_{17}(X+6)$ have $2$-adic valuations
\[
 (15,13,9,6,2,0)\qquad\text{and}\qquad(15,12,8,6,5,0).
\]
The Newton polygon of the first has the vertices $(0,15),(4,2),(5,0)$, with slopes $-\frac{13}4$ and $-2$; that
of the second has the vertices $(0,15),(2,8),(5,0)$, with slopes $-\frac72$ and $-\frac83$. A segment whose
horizontal length equals the denominator of its slope corresponds to an irreducible factor over $\QQ_2$,
because all roots of an irreducible factor have the same valuation and its constant term has integral
valuation. Hence $R_{13}$ has factors of degrees $4,1$ over $\QQ_2$ and $R_{17}$ has factors of degrees $2,3$:
$\mathcal D_2(R_{13})=\{1,4\}$, $\mathcal D_2(R_{17})=\{2,3\}$, so the two sets are disjoint. This contradicts
\cref{lem:descent}(2) if $h_2>1$.
Let $h_\ell=1$. The elliptic curve $E$ has no complex multiplication: its Frobenius polynomials at the ordinary
primes $11$ and $13$, $X^2-4X+11$ and $X^2-2X+13$, generate the different fields $\QQ(\sqrt{-7})$ and
$\QQ(\sqrt{-3})$. By Serre's theorem~\cite{SerreOpen} the Zariski closure of the image of $\GQ$ in
$\GL(U_\ell)$ is $\GL_2$. The determinant of $U_\ell=H^1(E)(-1)$ is $\chi_\ell^{-3}$, the multiplier of
$W_\ell$; so the image of $\GQ$ in $\GL(W_\ell)\times\GL(U_\ell)$ lies in $\mathbf G(\Ql)$. Let $\mathbf H$ be
its Zariski closure and $\mathfrak h$ its Lie algebra. The derived algebra $[\mathfrak h,\mathfrak h]$ is a
subalgebra of $\mathfrak{sp}_{10}\times\mathfrak{sl}_2$ which projects onto both factors; the kernel of its
projection to one factor is an ideal of the other, and since the two simple algebras are not isomorphic,
$[\mathfrak h,\mathfrak h]=\mathfrak{sp}_{10}\times\mathfrak{sl}_2$. So
$\mathbf H\supset\Sp_{10}\times\SL_2$; as the common multiplier has infinite image, $\mathbf H=\mathbf G$. The
openness of the image is proved as in \cref{prop:three}: its Lie algebra is an ideal of the Lie algebra
$\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2\oplus\Ql$ of $\mathbf G$. If it did not contain $\mathfrak{sp}_{10}$
(respectively $\mathfrak{sl}_2$), the image of $\GQ$ in the adjoint group of $\Sp_{10}$ (respectively of
$\SL_2$) would be finite, against the Zariski density. So it contains
$\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2$, and since the multiplier has open image it is the whole Lie algebra.
\end{proof}
\section{Integral invariant tensors}\label{sec:lattice}

The Tate classes on the powers of the threefold $Y$ that come from the two symplectic summands $W$ and $U$ of
its middle cohomology are products of inverse pairing tensors. Over $\Ql$ this is the first fundamental theorem
of invariant theory for the symplectic group. The question treated here is integral: which $\Zl$-combinations
of such products lie in the tensor powers of the lattices cut out by $W$ and $U$ in the cohomology with
$\Zl$-coefficients modulo torsion, and which of them are classes of algebraic cycles with $\Zl$-coefficients.
The answer is given first for an arbitrary symplectic lattice over $\Zl$, for every prime $\ell$ including
$\ell=2$ and for forms that need not be perfect (\cref{thm:lat-basis,thm:lat-index}); it is then applied to the
blocks $(M_W^{\otimes a}\otimes M_U^{\otimes b})(3r')$ in \cref{ss:lat-odd,ss:lat-two}.

\subsection{Setting and statements}\label{ss:lat-setting}

The objects are fixed here and the two general theorems are stated; their proofs occupy
\cref{ss:lat-coord,ss:lat-fft,ss:lat-pfaff,ss:lat-height,ss:lat-ddh,ss:lat-standard}. Throughout the section
$\ell$ is an arbitrary prime, $v_\ell$ is the $\ell$-adic valuation, $g\ge1$ and $r\ge0$ are integers, and
$M$ is a free $\Zl$-module of rank $2g$ with a bilinear form
$\langle\ ,\ \rangle\colon M\times M\to\Zl$ that is alternating, $\langle m,m\rangle=0$ for all $m\in M$, and
nondegenerate on $V=M\otimes_{\Zl}\Ql$. The form is \emph{perfect} if $m\mapsto\langle m,\cdot\rangle$ is an
isomorphism from $M$ onto $\Hom_{\Zl}(M,\Zl)$. The group of $\Ql$-linear automorphisms of $V$ preserving the
form is denoted $\Sp(V)$.

\begin{lemma}[Elementary divisor basis]\label{lem:lat-divisors}
There are a $\Zl$-basis $x_1,y_1,\dots,x_g,y_g$ of $M$ and integers $0\le k_1\le k_2\le\dots\le k_g$ such that
\begin{equation}\label{eq:lat-basis}
 \langle x_i,y_i\rangle=d_i:=\ell^{k_i},\qquad
 \langle x_i,x_j\rangle=\langle y_i,y_j\rangle=0,\qquad \langle x_i,y_j\rangle=0\quad(i\ne j).
\end{equation}
The integers $k_1,\dots,k_g$ depend only on $(M,\langle\ ,\ \rangle)$: with
$M^\vee=\{v\in V:\langle v,M\rangle\subset\Zl\}$ one has
$M^\vee/M\cong\bigoplus_{i=1}^g(\ZZ/\ell^{k_i})^2$. The form is perfect if and only if $k_g=0$.
\end{lemma}
\begin{proof}
Induction on the rank of $M$; there is nothing to prove in rank $0$. If $M\ne0$, the form is not zero, and one
may choose $x,y'\in M$ for which $k_1:=v_\ell(\langle x,y'\rangle)$ is minimal among the valuations of all
values of the form on $M$. Write $\langle x,y'\rangle=\ell^{k_1}\epsilon$ with $\epsilon\in\Zl^\times$ and put
$y=\epsilon^{-1}y'$, so that $\langle x,y\rangle=\ell^{k_1}$. For $m\in M$ the numbers $\langle m,x\rangle$ and
$\langle m,y\rangle$ are divisible by $\ell^{k_1}$, by minimality, so
\begin{align*}
 m'&=m-\frac{\langle m,y\rangle}{\ell^{k_1}}\,x+\frac{\langle m,x\rangle}{\ell^{k_1}}\,y\in M,\\
 \langle m',x\rangle&=\langle m,x\rangle+\frac{\langle m,x\rangle}{\ell^{k_1}}\langle y,x\rangle=0,
 \qquad
 \langle m',y\rangle=\langle m,y\rangle-\frac{\langle m,y\rangle}{\ell^{k_1}}\langle x,y\rangle=0 .
\end{align*}
Hence $M=\Zl x+\Zl y+M'$ with $M'=\{m\in M:\langle m,x\rangle=\langle m,y\rangle=0\}$. The sum is direct: if
$ax+by\in M'$, pairing with $y$ and with $x$ gives $a\ell^{k_1}=0$ and $b\ell^{k_1}=0$. The module $M'$ is a
direct summand of $M$, hence free, of rank two less; the form on $M'\otimes\Ql$ is nondegenerate because
$V=(\Ql x\oplus\Ql y)\oplus(M'\otimes\Ql)$ is an orthogonal decomposition; and all values of the form on $M'$
have valuation at least $k_1$. The induction hypothesis applied to $M'$ gives the basis, with $x_1=x$, $y_1=y$.
In particular the rank of $M$ is even. The lattice $M^\vee$ has the basis $d_i^{-1}x_i,d_i^{-1}y_i$, which
gives the description of $M^\vee/M$, hence the uniqueness of the $k_i$; the form is perfect if and only if
$M^\vee=M$.
\end{proof}

A basis as in \eqref{eq:lat-basis} is fixed from now on, and $d_i=\ell^{k_i}$.

\begin{definition}[Inverse pairing]\label{def:lat-pairing}
The \emph{inverse pairing} of $(V,\langle\ ,\ \rangle)$ is the tensor
\begin{equation}\label{eq:lat-P}
 P=\sum_{i=1}^g\frac1{d_i}\bigl(x_i\otimes y_i-y_i\otimes x_i\bigr)\in V\otimes V .
\end{equation}
\end{definition}

\begin{lemma}\label{lem:lat-P}
\begin{enumerate}
\item For every $v\in V$,
 $(\langle v,\cdot\rangle\otimes\id)(P)=-v$ and $(\id\otimes\langle\cdot,v\rangle)(P)=-v$.
\item $P$ is the only element of $V\otimes V$ with the first property of~\textup{(1)}; in particular it does not
 depend on the basis.
\item $P$ is antisymmetric: the exchange of the two factors maps $P$ to $-P$.
\item If $A\in\GL(V)$ and $c\in\Ql^\times$ satisfy $\langle Av,Av'\rangle=c\,\langle v,v'\rangle$ for all
 $v,v'\in V$, then $(A\otimes A)(P)=c\,P$. In particular $P$ is fixed by $\Sp(V)$.
\end{enumerate}
The same statements hold, with the same proofs, for a finite-dimensional vector space over an arbitrary field
with a nondegenerate alternating form and a basis satisfying \eqref{eq:lat-basis} with $d_i=1$.
\end{lemma}
\begin{proof}
(1) By linearity it suffices to take $v$ in the basis. From \eqref{eq:lat-basis} and \eqref{eq:lat-P},
\begin{align*}
 (\langle x_j,\cdot\rangle\otimes\id)(P)&=\sum_i\frac1{d_i}\bigl(\langle x_j,x_i\rangle y_i-\langle x_j,y_i\rangle x_i\bigr)=-x_j,\\
 (\langle y_j,\cdot\rangle\otimes\id)(P)&=\sum_i\frac1{d_i}\bigl(\langle y_j,x_i\rangle y_i-\langle y_j,y_i\rangle x_i\bigr)=-y_j,
\end{align*}
because $\langle x_j,y_j\rangle=d_j=-\langle y_j,x_j\rangle$. The second identity is obtained in the same way.
(2) If $Q\in V\otimes V$ satisfies $(\langle v,\cdot\rangle\otimes\id)(Q)=0$ for all $v$, then $Q=0$, since the
linear forms $\langle v,\cdot\rangle$ exhaust the dual of $V$. (3) is visible on \eqref{eq:lat-P}. (4) For
$v\in V$,
\begin{align*}
 (\langle v,\cdot\rangle\otimes\id)\bigl((A\otimes A)P\bigr)
 &=A\Bigl((\langle v,A\,\cdot\rangle\otimes\id)(P)\Bigr)
 =A\Bigl(c\,(\langle A^{-1}v,\cdot\rangle\otimes\id)(P)\Bigr)\\
 &=A(-c\,A^{-1}v)=-c\,v ,
\end{align*}
so $c^{-1}(A\otimes A)P=P$ by~(2).
\end{proof}

\begin{definition}[Matchings and pairing tensors]\label{def:lat-matchings}
The \emph{slots} of $V^{\otimes 2r}$ are numbered $1,\dots,2r$. More generally, for a finite set $S$ of positive
integers, $V^{\otimes S}$ denotes the tensor product of copies of $V$ indexed by $S$, the factors being written
in increasing order of the index; for disjoint $S,S'$ the product of a tensor in $V^{\otimes S}$ and a tensor
in $V^{\otimes S'}$ is a tensor in $V^{\otimes(S\sqcup S')}$.
\begin{enumerate}
\item A \emph{matching} of $S$ is a partition $N$ of $S$ into two-element subsets, its \emph{arcs}. An arc is
 written $\alpha=(o,q)$ with $o<q$; $o=o(\alpha)$ is its \emph{opening} and $q=q(\alpha)$ its \emph{closing}.
\item An arc $\alpha$ \emph{encloses} an arc $\beta$ if $o(\alpha)<o(\beta)<q(\beta)<q(\alpha)$; two arcs are
 \emph{nested} if one encloses the other, and they \emph{cross} if
 $o(\alpha)<o(\beta)<q(\alpha)<q(\beta)$ for a suitable naming. Arcs are \emph{mutually nested} if any two of
 them are nested. The numbers of nested pairs and of crossing pairs of arcs of $N$ are denoted
 $\mathrm{ne}(N)$ and $\mathrm{cr}(N)$.
\item $\mathcal{N}_g(r)$ is the set of matchings of $\{1,\dots,2r\}$ without $g+1$ mutually nested arcs.
\item For an arc $\alpha=(o,q)$ let $P_\alpha\in V^{\otimes\{o,q\}}$ be the tensor $P$ with its first factor in
 slot $o$ and its second factor in slot $q$. For a matching $N$ of $S$,
 \[
  P_N=\prod_{\alpha\in N}P_\alpha\in V^{\otimes S}.
 \]
\item $L_r=\sum_N\Zl\,P_N\subset V^{\otimes2r}$, the sum over all matchings $N$ of $\{1,\dots,2r\}$, and
 \[
  \Lambda_r=M^{\otimes2r}\cap\bigl(V^{\otimes2r}\bigr)^{\Sp(V)} ,
 \]
 the lattice of integral invariant tensors. It is \emph{saturated} in $M^{\otimes2r}$: if $\ell\tau\in\Lambda_r$
 with $\tau\in M^{\otimes2r}$, then $\tau\in\Lambda_r$.
\end{enumerate}
\end{definition}

By \cref{lem:lat-P}(4) every $P_N$ is fixed by $\Sp(V)$. The first theorem identifies a basis and shows that
integral invariant tensors have integral coordinates, whatever the elementary divisors.

\begin{theorem}[Basis and integrality of coordinates]\label{thm:lat-basis}
Let $(M,\langle\ ,\ \rangle)$ be as above, with elementary divisors $d_1\mid d_2\mid\dots\mid d_g$.
\begin{enumerate}
\item $(V^{\otimes n})^{\Sp(V)}=0$ for odd $n$. For $n=2r$ the tensors $P_N$, $N\in\mathcal{N}_g(r)$, form a
 $\Ql$-basis of $(V^{\otimes2r})^{\Sp(V)}$. For every matching $N$ of $\{1,\dots,2r\}$ the tensor $P_N$ is a
 linear combination with coefficients in $\ZZ$ of the $P_{N'}$, $N'\in\mathcal{N}_g(r)$. Hence
 \[
  L_r=\bigoplus_{N\in\mathcal{N}_g(r)}\Zl\,P_N .
 \]
\item If $\tau=\sum_{N\in\mathcal{N}_g(r)}c_NP_N$ with $c_N\in\Ql$ lies in $M^{\otimes2r}$, then $c_N\in\Zl$ for
 all $N$. In other words $\Lambda_r\subset L_r$.
\item $d_g^{\,r}L_r\subset\Lambda_r\subset L_r$. If the form is perfect, then $\Lambda_r=L_r$: the tensors $P_N$,
 $N\in\mathcal{N}_g(r)$, form a $\Zl$-basis of the saturated lattice of integral invariant tensors.
\end{enumerate}
\end{theorem}

When the form is not perfect, which can only be excluded a priori for odd $\ell$ in the application, the
lattice $\Lambda_r$ is in general strictly between $d_g^{\,r}L_r$ and $L_r$. It is described exactly by the
second theorem, in terms of tableaux instead of matchings.

\begin{definition}[Tableaux and Pfaffian monomials]\label{def:lat-tableaux}
\begin{enumerate}
\item A \emph{standard tableau} with $2r$ boxes is a filling $\mathsf{T}$ of the boxes of the Young diagram of a
 partition $\lambda=\lambda(\mathsf{T})=(\lambda_1\ge\lambda_2\ge\dots)$ of $2r$ with the slots $1,\dots,2r$,
 each used once, increasing from left to right in every row and from top to bottom in every column; row
 $\rho$ has $\lambda_\rho$ boxes.
\item $\mathcal{T}_g(r)$ is the set of standard tableaux with $2r$ boxes, at most $2g$ rows, and all of whose
 columns have even length. For $\mathsf{T}\in\mathcal{T}_g(r)$ one has $\lambda_{2i-1}=\lambda_{2i}$ for all
 $i$, and
 \[
  \mu(\mathsf{T})=(\mu_1,\dots,\mu_g):=(\lambda_2,\lambda_4,\dots,\lambda_{2g})
 \]
 is a partition of $r$ with at most $g$ parts; $\mu_i$ is the number of columns of $\mathsf{T}$ of length at
 least $2i$. The columns of $\mathsf{T}$, as sets of slots, are denoted $S_1,\dots,S_{\lambda_1}$, and
 $|S_j|=2\eta_j$.
\item For a set $S$ of $2j$ slots the \emph{Pfaffian tensor} of $S$ is
 \begin{equation}\label{eq:lat-pfdef}
  \mathrm{Pf}_S=\sum_{N}(-1)^{\mathrm{cr}(N)}P_N\in V^{\otimes S},
 \end{equation}
 the sum over all matchings $N$ of $S$, and $m_j=d_g\,d_{g-1}\cdots d_{g-j+1}$ for $0\le j\le g$.
\item For $\mathsf{T}\in\mathcal{T}_g(r)$ the \emph{standard Pfaffian monomial} and its multiplier are
 \begin{equation}\label{eq:lat-phidef}
  \Phi_{\mathsf{T}}=\prod_{j=1}^{\lambda_1}\mathrm{Pf}_{S_j}\in L_r,
  \qquad
  m_{\mathsf{T}}=\prod_{j=1}^{\lambda_1}m_{\eta_j},
  \qquad
  v_\ell(m_{\mathsf{T}})=\sum_{i=1}^{g}k_{g+1-i}\,\mu_i(\mathsf{T}) .
 \end{equation}
\end{enumerate}
\end{definition}

The last formula in \eqref{eq:lat-phidef} holds because a column of length $2\eta_j$ contributes
$k_g+k_{g-1}+\dots+k_{g-\eta_j+1}$ to $v_\ell(m_{\mathsf{T}})$, so that $k_{g+1-i}$ is counted once for every
column of length at least $2i$. For example, for $r=2$ and $g\ge2$ there are three tableaux, with columns
$\{1,3\},\{2,4\}$, with columns $\{1,2\},\{3,4\}$, and with the single column $\{1,2,3,4\}$; the corresponding
monomials are $P_{\{(1,3),(2,4)\}}$, $P_{\{(1,2),(3,4)\}}$ and
$\mathrm{Pf}_{\{1,2,3,4\}}=P_{\{(1,2),(3,4)\}}-P_{\{(1,3),(2,4)\}}+P_{\{(1,4),(2,3)\}}$, with multipliers
$d_g^2$, $d_g^2$ and $d_{g-1}d_g$.

\begin{theorem}[The saturated lattice for arbitrary elementary divisors]\label{thm:lat-index}
Let $(M,\langle\ ,\ \rangle)$ be as above, with elementary divisors $d_i=\ell^{k_i}$,
$k_1\le\dots\le k_g$.
\begin{enumerate}
\item $\mathcal{T}_g(r)$ and $\mathcal{N}_g(r)$ have the same number $n(g,r)$ of elements, and the tensors
 $\Phi_{\mathsf{T}}$, $\mathsf{T}\in\mathcal{T}_g(r)$, form a $\Zl$-basis of $L_r$.
\item The tensors $m_{\mathsf{T}}\Phi_{\mathsf{T}}$, $\mathsf{T}\in\mathcal{T}_g(r)$, form a $\Zl$-basis of
 $\Lambda_r=M^{\otimes2r}\cap(V^{\otimes2r})^{\Sp(V)}$.
\item Consequently $L_r/\Lambda_r\cong\bigoplus_{\mathsf{T}\in\mathcal{T}_g(r)}\Zl/m_{\mathsf{T}}\Zl$ and
 \begin{equation}\label{eq:lat-index}
  v_\ell\,[L_r:\Lambda_r]=\sum_{i=1}^{g}k_{g+1-i}\,B_i(g,r),
  \qquad
  B_i(g,r)=\sum_{\mathsf{T}\in\mathcal{T}_g(r)}\mu_i(\mathsf{T})=\sum_{\mu}\mu_i\,f^{(\mu_1,\mu_1,\mu_2,\mu_2,\dots)},
 \end{equation}
 where $\mu$ runs through the partitions of $r$ with at most $g$ parts and $f^\lambda$ is the number of
 standard tableaux of shape $\lambda$, given by the hook length formula~\cite{FrameRobinsonThrall}. Likewise
 $n(g,r)=\sum_\mu f^{(\mu_1,\mu_1,\mu_2,\mu_2,\dots)}$ and $\sum_iB_i(g,r)=r\,n(g,r)$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:lat-cases}
\begin{enumerate}
\item $\Lambda_1=\Zl\,d_gP$.
\item If $g=1$, or if $d_1=\dots=d_g=d$, then $\Lambda_r=d^{\,r}L_r$ \textup{(}with $d=d_1$ when
 $g=1$\textup{)}.
\item If $g\ge2$, then
 $\Lambda_2=\Zl\,d_g^2P_{\{(1,2),(3,4)\}}\oplus\Zl\,d_g^2P_{\{(1,3),(2,4)\}}\oplus\Zl\,d_{g-1}d_g\,\mathrm{Pf}_{\{1,2,3,4\}}$.
 Explicitly, $c_1P_{\{(1,2),(3,4)\}}+c_2P_{\{(1,3),(2,4)\}}+c_3P_{\{(1,4),(2,3)\}}$ lies in $M^{\otimes4}$ if
 and only if
 \[
  c_3\in d_{g-1}d_g\Zl,\qquad c_1-c_3\in d_g^2\Zl,\qquad c_2+c_3\in d_g^2\Zl ,
 \]
 and $[L_2:\Lambda_2]=d_{g-1}d_g^{\,5}$.
\item The least power of $\ell$ that multiplies $L_r$ into $\Lambda_r$ is $d_g^{\,r}$, and the least power
 $\ell^e$ with $\ell^e\Lambda_r\subset d_g^{\,r}L_r$ has
 $e=r\,k_g-\min_\mu\sum_ik_{g+1-i}\mu_i$, the minimum over the partitions $\mu$ of $r$ with at most $g$ parts.
\end{enumerate}
\end{corollary}

The numbers $n(g,r)$ and $B_i(g,r)$ needed below, for $g=1$ (the lattice $M_U$), for $g=5$ (the lattice $M_W$)
and, for comparison, $g=2$, are given in \cref{tab:lat-B}; they were computed from \eqref{eq:lat-index} and
checked against the enumeration of all tableaux (\cref{comp:lat-verify}). For $g=1$ one has
$n(1,r)=\frac1{r+1}\binom{2r}{r}$ and $B_1(1,r)=r\,n(1,r)$, since the only shape is $(r,r)$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}c l l l@{}}
\toprule
$r$ & $g=1$: $n;\ B_1$ & $g=2$: $n;\ (B_1,B_2)$ & $g=5$: $n;\ (B_1,\dots,B_5)$\\
\midrule
$1$ & $1;\ 1$ & $1;\ (1,0)$ & $1;\ (1,0,0,0,0)$\\
$2$ & $2;\ 4$ & $3;\ (5,1)$ & $3;\ (5,1,0,0,0)$\\
$3$ & $5;\ 15$ & $14;\ (33,9)$ & $15;\ (34,10,1,0,0)$\\
$4$ & $14;\ 56$ & $84;\ (252,84)$ & $105;\ (293,105,21,1,0)$\\
$5$ & $42;\ 210$ & $594;\ (2166,804)$ & $945;\ (3092,1245,351,36,1)$\\
$6$ & $132;\ 792$ & $4719;\ (20163,8151)$ & $10394;\ (38652,16906,5807,945,54)$\\
\bottomrule
\end{tabular}
\caption{The rank $n(g,r)$ of the lattice of invariants in $V^{\otimes2r}$ and the coefficients $B_i(g,r)$
of the index formula \eqref{eq:lat-index}.}\label{tab:lat-B}
\end{table}

\subsection{Coordinates of pairing tensors}\label{ss:lat-coord}

All arguments are carried out in coordinates with respect to the basis of $M^{\otimes2r}$ formed by the pure
tensors of basis vectors. The coordinates of the tensors $P_N$ are $0$ or $\pm$ the inverse of a product of
elementary divisors, and this product depends only on the basis tensor; this simple fact makes it possible
to treat perfect and non-perfect forms together.

The $2g$ vectors $x_1,y_1,\dots,x_g,y_g$ are called \emph{letters}; the letters $x_i$ and $y_i$ have
\emph{colour} $i$. A \emph{word} on a finite set $S$ of slots is a map $w$ from $S$ to the set of letters,
$s\mapsto w_s$, and
\[
 e_w=\bigotimes_{s\in S}w_s\in M^{\otimes S},\qquad
 D(w)=\prod_{i=1}^g d_i^{\,\#\{s\in S:\ w_s=x_i\}} .
\]
The $e_w$ form a $\Zl$-basis of $M^{\otimes S}$ and a $\Ql$-basis of $V^{\otimes S}$. For two letters put
$\varepsilon(x_i,y_i)=1$, $\varepsilon(y_i,x_i)=-1$ and $\varepsilon(z,z')=0$ in all other cases, and for a
word $w$ and a matching $N$ of $S$
\begin{equation}\label{eq:lat-eps}
 \varepsilon(w,N)=\prod_{(o,q)\in N}\varepsilon(w_o,w_q)\in\{0,1,-1\}.
\end{equation}
Thus $\varepsilon(w,N)\ne0$ exactly when every arc of $N$ joins a slot carrying $x_i$ and a slot carrying $y_i$
for one and the same colour $i$; then $N$ is said to be \emph{compatible} with $w$, and $\varepsilon(w,N)$ is
$-1$ to the number of arcs with a letter $y$ at the opening.

\begin{lemma}[Coordinates]\label{lem:lat-coord}
Let $N$ be a matching of $S$.
\begin{enumerate}
\item $P_N=\sum_w\varepsilon(w,N)\,D(w)^{-1}\,e_w$, the sum over all words $w$ on $S$.
\item Let $c_N\in\Ql$ for the matchings $N$ of $\{1,\dots,2r\}$. Then $\sum_Nc_NP_N\in M^{\otimes2r}$ if and
 only if
 \begin{equation}\label{eq:lat-criterion}
  \sum_N\varepsilon(w,N)\,c_N\in D(w)\,\Zl\qquad\text{for every word $w$ on $\{1,\dots,2r\}$.}
 \end{equation}
\item Let $M^\natural=\bigoplus_i\bigl(\Zl\,d_i^{-1}x_i\oplus\Zl\,y_i\bigr)\supset M$. The form is perfect on
 $M^\natural$, the inverse pairing of $M^\natural\otimes\Ql=V$ is $P$, the tensors $e_w^\natural=D(w)^{-1}e_w$
 form a $\Zl$-basis of $(M^\natural)^{\otimes S}$, and $P_N=\sum_w\varepsilon(w,N)\,e^\natural_w$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By \eqref{eq:lat-P}, $P=\sum_{z,z'}\varepsilon(z,z')\,d(z,z')^{-1}\,z\otimes z'$, the sum over all pairs of
letters, where $d(z,z')=d_i$ if $\{z,z'\}=\{x_i,y_i\}$. Multiplying over the arcs of $N$ gives
$P_N=\sum_w\varepsilon(w,N)\prod_{(o,q)\in N}d(w_o,w_q)^{-1}e_w$, and when $\varepsilon(w,N)\ne0$ every arc
carries exactly one letter $x_i$, of the colour $i$ of the arc, so the product of the $d(w_o,w_q)$ is $D(w)$.
(2) follows from (1), because the $e_w$ form a basis of $M^{\otimes2r}$. (3) The vectors $d_i^{-1}x_i,y_i$
satisfy \eqref{eq:lat-basis} with all elementary divisors equal to~$1$, and \eqref{eq:lat-P} reads
$P=\sum_i\bigl((d_i^{-1}x_i)\otimes y_i-y_i\otimes(d_i^{-1}x_i)\bigr)$; the rest is a reformulation of~(1).
\end{proof}

\subsection{The first fundamental theorem over an infinite field}\label{ss:lat-fft}

The invariants of the symplectic group in tensor space are spanned by the tensors $P_N$. In characteristic
zero this is the classical first fundamental theorem~\cite{Weyl}, \cite[Section~5.3.2, Theorem~5.3.3]{GoodmanWallach}. It
is needed below both over $\Ql$ and over $\Flbar$, and both cases follow from the Schur--Weyl duality of Dipper,
Doty and Hu for the symplectic group over an arbitrary infinite field. Since that theorem is stated for the
commutant of the group in $\End(E^{\otimes r})$, the translation into a statement on invariant tensors is
written out.

In this subsection $K$ is a field and $E$ is a $K$-vector space of dimension $2g$ with a nondegenerate
alternating form $\langle\ ,\ \rangle$, and $\Sp(E)$ is the group of $K$-linear automorphisms of $E$ preserving
the form. A basis $x_i,y_i$ of $E$ with $\langle x_i,y_i\rangle=1$ and the other products zero exists, and
$P=\sum_i(x_i\otimes y_i-y_i\otimes x_i)$ and the tensors $P_N\in E^{\otimes2r}$ are defined as in
\cref{def:lat-pairing,def:lat-matchings}; \cref{lem:lat-P} applies.

\begin{theorem}[Dipper--Doty--Hu {\cite[Theorem~1.4]{DipperDotyHu}}]\label{thm:lat-ddh}
Let $K$ be an infinite field and $r\ge1$. For $1\le j\le r-1$ let $s_j$ and $e_j$ be the endomorphisms of
$E^{\otimes r}$ given by
\begin{align*}
 s_j(c_1\otimes\dots\otimes c_r)&=c_1\otimes\dots\otimes c_{j-1}\otimes c_{j+1}\otimes c_j\otimes c_{j+2}\otimes\dots\otimes c_r,\\
 e_j(c_1\otimes\dots\otimes c_r)&=\langle c_j,c_{j+1}\rangle\;c_1\otimes\dots\otimes c_{j-1}\otimes P\otimes c_{j+2}\otimes\dots\otimes c_r .
\end{align*}
Then the algebra $\End_{K\Sp(E)}(E^{\otimes r})$ of endomorphisms of $E^{\otimes r}$ commuting with $\Sp(E)$ is
generated, as a $K$-algebra with unit, by $s_1,\dots,s_{r-1},e_1,\dots,e_{r-1}$.
\end{theorem}

In~\cite{DipperDotyHu} the theorem is stated as the surjectivity of the homomorphism from the Brauer algebra
with parameter $-2g$ onto $\End_{K\Sp(E)}(E^{\otimes r})$; the Brauer algebra is generated by elements whose
images are $-s_j$ and $-e_j$ in the present notation (in the basis $v_i=x_i$, $v_{2g+1-i}=y_i$ used there), and
this is the statement above. The field $K$ may have any characteristic, including two.

\begin{proposition}[First fundamental theorem in tensor form]\label{prop:lat-fft}
Let $K$ be an infinite field. For every $r\ge0$,
\[
 \bigl(E^{\otimes2r}\bigr)^{\Sp(E)}=\sum_NK\,P_N ,
\]
the sum over all matchings $N$ of $\{1,\dots,2r\}$. If the characteristic of $K$ is not two, then
$(E^{\otimes n})^{\Sp(E)}=0$ for odd $n$.
\end{proposition}
\begin{proof}
The element $-\id$ of $\Sp(E)$ acts on $E^{\otimes n}$ by $(-1)^n$, which gives the last assertion. Let
$\mathcal{P}=\sum_NK\,P_N$; it is contained in the invariants by \cref{lem:lat-P}(4). For the converse let
$r\ge1$ and consider the $K$-linear map
\[
 \Theta\colon E^{\otimes2r}\to\End_K(E^{\otimes r}),\qquad
 \Theta(a_1\otimes\dots\otimes a_r\otimes b_1\otimes\dots\otimes b_r)(c_1\otimes\dots\otimes c_r)
 =\prod_{i=1}^r\langle b_i,c_i\rangle\;a_1\otimes\dots\otimes a_r .
\]
It is an isomorphism, because $b\mapsto\langle b,\cdot\rangle$ is an isomorphism from $E$ onto its dual. For
$\sigma\in\Sp(E)$,
\begin{align*}
 \Theta(\sigma a_1\otimes\dots\otimes\sigma b_r)(c_1\otimes\dots\otimes c_r)
 &=\prod_i\langle\sigma b_i,c_i\rangle\;\sigma a_1\otimes\dots\otimes\sigma a_r\\
 &=\prod_i\langle b_i,\sigma^{-1}c_i\rangle\;\sigma^{\otimes r}(a_1\otimes\dots\otimes a_r)\\
 &=\sigma^{\otimes r}\Bigl(\Theta(a_1\otimes\dots\otimes b_r)\bigl(\sigma^{-1}c_1\otimes\dots\otimes\sigma^{-1}c_r\bigr)\Bigr),
\end{align*}
that is, $\Theta(\sigma^{\otimes2r}\tau)=\sigma^{\otimes r}\,\Theta(\tau)\,(\sigma^{\otimes r})^{-1}$. Hence
$\Theta$ maps $(E^{\otimes2r})^{\Sp(E)}$ onto $\End_{K\Sp(E)}(E^{\otimes r})$, and it suffices to show that
$\Theta(\mathcal{P})$ contains this algebra. By \cref{thm:lat-ddh} this follows from the three facts below.

\emph{Fact 1: $\Theta(\mathcal{P})$ contains the identity.} Let $N_0=\{(i,r+i):1\le i\le r\}$ and write
$P=\sum_\kappa P'_\kappa\otimes P''_\kappa$. Then
\[
 \Theta(P_{N_0})(c_1\otimes\dots\otimes c_r)=\bigotimes_{i=1}^r\Bigl(\sum_\kappa\langle P''_\kappa,c_i\rangle P'_\kappa\Bigr)
 =\bigotimes_{i=1}^r(\id\otimes\langle\cdot,c_i\rangle)(P)=(-1)^r\,c_1\otimes\dots\otimes c_r
\]
by \cref{lem:lat-P}(1).

\emph{Fact 2: $\Theta(\mathcal{P})\,s_j\subset\Theta(\mathcal{P})$.} For a pure tensor $\tau=a\otimes b$ as
above, $\Theta(\tau)\circ s_j$ sends $c_1\otimes\dots\otimes c_r$ to
$\langle b_j,c_{j+1}\rangle\langle b_{j+1},c_j\rangle\prod_{i\ne j,j+1}\langle b_i,c_i\rangle\,a$, which is
$\Theta(\tau')(c)$ for the tensor $\tau'$ obtained from $\tau$ by exchanging the slots $r+j$ and $r+j+1$. The
exchange of two consecutive slots $s,s+1$ maps $P_N$ to $-P_N$ if $(s,s+1)$ is an arc of $N$, by
\cref{lem:lat-P}(3), and otherwise to $P_{N'}$, where $N'$ is the image of $N$ under the transposition of $s$
and $s+1$: the order of the two endpoints of every arc is preserved, so the first factor of each $P$ is still at
the opening. Hence the exchange preserves $\mathcal{P}$.

\emph{Fact 3: $\Theta(\mathcal{P})\,e_j\subset\Theta(\mathcal{P})$.} First, for $b,b'\in E$,
\begin{equation}\label{eq:lat-contract}
 (\langle b,\cdot\rangle\otimes\langle b',\cdot\rangle)(P)=\bigl\langle b',(\langle b,\cdot\rangle\otimes\id)(P)\bigr\rangle
 =\langle b',-b\rangle=\langle b,b'\rangle,
 \qquad
 (\langle\cdot,b\rangle\otimes\langle\cdot,b'\rangle)(P)=\langle b,b'\rangle ,
\end{equation}
by \cref{lem:lat-P}(1); the second identity follows from the first by two changes of sign. For
$\tau=a\otimes b$,
\begin{align*}
 \bigl(\Theta(\tau)\circ e_j\bigr)(c_1\otimes\dots\otimes c_r)
 &=\langle c_j,c_{j+1}\rangle\,(\langle b_j,\cdot\rangle\otimes\langle b_{j+1},\cdot\rangle)(P)\prod_{i\ne j,j+1}\langle b_i,c_i\rangle\;a\\
 &=\langle c_j,c_{j+1}\rangle\,\langle b_j,b_{j+1}\rangle\prod_{i\ne j,j+1}\langle b_i,c_i\rangle\;a .
\end{align*}
Let $F_s$ be the endomorphism of $E^{\otimes2r}$ that contracts the slots $s$ and $s+1$ with the form and
inserts $P$ in these two slots. Then $F_{r+j}(\tau)=\langle b_j,b_{j+1}\rangle\,a\otimes b_1\otimes\dots\otimes
b_{j-1}\otimes P\otimes b_{j+2}\otimes\dots\otimes b_r$ and, by the second identity of \eqref{eq:lat-contract},
\begin{align*}
 \Theta\bigl(F_{r+j}\tau\bigr)(c_1\otimes\dots\otimes c_r)
 &=\langle b_j,b_{j+1}\rangle\,(\langle\cdot,c_j\rangle\otimes\langle\cdot,c_{j+1}\rangle)(P)\prod_{i\ne j,j+1}\langle b_i,c_i\rangle\;a\\
 &=\bigl(\Theta(\tau)\circ e_j\bigr)(c_1\otimes\dots\otimes c_r).
\end{align*}
So $\Theta(\tau)\circ e_j=\Theta(F_{r+j}\tau)$ for all $\tau$, and it remains to see that $F_s$ preserves
$\mathcal{P}$. If $(s,s+1)$ is an arc of $N$, the contraction of $P$ with the form is
$\sum_i(\langle x_i,y_i\rangle-\langle y_i,x_i\rangle)=2g$, and $F_s(P_N)=2g\,P_N$. Otherwise $s$ and $s+1$
belong to two different arcs $\{s,\bar s\}$ and $\{s+1,\bar t\}$. By antisymmetry of $P$, the product of the
two corresponding factors of $P_N$ is, up to sign, $\sum_{\kappa,\kappa'}P'_\kappa\otimes P''_\kappa\otimes
P'_{\kappa'}\otimes P''_{\kappa'}$ with the four factors in the slots $s,\bar s,s+1,\bar t$ respectively. Its
contraction in the slots $s,s+1$ is
\[
 \sum_{\kappa'}\Bigl(\sum_\kappa\langle P'_\kappa,P'_{\kappa'}\rangle P''_\kappa\Bigr)\otimes P''_{\kappa'}
 =\sum_{\kappa'}\bigl(\langle\cdot,P'_{\kappa'}\rangle\otimes\id\bigr)(P)\otimes P''_{\kappa'}
 =\sum_{\kappa'}P'_{\kappa'}\otimes P''_{\kappa'}=P,
\]
with first factor in slot $\bar s$ and second factor in slot $\bar t$; here
$(\langle\cdot,v\rangle\otimes\id)(P)=-(\langle v,\cdot\rangle\otimes\id)(P)=v$ was used. Hence $F_s(P_N)=\pm
P_{N'}$, where $N'$ is obtained from $N$ by replacing the two arcs by $\{\bar s,\bar t\}$ and $\{s,s+1\}$.

By Facts 1--3 the subspace $\Theta(\mathcal{P})$ contains the identity and is stable under right
multiplication by the generators $s_j,e_j$; hence it contains all products of generators and the algebra they
generate.
\end{proof}

\subsection{Pfaffian tensors and straightening}\label{ss:lat-pfaff}

The linear relations among the tensors $P_N$ come from the vanishing of an alternating tensor in more than
$2g$ slots. The Pfaffian tensors of \cref{def:lat-tableaux} make this explicit, and their coordinates are
computed once and for all, because they are used again for non-perfect forms in \cref{ss:lat-standard}.

A permutation $\pi$ of a set $S$ of slots acts on $V^{\otimes S}$ by moving the factor in slot $s$ to slot
$\pi(s)$; for a word $w$ on $S$ this gives $\pi\cdot e_w=e_{\pi\cdot w}$, where $\pi\cdot w$ is the word with
the letter $w_s$ in slot $\pi(s)$.

\begin{lemma}[Pfaffian tensors]\label{lem:lat-pf}
Let $S$ be a set of $2j$ slots, $j\ge1$.
\begin{enumerate}
\item $\mathrm{Pf}_S$ is alternating: $\pi\cdot\mathrm{Pf}_S=\mathrm{sgn}(\pi)\,\mathrm{Pf}_S$ for every
 permutation $\pi$ of $S$.
\item For a set $C\subset\{1,\dots,g\}$ of $j$ colours let $\Omega_S(C)$ be the set of words on $S$ whose
 letters are, without repetition, the $2j$ letters $x_i,y_i$, $i\in C$. For $w\in\Omega_S(C)$ let
 $\mathrm{sgn}(w)$ be the sign of the permutation of $S$ that carries the word
 $x_{i_1}y_{i_1}x_{i_2}y_{i_2}\cdots x_{i_j}y_{i_j}$, $i_1<\dots<i_j$ the elements of $C$, written in the slots
 of $S$ in increasing order, to the word $w$. Then, with $d_C=\prod_{i\in C}d_i$,
 \begin{equation}\label{eq:lat-pf}
  \mathrm{Pf}_S=\sum_{|C|=j}\ \frac1{d_C}\sum_{w\in\Omega_S(C)}\mathrm{sgn}(w)\,e_w .
 \end{equation}
\item If $j>g$, then $\mathrm{Pf}_S=0$.
\item If $j\le g$, then $m_j\,\mathrm{Pf}_S\in M^{\otimes S}$, where $m_j=d_gd_{g-1}\cdots d_{g-j+1}$. Its
 coordinate at $e_w$, $w\in\Omega_S(C)$, is $\mathrm{sgn}(w)\,m_j/d_C\in\Zl$, which is a unit if and only
 if $\sum_{i\in C}k_i=k_g+k_{g-1}+\dots+k_{g-j+1}$; this holds for $C=\{g-j+1,\dots,g\}$. In particular $m_j$
 is the least power of $\ell$ that multiplies $\mathrm{Pf}_S$ into $M^{\otimes S}$.
\end{enumerate}
\end{lemma}
\begin{proof}
One may take $S=\{1,\dots,2j\}$. (1) Let $N_0=\{(1,2),(3,4),\dots,(2j-1,2j)\}$, so that $P_{N_0}=P^{\otimes j}$,
and let $\mathrm{Alt}=\sum_{\pi\in\mathfrak{S}_{2j}}\mathrm{sgn}(\pi)\,\pi$. The claim is that
\begin{equation}\label{eq:lat-alt}
 \mathrm{Alt}\bigl(P^{\otimes j}\bigr)=2^j\,j!\ \mathrm{Pf}_S .
\end{equation}
Since $\pi'\cdot\mathrm{Alt}(\tau)=\mathrm{sgn}(\pi')\mathrm{Alt}(\tau)$ for every tensor $\tau$, and $2^jj!\ne0$
in $\Ql$, this proves~(1). For a matching $N$ and a permutation $\pi$, the tensor $\pi\cdot P_N$ has a factor
$P$ in the slots $\pi(o),\pi(q)$ for each arc $(o,q)$ of $N$, with first factor in slot $\pi(o)$; by
antisymmetry of $P$,
\[
 \pi\cdot P_N=(-1)^{\#\{(o,q)\in N:\ \pi(o)>\pi(q)\}}\,P_{\pi(N)},\qquad \pi(N)=\bigl\{\{\pi(o),\pi(q)\}:(o,q)\in N\bigr\}.
\]
Hence $\mathrm{Alt}(P_{N_0})=\sum_\pi\theta(\pi)P_{\pi(N_0)}$ with
$\theta(\pi)=\mathrm{sgn}(\pi)(-1)^{\#\{i:\ \pi(2i-1)>\pi(2i)\}}$. The permutations $\pi$ with $\pi(N_0)=N$ form
a coset $\pi_NB$ of the stabiliser $B$ of $N_0$, a group of order $2^jj!$ generated by the transpositions
$(2i-1\ \,2i)$ and by the permutations $\beta_\vartheta$, $\vartheta\in\mathfrak{S}_j$, with
$\beta_\vartheta(2i-1)=2\vartheta(i)-1$ and $\beta_\vartheta(2i)=2\vartheta(i)$. The function $\theta$ is
invariant under right multiplication by $B$: multiplying $\pi$ by $(2i-1\ \,2i)$ changes both
$\mathrm{sgn}(\pi)$ and the parity of $\#\{i:\pi(2i-1)>\pi(2i)\}$; multiplying by $\beta_\vartheta$ changes
neither, because $\beta_\vartheta$ is even (a transposition $\vartheta$ gives a product of two transpositions)
and permutes the pairs $\{2i-1,2i\}$. Therefore
\[
 \mathrm{Alt}(P_{N_0})=2^jj!\sum_N\theta(\pi_N)P_N ,
\]
where one may take for $\pi_N$ the permutation with $\pi_N(2i-1)=o_i$, $\pi_N(2i)=q_i$, the arcs
$(o_1,q_1),\dots,(o_j,q_j)$ of $N$ being numbered so that $o_1<\dots<o_j$. Then $\theta(\pi_N)=\mathrm{sgn}(\pi_N)$
is $-1$ to the number of inversions of the sequence $o_1,q_1,o_2,q_2,\dots,o_j,q_j$. For $i<i'$ the entries
$o_i,o_{i'}$ and $o_i,q_{i'}$ are never inverted, since $o_i<o_{i'}<q_{i'}$; the entries $q_i,o_{i'}$ and
$q_i,q_{i'}$ give no inversion if $q_i<o_{i'}$ (disjoint arcs), one inversion if $o_{i'}<q_i<q_{i'}$ (crossing
arcs) and two inversions if $q_{i'}<q_i$ (nested arcs). So $\theta(\pi_N)=(-1)^{\mathrm{cr}(N)}$, which is
\eqref{eq:lat-alt}.

(2) Let $c_w$ be the coordinate of $\mathrm{Pf}_S$ at $e_w$. By~(1), $c_{\pi\cdot w}=\mathrm{sgn}(\pi)c_w$. If
the word $w$ has the same letter in two slots, the transposition of these slots fixes $w$, so $c_w=-c_w=0$.
Let the letters of $w$ be distinct. By \cref{lem:lat-coord}(1),
$c_w=D(w)^{-1}\sum_N(-1)^{\mathrm{cr}(N)}\varepsilon(w,N)$, and a matching compatible with $w$ must join the
slot of each letter $x_i$ of $w$ to the slot of $y_i$. So $c_w=0$ unless $w\in\Omega_S(C)$ for a set $C$ of
$j$ colours, and then exactly one matching $N_w$ is compatible with $w$, $D(w)=d_C$ and
$c_w=\pm d_C^{-1}$. For the word $w^0=x_{i_1}y_{i_1}\cdots x_{i_j}y_{i_j}$ the compatible matching is $N_0$,
with $\mathrm{cr}(N_0)=0$ and $\varepsilon(w^0,N_0)=1$, so $c_{w^0}=d_C^{-1}$; for $w=\pi\cdot w^0$ this gives
$c_w=\mathrm{sgn}(\pi)d_C^{-1}=\mathrm{sgn}(w)\,d_C^{-1}$.

(3) If $j>g$ there is no set of $j$ colours, and the sum \eqref{eq:lat-pf} is empty. (4) For $|C|=j$ the
integer $\sum_{i\in C}k_i$ is at most the sum $k_g+\dots+k_{g-j+1}$ of the $j$ largest of the $k_i$, so
$d_C$ divides $m_j$, with equality for $C=\{g-j+1,\dots,g\}$. The assertions follow from~\eqref{eq:lat-pf}.
\end{proof}

\begin{corollary}[Pfaffian relation]\label{cor:lat-pfrel}
For every set $S$ of $2g+2$ slots, $\sum_N(-1)^{\mathrm{cr}(N)}P_N=0$, the sum over the matchings of $S$.
\end{corollary}

For a matching $N$ of a set $S$ of integers put
\[
 \mathrm{sq}(N)=\sum_{(o,q)\in N}(q-o)^2 .
\]
The \emph{rainbow} of a set $S=\{s_1<s_2<\dots<s_{2m}\}$ is the matching $\{(s_i,s_{2m+1-i}):1\le i\le m\}$.

\begin{lemma}[The rainbow maximises the squared length]\label{lem:lat-rainbow}
Let $S$ be a set of $2m$ integers, $m\ge1$. The rainbow of $S$ is the only matching of $S$ all of whose arcs are
mutually nested, and $\mathrm{sq}(N)<\mathrm{sq}(\text{rainbow})$ for every other matching $N$ of $S$.
\end{lemma}
\begin{proof}
If the $m$ arcs of a matching are mutually nested, their openings and closings satisfy
$o_1<\dots<o_m<q_m<\dots<q_1$ for a suitable numbering, so $o_i=s_i$ and $q_i=s_{2m+1-i}$. Let $N$ be a matching
with two arcs that are not nested, and let $a<b<c<d$ be their four endpoints. The two arcs are either
$(a,c),(b,d)$ or $(a,b),(c,d)$. Replacing them by $(a,d),(b,c)$ changes $\mathrm{sq}$ by
\begin{align*}
 (d-a)^2+(c-b)^2-(c-a)^2-(d-b)^2&=2(b-a)(d-c)>0\qquad\text{in the first case,}\\
 (d-a)^2+(c-b)^2-(b-a)^2-(d-c)^2&=2(c-a)(d-b)>0\qquad\text{in the second case.}
\end{align*} So a matching that maximises $\mathrm{sq}$, which exists because there are finitely many
matchings, has all its arcs mutually nested, and is the rainbow.
\end{proof}

\begin{proposition}[Straightening]\label{prop:lat-straight}
Every $P_N$, $N$ a matching of $\{1,\dots,2r\}$, is a linear combination with coefficients in $\ZZ$ of tensors
$P_{N'}$ with $N'\in\mathcal{N}_g(r)$.
\end{proposition}
\begin{proof}
Induction on the integer $\mathrm{sq}(N)$. If $N\in\mathcal{N}_g(r)$ there is nothing to prove. Otherwise $N$
contains $g+1$ mutually nested arcs; let $S$ be the set of their $2g+2$ endpoints and $N_1$ the matching of
the complement of $S$ formed by the other arcs of $N$. By \cref{lem:lat-rainbow} the $g+1$ arcs form the
rainbow $R$ of $S$, which has no crossing. Multiplying the relation of \cref{cor:lat-pfrel} for $S$ by
$P_{N_1}$ gives
\[
 P_N=P_R\,P_{N_1}=-\sum_{N'\ne R}(-1)^{\mathrm{cr}(N')}\,P_{N'\cup N_1},
\]
the sum over the matchings $N'\ne R$ of $S$, and
$\mathrm{sq}(N'\cup N_1)=\mathrm{sq}(N')+\mathrm{sq}(N_1)<\mathrm{sq}(R)+\mathrm{sq}(N_1)=\mathrm{sq}(N)$ by
\cref{lem:lat-rainbow}. The induction hypothesis applies to each $N'\cup N_1$.
\end{proof}

\subsection{The height colouring and the triangular minor}\label{ss:lat-height}

Linear independence and integrality are read off from a square submatrix of the matrix of coordinates. Its
rows are indexed by words attached to the matchings of $\mathcal{N}_g(r)$ by means of a colouring of the arcs
with the $g$ available colours in which nested arcs receive different colours.

\begin{definition}[Height]\label{def:lat-height}
Let $N$ be a matching. The \emph{height} $\mathrm{ht}(\alpha)$ of an arc $\alpha\in N$ is the largest integer
$h\ge1$ for which there are arcs $\alpha_1,\dots,\alpha_h=\alpha$ of $N$ such that $\alpha_i$ encloses
$\alpha_{i+1}$ for $1\le i<h$.
\end{definition}

\begin{lemma}\label{lem:lat-height}
\begin{enumerate}
\item If $\alpha$ encloses $\beta$, then $\mathrm{ht}(\beta)\ge\mathrm{ht}(\alpha)+1$. Hence two arcs of the same
 height are not nested.
\item The largest height of an arc of $N$ is the largest number of mutually nested arcs of $N$. In particular
 $1\le\mathrm{ht}(\alpha)\le g$ for every arc $\alpha$ of a matching $N\in\mathcal{N}_g(r)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Enclosure is transitive. (1) A chain $\alpha_1,\dots,\alpha_h=\alpha$ as in the definition can be prolonged by
$\beta$. (2) The arcs of a chain as in the definition are mutually nested by transitivity; conversely, mutually
nested arcs, ordered by their openings, form such a chain ending at the innermost arc.
\end{proof}

\begin{remark}\label{rem:lat-depth}
The colouring by the height is the one used in the proof of the dual of Dilworth's
theorem~\cite{Mirsky}. It must not be replaced by the rule ``one plus the number of arcs enclosing $\alpha$'':
that number can exceed $g$ on $\mathcal{N}_g(r)$ as soon as $g\ge2$ and $r\ge g+1$. For example the matching
\[
 \{(1,g+3),(2,g+4),\dots,(g,2g+2),(g+1,g+2)\}
\]
of $\{1,\dots,2g+2\}$ consists of $g$ mutually crossing arcs and one arc enclosed by all of them; it has no
three mutually nested arcs, so it lies in $\mathcal{N}_g(g+1)$ for $g\ge2$, but its innermost arc is enclosed
by $g$ arcs and would receive the colour $g+1$, for which there is no letter. Its height is $2$. For $g=2$ this
is the matching $\{(1,5),(2,6),(3,4)\}$.
\end{remark}

\begin{definition}[Word of a matching]\label{def:lat-word}
For $N\in\mathcal{N}_g(r)$ let $w_N$ be the word on $\{1,\dots,2r\}$ with the letter $x_{\mathrm{ht}(\alpha)}$ at
the opening and the letter $y_{\mathrm{ht}(\alpha)}$ at the closing of every arc $\alpha$ of $N$. For a matching
$N$ let $\mathrm{os}(N)=\sum_{\alpha\in N}o(\alpha)$ be the sum of its openings.
\end{definition}

\begin{lemma}[Sorting decreases inversions]\label{lem:lat-sort}
Let $q=(q_1,\dots,q_r)$ be a sequence of distinct integers, $I\subset\{1,\dots,r\}$, and let $q^I$ be the
sequence obtained from $q$ by rearranging the entries in the positions of $I$ in increasing order, the other
entries being unchanged. Then $q^I$ has at most as many inversions as $q$, and strictly fewer unless $q^I=q$.
\end{lemma}
\begin{proof}
If $q^I\ne q$ there are two positions $i<j$ of $I$, consecutive in $I$, with $q_i>q_j$. Exchange the entries in
the positions $i$ and $j$. The pair $(i,j)$ is no longer an inversion. For a position $l$ with $l<i$ or $l>j$
the number of inversions among the pairs $\{l,i\},\{l,j\}$ is unchanged. For $i<l<j$ put $a=q_i>b=q_j$ and
$c=q_l$: before the exchange the pairs $(i,l),(l,j)$ are inversions when $a>c$, respectively $c>b$; after the
exchange, when $b>c$, respectively $c>a$. If $c>a$ or $c<b$ exactly one of the two pairs is an inversion before
and after; if $a>c>b$ both are inversions before and none after. So the exchange strictly decreases the number
of inversions. Repeating it, one reaches $q^I$ after finitely many steps.
\end{proof}

\begin{proposition}[Triangularity]\label{prop:lat-tri}
Let $N\in\mathcal{N}_g(r)$ and let $N'$ be a matching of $\{1,\dots,2r\}$ compatible with the word $w_N$. Then:
\begin{enumerate}
\item $\mathrm{os}(N')\le\mathrm{os}(N)$, with equality if and only if $N'$ and $N$ have the same openings;
\item if $\mathrm{os}(N')=\mathrm{os}(N)$ and $N'\ne N$, then $\mathrm{ne}(N')>\mathrm{ne}(N)$;
\item $\varepsilon(w_N,N)=1$.
\end{enumerate}
The same holds for the word $w_{N,\kappa}$ defined as $w_N$ with the height replaced by any map $\kappa$ from
the set of arcs of $N$ to $\{1,\dots,g\}$ such that $\kappa(\alpha)\ne\kappa(\beta)$ whenever $\alpha$ and
$\beta$ are nested.
\end{proposition}
\begin{proof}
Only the property that nested arcs have different colours is used. (3) $N$ is compatible with $w_N$ and all its
arcs have the letter $x$ at the opening. (1) For a colour $i$ let $X_i$ and $Y_i$ be the sets of slots where
$w_N$ has the letter $x_i$, respectively $y_i$; these are the openings, respectively the closings, of the arcs
of $N$ of colour $i$. Since $N'$ is compatible with $w_N$, it defines for every $i$ a bijection
$\beta_i\colon X_i\to Y_i$ such that the arcs of $N'$ are the sets $\{s,\beta_i(s)\}$, $s\in X_i$. Hence
\[
 \mathrm{os}(N')=\sum_i\sum_{s\in X_i}\min\bigl(s,\beta_i(s)\bigr)\le\sum_i\sum_{s\in X_i}s=\mathrm{os}(N),
\]
with equality if and only if $s<\beta_i(s)$ for all $s$, that is, if and only if the openings of $N'$ are the
slots of $\bigcup_iX_i$, the openings of $N$.

(2) Assume equality in~(1). Let $o_1<\dots<o_r$ be the common openings, and let $q_l$ and $q'_l$ be the closings
of the arcs of $N$ and of $N'$ with opening $o_l$. For $l<l'$ the arcs of $N$ with openings $o_l,o_{l'}$ are
nested if and only if $q_l>q_{l'}$; so $\mathrm{ne}(N)$ is the number of inversions of $(q_1,\dots,q_r)$, and
likewise $\mathrm{ne}(N')$ is the number of inversions of $(q'_1,\dots,q'_r)$. Let $I_i$ be the set of indices
$l$ with $o_l\in X_i$. Both $(q_l)_{l\in I_i}$ and $(q'_l)_{l\in I_i}$ enumerate $Y_i$, and $(q_l)_{l\in I_i}$ is
increasing because two arcs of $N$ of the same colour are not nested. Thus $(q_l)$ is obtained from $(q'_l)$
by sorting the entries in the positions of $I_i$, successively for $i=1,\dots,g$; these sets of positions are
disjoint. By \cref{lem:lat-sort} the number of inversions does not increase at any step, and it decreases
strictly at some step unless $(q'_l)=(q_l)$, that is, unless $N'=N$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lat-basis}]
(1) By \cref{prop:lat-fft} for $K=\Ql$ and $E=V$, the invariants vanish in odd degree and are spanned in degree
$2r$ by the tensors $P_N$, hence, by \cref{prop:lat-straight}, by those with $N\in\mathcal{N}_g(r)$, and every
$P_N$ is an integral combination of these. Choose a total order on $\mathcal{N}_g(r)$ such that $N'$ precedes
$N$ whenever $\mathrm{os}(N')<\mathrm{os}(N)$, or $\mathrm{os}(N')=\mathrm{os}(N)$ and
$\mathrm{ne}(N')>\mathrm{ne}(N)$. By \cref{prop:lat-tri} the square matrix
\begin{equation}\label{eq:lat-minor}
 \mathcal{E}=\bigl(\varepsilon(w_N,N')\bigr)_{N,N'\in\mathcal{N}_g(r)}
\end{equation}
has entries in $\{0,1,-1\}$, diagonal entries $1$, and $\varepsilon(w_N,N')=0$ unless $N'=N$ or $N'$ precedes
$N$: it is lower unitriangular, hence invertible over $\ZZ$. If $\sum_{N'}c_{N'}P_{N'}=0$ with
$c_{N'}\in\Ql$, the coordinate at $e_{w_N}$ gives, by \cref{lem:lat-coord}(1),
$D(w_N)^{-1}\sum_{N'}\varepsilon(w_N,N')c_{N'}=0$ for every $N$, that is $\mathcal{E}c=0$, so $c=0$. This proves
the linear independence, and the description of $L_r$.

(2) If $\tau=\sum_{N'}c_{N'}P_{N'}\in M^{\otimes2r}$, then by \eqref{eq:lat-criterion} applied to the words $w_N$
\[
 (\mathcal{E}c)_N=\sum_{N'}\varepsilon(w_N,N')\,c_{N'}\in D(w_N)\Zl\subset\Zl\qquad(N\in\mathcal{N}_g(r)),
\]
and $c=\mathcal{E}^{-1}(\mathcal{E}c)$ has coordinates in $\Zl$ because $\mathcal{E}^{-1}$ has integer entries.

(3) $\Lambda_r\subset L_r$ is~(2). For every word $w$ compatible with some matching, $D(w)$ is a product of $r$
elementary divisors, hence divides $d_g^{\,r}$; by \cref{lem:lat-coord}(1) the coordinates of $d_g^{\,r}P_N$ are
in $\Zl$, so $d_g^{\,r}L_r\subset\Lambda_r$. If the form is perfect, $d_g=1$.
\end{proof}

\begin{remark}[What the triangular minor gives for non-perfect forms]\label{rem:lat-colbound}
Call a map $\kappa$ as in \cref{prop:lat-tri} a \emph{proper colouring} of $N$, and let
$\delta^-(N)=\max_\kappa\sum_{\alpha\in N}k_{\kappa(\alpha)}$, the maximum over the proper colourings of $N$.
For a proper colouring $\kappa$ the word $w_{N,\kappa}$ has $D(w_{N,\kappa})=\prod_\alpha d_{\kappa(\alpha)}$.
Choosing for every $N$ a colouring $\kappa_N$ that realises the maximum, the matrix
$\mathcal{E}'=(\varepsilon(w_{N,\kappa_N},N'))$ is again unitriangular, and \eqref{eq:lat-criterion} shows that
every $\sum c_NP_N\in\Lambda_r$ satisfies $(\mathcal{E}'c)_N\in\ell^{\delta^-(N)}\Zl$ for all $N$. Therefore
\begin{equation}\label{eq:lat-colbound}
 v_\ell\,[L_r:\Lambda_r]\ \ge\ \sum_{N\in\mathcal{N}_g(r)}\delta^-(N).
\end{equation}
This is all that the triangular minor yields when the elementary divisors are not units, and it is not the
exact index in general. By \cref{comp:lat-verify}, \eqref{eq:lat-colbound} is an equality for $r\le5$ and $g\le5$, but
for $r=6$, $g=2$ and $(k_1,k_2)=(0,1)$ the right-hand side is $20135$, whereas the index is
$B_1(2,6)=20163$ by \cref{thm:lat-index}. The matching-free description of \cref{thm:lat-index} is therefore
needed.
\end{remark}

\subsection{Perfect forms: a second proof by reduction modulo \texorpdfstring{$\ell$}{l}}\label{ss:lat-ddh}

For a perfect form the equality $\Lambda_r=L_r$ of \cref{thm:lat-basis}(3) can also be obtained without the
triangular minor, from the first fundamental theorem over $\Flbar$ and Nakayama's lemma. This second proof is
valid for every prime $\ell$, including $\ell=2$, and it isolates the only place where perfectness is used:
the reduction of the form modulo $\ell$ must be nondegenerate.

\begin{lemma}[Transvections]\label{lem:lat-transv}
Let $K$ be a field and $E$ a $K$-vector space of dimension $2g$ with a nondegenerate alternating form. For
$u\in E$ and $a\in K$ the map $t_{u,a}(v)=v+a\langle v,u\rangle u$ belongs to $\Sp(E)$, and $\Sp(E)$ is
generated by these maps.
\end{lemma}
\begin{proof}
$\langle t_{u,a}v,t_{u,a}v'\rangle=\langle v,v'\rangle+a\langle v',u\rangle\langle v,u\rangle+a\langle v,u\rangle\langle u,v'\rangle=\langle v,v'\rangle$,
and $t_{u,-a}$ is inverse to $t_{u,a}$ because $\langle u,u\rangle=0$. Let $\mathcal{G}$ be the group generated
by the $t_{u,a}$.

\emph{Step 1: $\mathcal{G}$ is transitive on the nonzero vectors.} Let $v\ne v'$ be nonzero. If
$\langle v,v'\rangle\ne0$, put $u=v-v'$ and $a=\langle v,v'\rangle^{-1}$; then
$t_{u,a}(v)=v+a\langle v,v-v'\rangle(v-v')=v-(v-v')=v'$. If $\langle v,v'\rangle=0$, choose $z$ with
$\langle v,z\rangle\ne0$ and $\langle v',z\rangle\ne0$; this is possible because $E$ is not the union of the
two hyperplanes orthogonal to $v$ and to $v'$. By the first case $v$ can be moved to $z$ and $z$ to $v'$.

\emph{Step 2.} Let $\langle v,v_1\rangle=\langle v,v_2\rangle=1$. Then some element of $\mathcal{G}$ fixes $v$
and maps $v_1$ to $v_2$. If $\langle v_1,v_2\rangle\ne0$, put $u=v_1-v_2$ and
$a=\langle v_1,v_2\rangle^{-1}$: as in Step~1, $t_{u,a}(v_1)=v_2$, and $t_{u,a}(v)=v$ because
$\langle v,u\rangle=1-1=0$. If $\langle v_1,v_2\rangle=0$ and $v_1\ne v_2$, put $z=v+v_1$; then
$\langle v,z\rangle=1$, $\langle v_1,z\rangle=-1$ and $\langle z,v_2\rangle=1$, and the first case applies to
the pairs $(v_1,z)$ and $(z,v_2)$.

\emph{Step 3.} Induction on $g$. Let $\sigma\in\Sp(E)$ and choose $v,v_1$ with $\langle v,v_1\rangle=1$. By
Steps~1 and~2 there is $\tau\in\mathcal{G}$ such that $\tau\sigma$ fixes $v$ and $v_1$. Then $\tau\sigma$ is the
identity on the plane $Kv+Kv_1$ and preserves its orthogonal complement $E'$, of dimension $2g-2$, on which the
form is nondegenerate. If $g=1$ this means $\tau\sigma=\id$. If $g>1$, the restriction of $\tau\sigma$ to $E'$
is, by the induction hypothesis, a product of maps $t_{u,a}$ with $u\in E'$; the same formulas define elements
of $\mathcal{G}$ which are the identity on $Kv+Kv_1$. Hence $\tau\sigma\in\mathcal{G}$ and
$\sigma\in\mathcal{G}$.
\end{proof}

\begin{proposition}[Second proof of $\Lambda_r=L_r$ for perfect forms]\label{prop:lat-nakayama}
Assume that the form on $M$ is perfect. Then $\Lambda_r=\sum_N\Zl\,P_N$, the sum over all matchings of
$\{1,\dots,2r\}$.
\end{proposition}
\begin{proof}
Since the form is perfect, $P\in M\otimes M$ and $L_r\subset\Lambda_r$. Let $\bar M=M/\ell M$, with the reduced
form, which is nondegenerate, let $K=\Flbar$ and $E=\bar M\otimes_{\Fl}K$. The reduction $\bar P$ of $P$ is the
inverse pairing of $E$, and the reduction of $P_N$ is the tensor $\bar P_N$ of $E^{\otimes2r}$ attached to $N$.

\emph{Step 1: the reduction $\bar\lambda\in\bar M^{\otimes2r}$ of every $\lambda\in\Lambda_r$ is fixed by
$\Sp(E)$.} By \cref{lem:lat-transv} it suffices to show that $\bar\lambda$ is fixed by $t_{u,a}$ for $u\in E$,
$a\in K$. Let $\FF_q\subset K$ be a finite field containing $a$ and the coordinates of $u$ in a basis of
$\bar M$, let $F$ be the unramified extension of $\Ql$ with residue field $\FF_q$ and $\mathcal{O}$ its ring of
integers, so that $\mathcal{O}/\ell\mathcal{O}=\FF_q$. Choose $\tilde u\in M\otimes_{\Zl}\mathcal{O}$ and
$\tilde a\in\mathcal{O}$ with reductions $u$ and $a$. The map
$\tilde t(m)=m+\tilde a\langle m,\tilde u\rangle\tilde u$ is an $\mathcal{O}$-linear automorphism of
$M\otimes\mathcal{O}$ preserving the form, and it belongs to $\Sp(V\otimes_{\Ql}F)$. By \cref{prop:lat-fft} over
$\Ql$, $\lambda$ is a $\Ql$-linear combination of the tensors $P_N$, and these are fixed by
$\Sp(V\otimes_{\Ql}F)$ by \cref{lem:lat-P}(4) applied to $V\otimes_{\Ql}F$, whose inverse pairing is $P$. Hence
$\tilde t^{\,\otimes2r}(\lambda)=\lambda$ in $(M\otimes\mathcal{O})^{\otimes2r}$, and reduction modulo $\ell$
gives $t_{u,a}^{\otimes2r}(\bar\lambda)=\bar\lambda$.

\emph{Step 2: $\bar\lambda$ is an $\Fl$-linear combination of the $\bar P_N$.} By Step~1 and
\cref{prop:lat-fft} for the infinite field $K$, $\bar\lambda=\sum_Na_N\bar P_N$ with $a_N\in K$. Since
$\bar\lambda$ and the $\bar P_N$ lie in the $\Fl$-form $\bar M^{\otimes2r}$ of $E^{\otimes2r}$, the
coefficients can be chosen in $\Fl$: a vector of an $\Fl$-vector space that lies in the $K$-span of given
vectors lies in their $\Fl$-span.

\emph{Step 3: Nakayama.} Let $\tilde a_N\in\Zl$ lift $a_N$. Then
$\lambda-\sum_N\tilde a_NP_N\in\ell M^{\otimes2r}$; write it as $\ell\lambda'$ with $\lambda'\in M^{\otimes2r}$.
As $\ell\lambda'$ is invariant, so is $\lambda'$, and $\lambda'\in\Lambda_r$. Thus $\Lambda_r=L_r+\ell\Lambda_r$,
and since $\Lambda_r$ is a finitely generated $\Zl$-module, $\Lambda_r=L_r$ by Nakayama's lemma.
\end{proof}

\begin{remark}\label{rem:lat-nak}
\Cref{prop:lat-nakayama} gives generators but not the basis of \cref{thm:lat-basis}. It uses perfectness in an
essential way: if $k_g>0$ the reduction of the form modulo $\ell$ is degenerate, and the reduction of an
element of $\Lambda_r$ need not be a combination of reductions of pairing tensors. For instance $\Lambda_1$ is
generated by $d_gP$, whose reduction $\sum_{i:\,k_i=k_g}(x_i\otimes y_i-y_i\otimes x_i)$ is a degenerate tensor
when $k_1<k_g$. The integral structure for non-perfect forms is governed by \cref{thm:lat-index}.
\end{remark}

\subsection{Standard Pfaffian monomials}\label{ss:lat-standard}

\Cref{thm:lat-index} is proved here. The idea is the one of standard monomial theory: the Pfaffian monomials
attached to standard tableaux are tested on suitable basis tensors, their \emph{leading words}, on which they
are triangular with unit diagonal. The point that makes the argument work for arbitrary elementary divisors
is that the coordinates of a Pfaffian monomial are $\pm$ inverses of products of elementary divisors, by
\cref{lem:lat-pf}, so that the least multiplier making it integral is visible, and that after multiplication
by it the leading coordinates are still units.

\begin{lemma}\label{lem:lat-count}
For all $g\ge1$ and $r\ge0$ the sets $\mathcal{T}_g(r)$ and $\mathcal{N}_g(r)$ have the same number of
elements.
\end{lemma}
\begin{proof}
The Robinson--Schensted correspondence~\cite{Schensted} associates with a permutation $\sigma$ of
$\{1,\dots,n\}$ a pair $(\mathsf{P}(\sigma),\mathsf{Q}(\sigma))$ of standard tableaux with $n$ boxes and the
same shape, and it is a bijection from the symmetric group onto the set of such pairs. Three classical
properties are used. (a) The number of rows of $\mathsf{P}(\sigma)$ is the length of the longest decreasing
subsequence of $\sigma(1),\dots,\sigma(n)$~\cite{Schensted}. (b) $\mathsf{Q}(\sigma)=\mathsf{P}(\sigma^{-1})$
\cite{Schutzenberger}; hence $\sigma\mapsto\mathsf{P}(\sigma)$ is a bijection from the set of involutions onto
the set of standard tableaux with $n$ boxes. (c) For an involution $\sigma$ the number of fixed points of
$\sigma$ is the number of columns of odd length of $\mathsf{P}(\sigma)$ \cite[p.~127]{Schutzenberger},
\cite[Exercise~7.28(a)]{StanleyEC2}; see also~\cite{Knuth}.

For a matching $N$ of $\{1,\dots,2r\}$ let $\sigma_N$ be the involution exchanging the two endpoints of every
arc. Then $N\mapsto\sigma_N$ is a bijection from the matchings onto the involutions without fixed points, and
by (b) and (c) $N\mapsto\mathsf{P}(\sigma_N)$ is a bijection from the matchings onto the standard tableaux with
$2r$ boxes all of whose columns have even length. By (a) it remains to show that the longest decreasing
subsequence of $\sigma_N(1),\dots,\sigma_N(2r)$ has length $2\varrho$, where $\varrho$ is the largest number of
mutually nested arcs of $N$; then $N\in\mathcal{N}_g(r)$ if and only if $\mathsf{P}(\sigma_N)$ has at most $2g$
rows.

If $o_1<\dots<o_\varrho<q_\varrho<\dots<q_1$ are the endpoints of $\varrho$ mutually nested arcs $(o_i,q_i)$, the values of
$\sigma_N$ at these $2\varrho$ slots are $q_1>\dots>q_\varrho>o_\varrho>\dots>o_1$, a decreasing subsequence of length
$2\varrho$. Conversely let $s_1<\dots<s_m$ be slots with $\sigma_N(s_1)>\dots>\sigma_N(s_m)$. If $s<s'$ are two of
them and both are openings, then $s<s'<\sigma_N(s')<\sigma_N(s)$ and the arc of $s$ encloses the arc of $s'$;
if both are closings, then $\sigma_N(s')<\sigma_N(s)<s<s'$ and the arc of $s'$ encloses the arc of $s$. So the
arcs whose opening is among the $s_i$ are mutually nested, and so are the arcs whose closing is among the
$s_i$; one of these two families has at least $m/2$ elements, hence $m\le2\varrho$.
\end{proof}

For $\mathsf{T}\in\mathcal{T}_g(r)$ with columns $S_1,\dots,S_{\lambda_1}$, $|S_j|=2\eta_j$, a word $w$ on
$\{1,\dots,2r\}$ is called \emph{$\mathsf{T}$-admissible} if for every $j$ the restriction of $w$ to $S_j$
belongs to $\Omega_{S_j}(C_j)$ for a set $C_j=C_j(w)$ of $\eta_j$ colours, in the notation of
\cref{lem:lat-pf}(2). For such a word put
\[
 \mathrm{sgn}_{\mathsf{T}}(w)=\prod_j\mathrm{sgn}\bigl(w|_{S_j}\bigr),
 \qquad
 \mathrm{ct}(w)=(\mathrm{ct}_1,\dots,\mathrm{ct}_g),\quad
 \mathrm{ct}_i(w)=\#\{j:\ g+1-i\in C_j(w)\} ;
\]
$\mathrm{ct}_i(w)$ is the number of slots where $w$ has the letter $x_{g+1-i}$, and also the number of slots
where it has the letter $y_{g+1-i}$. For two sequences $a,b$ of $g$ non-negative integers with the same sum
write $a\trianglelefteq b$ if $a_1+\dots+a_i\le b_1+\dots+b_i$ for all $i$; this is a partial order.

\begin{lemma}[Coordinates of standard Pfaffian monomials]\label{lem:lat-phicoord}
Let $\mathsf{T}\in\mathcal{T}_g(r)$.
\begin{enumerate}
\item $\Phi_{\mathsf{T}}=\sum_w\mathrm{sgn}_{\mathsf{T}}(w)\,D(w)^{-1}e_w$, the sum over the
 $\mathsf{T}$-admissible words, and $D(w)=\prod_jd_{C_j(w)}$.
\item $m_{\mathsf{T}}\Phi_{\mathsf{T}}\in M^{\otimes2r}$. Its coordinate at $e_w$, for a $\mathsf{T}$-admissible
 word $w$, is
 \[
  \mathrm{sgn}_{\mathsf{T}}(w)\prod_j\frac{m_{\eta_j}}{d_{C_j(w)}}\in\Zl ,
 \]
 and it is equal to $\mathrm{sgn}_{\mathsf{T}}(w)$ if $C_j(w)=\{g-\eta_j+1,\dots,g\}$ for all $j$.
\item For every $\mathsf{T}$-admissible word $w$, $\mathrm{ct}(w)\trianglelefteq\mu(\mathsf{T})$, and
 $\mathrm{ct}(w)=\mu(\mathsf{T})$ if and only if $C_j(w)=\{g-\eta_j+1,\dots,g\}$ for all $j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) and (2) follow from \eqref{eq:lat-pf} and \cref{lem:lat-pf}(4), applied to each column and multiplied; note
that $\eta_j\le g$ because $\mathsf{T}$ has at most $2g$ rows. (3) For $1\le i\le g$,
\begin{align*}
 \mathrm{ct}_1(w)+\dots+\mathrm{ct}_i(w)&=\sum_j\#\bigl(C_j(w)\cap\{g-i+1,\dots,g\}\bigr)
 \le\sum_j\min(\eta_j,i)\\
 &=\sum_{i'=1}^{i}\#\{j:\eta_j\ge i'\}=\mu_1(\mathsf{T})+\dots+\mu_i(\mathsf{T}),
\end{align*}
because $\mu_{i'}(\mathsf{T})$ is the number of columns of length at least $2i'$. If all these inequalities are
equalities, then $\#(C_j(w)\cap\{g-i+1,\dots,g\})=\min(\eta_j,i)$ for all $i$ and $j$; for $i=\eta_j$ this says
that $C_j(w)\subset\{g-\eta_j+1,\dots,g\}$, hence equality of these two sets of $\eta_j$ elements. The converse
is clear.
\end{proof}

Let $z_1,z_2,\dots,z_{2g}$ be the letters in the order $x_g,y_g,x_{g-1},y_{g-1},\dots,x_1,y_1$. Let $\lambda$ be
the shape of a tableau of $\mathcal{T}_g(r)$ and $\mathsf{T}$ a standard tableau of shape $\lambda$. A
\emph{column bijection} of $\mathsf{T}$ is a map $f$ from $\{1,\dots,2r\}$ to the positive integers whose
restriction to every column $S_j$ is a bijection onto $\{1,\dots,2\eta_j\}$. With $f$ are associated the word
$w_f$ having the letter $z_{f(s)}$ in slot $s$, and the sign $\mathrm{sgn}(f)$, the product over $j$ of the
signs of the permutations $f|_{S_j}\circ\iota_j^{-1}$ of $\{1,\dots,2\eta_j\}$, where
$\iota_j\colon S_j\to\{1,\dots,2\eta_j\}$ is the increasing bijection. The map $f^{\mathsf{T}}$ sending a slot
to the index of its row in $\mathsf{T}$ is a column bijection, equal to $\iota_j$ on $S_j$ because the columns
of $\mathsf{T}$ are increasing; $w^{\mathsf{T}}=w_{f^{\mathsf{T}}}$ is the \emph{leading word} of $\mathsf{T}$,
and $\mathrm{sgn}(f^{\mathsf{T}})=1$. By \cref{lem:lat-phicoord}(3) the $\mathsf{T}$-admissible words $w$ with
$\mathrm{ct}(w)=\mu(\mathsf{T})$ are exactly the words $w_f$, and distinct column bijections give distinct
words. Moreover $\mathrm{sgn}_{\mathsf{T}}(w_f)=\mathrm{sgn}(f)$: on a column of length $2\eta$ the reference
word of \cref{lem:lat-pf}(2) for the colours $g-\eta+1,\dots,g$ differs from $z_1z_2\cdots z_{2\eta}$ by the
permutation reversing the order of the $\eta$ consecutive pairs of slots, which is even.

\begin{lemma}[Standard polytabloids]\label{lem:lat-polytabloid}
Let $\lambda$ be as above, let $\Bbbk$ be a field and $X$ the $\Bbbk$-vector space with basis the symbols
$\bar e_w$, $w$ a word on $\{1,\dots,2r\}$. For a standard tableau $\mathsf{T}$ of shape $\lambda$ put
\[
 \Psi_{\mathsf{T}}=\sum_f\mathrm{sgn}(f)\,\bar e_{w_f}\in X ,
\]
the sum over the column bijections of $\mathsf{T}$. Then the vectors $\Psi_{\mathsf{T}}$, $\mathsf{T}$ standard
of shape $\lambda$, are linearly independent.
\end{lemma}
\begin{proof}
This is the classical argument for the standard basis of a Specht module~\cite[Section~8]{James}. For a word
$w$, an integer $1\le\rho\le2g$ and a slot $s$ let $\phi_\rho(w,s)$ be the number of slots $s'\le s$ where
$w$ has one of the letters $z_1,\dots,z_\rho$; the function $(\rho,s)\mapsto\phi_\rho(w,s)$ determines $w$. Write
$w'\preceq w$ if $\phi_\rho(w',s)\le\phi_\rho(w,s)$ for all $\rho$ and $s$; this is a partial order
on words.

\emph{Claim 1: $w_f\preceq w^{\mathsf{T}}$ for every column bijection $f$ of $\mathsf{T}$.} Indeed
\[
 \phi_\rho(w_f,s)=\sum_j\#\{s'\in S_j:\ s'\le s,\ f(s')\le\rho\}
 \le\sum_j\min\bigl(\min(\rho,2\eta_j),\,\#\{s'\in S_j:s'\le s\}\bigr),
\]
because the set $\{s'\in S_j:f(s')\le\rho\}$ has $\min(\rho,2\eta_j)$ elements. For $f=f^{\mathsf{T}}$ this set
consists of the $\min(\rho,2\eta_j)$ smallest elements of $S_j$, and the inequality is an equality.

\emph{Claim 2: $\mathsf{T}\mapsto w^{\mathsf{T}}$ is injective on standard tableaux of shape $\lambda$.} The
word $w^{\mathsf{T}}$ determines the set of entries of each row of $\mathsf{T}$, and the rows are increasing.

Suppose $\sum_{\mathsf{T}}a_{\mathsf{T}}\Psi_{\mathsf{T}}=0$ with coefficients not all zero, and choose
$\mathsf{T}_0$ with $a_{\mathsf{T}_0}\ne0$ such that $w^{\mathsf{T}_0}$ is maximal for $\preceq$ among the words
$w^{\mathsf{T}}$ with $a_{\mathsf{T}}\ne0$. The coefficient of $\bar e_{w^{\mathsf{T}_0}}$ in
$\Psi_{\mathsf{T}_0}$ is $1$. If it is not zero in $\Psi_{\mathsf{T}}$ for some $\mathsf{T}\ne\mathsf{T}_0$ with
$a_{\mathsf{T}}\ne0$, then $w^{\mathsf{T}_0}=w_f$ for a column bijection $f$ of $\mathsf{T}$, so
$w^{\mathsf{T}_0}\preceq w^{\mathsf{T}}$ by Claim~1 and $w^{\mathsf{T}_0}\ne w^{\mathsf{T}}$ by Claim~2,
contradicting the maximality. Hence the coefficient of $\bar e_{w^{\mathsf{T}_0}}$ in the sum is
$a_{\mathsf{T}_0}\ne0$, a contradiction.
\end{proof}

\begin{proposition}[Independence modulo $\ell$]\label{prop:lat-indep}
For arbitrary elementary divisors, the reductions modulo $\ell$ of the tensors
$m_{\mathsf{T}}\Phi_{\mathsf{T}}\in M^{\otimes2r}$, $\mathsf{T}\in\mathcal{T}_g(r)$, are linearly independent in
the $\Fl$-vector space $M^{\otimes2r}/\ell M^{\otimes2r}$.
\end{proposition}
\begin{proof}
Let $\bar e_w$ be the reduction of $e_w$; these vectors form a basis of $M^{\otimes2r}/\ell M^{\otimes2r}$. For a
partition $\mu$ of $r$ with at most $g$ parts let $\pi_\mu$ be the projector of this space that fixes
$\bar e_w$ when, for every $i$, the letters $x_{g+1-i}$ and $y_{g+1-i}$ occur exactly $\mu_i$ times each in
$w$, and kills the other $\bar e_w$. Let $\bar\beta_{\mathsf{T}}$ be the reduction of
$m_{\mathsf{T}}\Phi_{\mathsf{T}}$.

\emph{Step 1.} If $\mu(\mathsf{T})=\mu$, then $\pi_\mu(\bar\beta_{\mathsf{T}})=\Psi_{\mathsf{T}}$, the vector of
\cref{lem:lat-polytabloid} for $\Bbbk=\Fl$. Indeed, by \cref{lem:lat-phicoord} the $\mathsf{T}$-admissible words
with $\mathrm{ct}(w)=\mu$ are the words $w_f$, and the coordinate of $m_{\mathsf{T}}\Phi_{\mathsf{T}}$ at
$e_{w_f}$ is $\mathrm{sgn}_{\mathsf{T}}(w_f)\prod_j(m_{\eta_j}/m_{\eta_j})=\mathrm{sgn}(f)$.

\emph{Step 2.} If $\mu(\mathsf{T}')\ne\mu$ and $\pi_\mu(\bar\beta_{\mathsf{T}'})\ne0$, then
$\mu\trianglelefteq\mu(\mathsf{T}')$ and $\mu\ne\mu(\mathsf{T}')$. Indeed some $\mathsf{T}'$-admissible word $w$
has $\mathrm{ct}(w)=\mu$, and $\mathrm{ct}(w)\trianglelefteq\mu(\mathsf{T}')$ by \cref{lem:lat-phicoord}(3).

\emph{Step 3.} Suppose $\sum_{\mathsf{T}}a_{\mathsf{T}}\bar\beta_{\mathsf{T}}=0$ with $a_{\mathsf{T}}\in\Fl$ not
all zero. Choose $\mu$ maximal for $\trianglelefteq$ among the partitions $\mu(\mathsf{T})$ with
$a_{\mathsf{T}}\ne0$. Applying $\pi_\mu$ and using Step~2, in which the case $a_{\mathsf{T}'}\ne0$ is excluded by
the maximality of $\mu$, and Step~1,
\[
 0=\sum_{\mathsf{T}}a_{\mathsf{T}}\,\pi_\mu(\bar\beta_{\mathsf{T}})=\sum_{\mathsf{T}:\ \mu(\mathsf{T})=\mu}a_{\mathsf{T}}\Psi_{\mathsf{T}} .
\]
The tableaux in the last sum have the same shape $(\mu_1,\mu_1,\mu_2,\mu_2,\dots)$, so $a_{\mathsf{T}}=0$ for all
of them by \cref{lem:lat-polytabloid}, contradicting the choice of $\mu$.
\end{proof}

\begin{lemma}\label{lem:lat-sat}
Let $A$ be a free $\Zl$-module of finite rank, $\Lambda\subset A$ a submodule of rank $n$, and
$\beta_1,\dots,\beta_n\in\Lambda$ elements whose reductions in $A/\ell A$ are linearly independent over $\Fl$.
Then $\beta_1,\dots,\beta_n$ is a $\Zl$-basis of $\Lambda$.
\end{lemma}
\begin{proof}
A relation $\sum a_i\beta_i=0$ with $a_i\in\Zl$ not all zero can be divided by a power of $\ell$ so that some
$a_i$ is a unit; its reduction contradicts the hypothesis. So the $\beta_i$ are linearly independent, and
$\Lambda'=\bigoplus\Zl\beta_i$ has finite index in $\Lambda$. Let $\lambda\in\Lambda$ and let $e\ge0$ be minimal
with $\ell^e\lambda=\sum a_i\beta_i\in\Lambda'$. If $e\ge1$, the reduction of $\sum a_i\beta_i$ in $A/\ell A$ is
zero, so all $a_i$ are divisible by $\ell$ and $\ell^{e-1}\lambda=\sum(a_i/\ell)\beta_i$, contradicting the
minimality. Hence $e=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lat-index}]
(1) The two sets have the same number of elements by \cref{lem:lat-count}. Consider the perfect lattice
$M^\natural$ of \cref{lem:lat-coord}(3). Its inverse pairing is $P$, so its tensors $P_N$ and $\Phi_{\mathsf{T}}$
and its module $L_r$ are those of $M$, and all its multipliers $m_{\mathsf{T}}$ are $1$. By
\cref{prop:lat-indep} for $M^\natural$, the reductions of the $\Phi_{\mathsf{T}}$ in
$(M^\natural)^{\otimes2r}/\ell(M^\natural)^{\otimes2r}$ are linearly independent. By \cref{thm:lat-basis}(1),
$L_r\subset(M^\natural)^{\otimes2r}$ has rank $n(g,r)$, and the $\Phi_{\mathsf{T}}$ are $n(g,r)$ elements of
$L_r$. \Cref{lem:lat-sat} shows that they form a basis of $L_r$.

(2) The tensors $m_{\mathsf{T}}\Phi_{\mathsf{T}}$ lie in $M^{\otimes2r}$ by \cref{lem:lat-phicoord}(2) and are
invariant, so they lie in $\Lambda_r$, which has rank $n(g,r)$ by \cref{thm:lat-basis}(3). Their reductions in
$M^{\otimes2r}/\ell M^{\otimes2r}$ are linearly independent by \cref{prop:lat-indep}. \Cref{lem:lat-sat} shows
that they form a basis of $\Lambda_r$.

(3) By (1) and (2), $L_r/\Lambda_r\cong\bigoplus_{\mathsf{T}}\Zl/m_{\mathsf{T}}\Zl$, and by
\eqref{eq:lat-phidef}
\[
 v_\ell[L_r:\Lambda_r]=\sum_{\mathsf{T}}v_\ell(m_{\mathsf{T}})=\sum_{\mathsf{T}}\sum_{i=1}^gk_{g+1-i}\,\mu_i(\mathsf{T})
 =\sum_{i=1}^gk_{g+1-i}B_i(g,r).
\]
The tableaux $\mathsf{T}\in\mathcal{T}_g(r)$ with $\mu(\mathsf{T})=\mu$ are the standard tableaux of shape
$(\mu_1,\mu_1,\mu_2,\mu_2,\dots)$, which gives the second expression of $B_i(g,r)$ and the formula for
$n(g,r)$; finally $\sum_i\mu_i(\mathsf{T})=r$.
\end{proof}

\begin{proof}[Proof of \cref{cor:lat-cases}]
(1) $\mathcal{T}_g(1)$ has one element, with the column $\{1,2\}$; $\Phi_{\mathsf{T}}=\mathrm{Pf}_{\{1,2\}}=P$ and
$m_{\mathsf{T}}=m_1=d_g$. (2) If $g=1$ every tableau of $\mathcal{T}_1(r)$ has two rows and $r$ columns of
length two, so $m_{\mathsf{T}}=d_1^{\,r}$. If all $d_i$ are equal to $d$, then $m_j=d^j$ and
$m_{\mathsf{T}}=d^{\sum_j\eta_j}=d^{\,r}$. In both cases $\Lambda_r=d^{\,r}L_r$ by parts (1) and (2) of the
theorem. (3) The three tableaux and their monomials were listed after \cref{def:lat-tableaux}; the conditions on
$(c_1,c_2,c_3)$ express that $c_3=a_3d_{g-1}d_g$, $c_1=a_1d_g^2+c_3$, $c_2=a_2d_g^2-c_3$ with $a_i\in\Zl$.
(4) $\ell^eL_r\subset\Lambda_r$ means that $m_{\mathsf{T}}$ divides $\ell^e$ for all $\mathsf{T}$, and the largest
multiplier is $d_g^{\,r}$, for the tableaux with $r$ columns of length two. $\ell^e\Lambda_r\subset d_g^{\,r}L_r$
means $e+v_\ell(m_{\mathsf{T}})\ge rk_g$ for all $\mathsf{T}$, and every partition $\mu$ of $r$ with at most $g$
parts is $\mu(\mathsf{T})$ for some $\mathsf{T}$.
\end{proof}

\subsection{Tensor blocks of \texorpdfstring{$W$}{W} and \texorpdfstring{$U$}{U}: odd coefficient primes}\label{ss:lat-odd}

The general theorems are now applied to the two summands of the middle cohomology of the threefold $Y$. Only
the following properties of $Y$ are used; they are collected in a hypothesis in order to make clear what the
integral statements depend on. For the threefolds $Y$ studied here, \textup{(G2)} is
\cite[Proposition~4.2]{SevenVIII}, and the involution $J$ and the ranks in \textup{(G1)} and \textup{(G3)} are
taken from \cite[Theorems~3.1 and~6.1]{SevenX}; these are the standing facts \ref{F1} and \ref{F2} of
\cref{ss:setting}. Tate twists do not change the underlying $\Zl$-modules; they
are written only where the Galois action matters. The $\ell$-adic cyclotomic character is denoted
$\mathrm{cyc}_\ell$.

\begin{hypothesis}[Geometric input]\label{hyp:lat-geom}
$Y$ is a smooth, projective, geometrically irreducible threefold over $\QQ$, and $K\subset\Qbar$ is a finite
Galois extension of $\QQ$, such that:
\begin{enumerate}
\item[\textup{(G1)}] the group $\Gamma_0=\{\pm1\}^4$ acts on $Y$ by automorphisms defined over $\QQ$, and there
 is an automorphism $J$ of $Y_K$ with $J^2=\id$, commuting with $\Gamma_0$, such that for every
 $\tau\in\Gal(K/\QQ)$ the conjugate of $J$ by $\tau$ is $J\circ\sigma_\tau$ for some $\sigma_\tau\in\Gamma_0$
 with $\chi(\sigma_\tau)=1$, where $\chi\colon\Gamma_0\to\{\pm1\}$ is the product of the four coordinates;
\item[\textup{(G2)}] $e_\chi=\frac1{16}\sum_{\sigma\in\Gamma_0}\chi(\sigma)\sigma^*$ is zero on
 $H^k_{\et}(Y_{\Qbar},\Ql)$ for every $k\ne3$;
\item[\textup{(G3)}] with $e_\pm=\frac12e_\chi(1\pm J^*)$, the spaces $W_\ell=e_-H^3_{\et}(Y_{\Qbar},\Ql)$ and
 $U_\ell=e_+H^3_{\et}(Y_{\Qbar},\Ql)$ have dimensions $10$ and $2$.
\end{enumerate}
\end{hypothesis}

Let $\Gamma'=\Gamma_0\times\{1,J\}$, a group of order $32$, and let $\psi_\pm\colon\Gamma'\to\{\pm1\}$ be the
characters with $\psi_\pm(\sigma)=\chi(\sigma)$ for $\sigma\in\Gamma_0$ and $\psi_\pm(J)=\pm1$. Then
\begin{equation}\label{eq:lat-epm}
 e_\pm=\frac1{32}\sum_{\gamma\in\Gamma'}\psi_\pm(\gamma)\,\gamma^* .
\end{equation}
Let
\[
 H_\ell=H^3_{\et}(Y_{\Qbar},\Zl)/\text{torsion},\qquad
 \langle\ ,\ \rangle\colon H_\ell\times H_\ell\to H^6_{\et}(Y_{\Qbar},\Zl)/\text{torsion}=\Zl(-3)
\]
be the cup product. It is alternating, because the degree is odd, and perfect by Poincar\'e duality, and
$\langle\tau a,\tau b\rangle=\mathrm{cyc}_\ell(\tau)^{-3}\langle a,b\rangle$ for $\tau\in\GQ$ once a generator of
$\Zl(-3)$ is chosen. Put
\[
 M_W=H_\ell\cap W_\ell,\qquad M_U=H_\ell\cap U_\ell .
\]

\begin{lemma}\label{lem:lat-MWU}
Assume \cref{hyp:lat-geom}.
\begin{enumerate}
\item The operators $e_+$, $e_-$ are idempotents of $H_\ell\otimes\Ql$ with $e_+e_-=0$ and $e_++e_-=e_\chi$; they
 are self-adjoint for the cup product and commute with $\GQ$. The spaces $W_\ell$ and $U_\ell$ are
 $\GQ$-stable, orthogonal to each other, and the form is nondegenerate on each of them.
\item $M_W$ and $M_U$ are saturated in $H_\ell$, of ranks $10$ and $2$; their dual lattices in $W_\ell$ and
 $U_\ell$ are $M_W^\vee=e_-(H_\ell)$ and $M_U^\vee=e_+(H_\ell)$; and $32\,M_W^\vee\subset M_W$,
 $32\,M_U^\vee\subset M_U$.
\item The elementary divisors of the forms on $M_W$ and $M_U$ divide $32$. If $\ell$ is odd, both forms are
 perfect, $M_W=e_-(H_\ell)$, $M_U=e_+(H_\ell)$, and
 $H_\ell=M_W\oplus M_U\oplus(1-e_\chi)(H_\ell)$ is an orthogonal decomposition.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) An automorphism $\gamma$ of $Y_{\Qbar}$ induces a ring automorphism $\gamma^*$ of the cohomology which is the
identity in degree six, so $\langle\gamma^*a,\gamma^*b\rangle=\langle a,b\rangle$ and $\gamma^*$ preserves
$H_\ell$. For $\gamma\in\Gamma'$ one has $\gamma^2=1$, hence
$\langle\gamma^*a,b\rangle=\langle\gamma^*a,\gamma^*\gamma^*b\rangle=\langle a,\gamma^*b\rangle$: every
$\gamma^*$ is self-adjoint. Formula \eqref{eq:lat-epm} follows from
$\frac12e_\chi(1\pm J^*)=\frac1{32}\sum_\sigma\chi(\sigma)(\sigma^*\pm\sigma^*J^*)$ and
$\sigma^*J^*=(J\sigma)^*$. Since $\gamma\mapsto\gamma^*$ is a representation of the commutative group
$\Gamma'$ and $\psi_+\ne\psi_-$ are characters, $e_\pm$ are idempotents with $e_+e_-=0$; their sum is $e_\chi$
by definition, and they are self-adjoint as combinations of self-adjoint operators. For $\tau\in\GQ$ one has
$\tau\gamma^*\tau^{-1}=({}^\tau\gamma)^*$, where ${}^\tau\gamma$ is the conjugate automorphism. By (G1),
${}^\tau\sigma=\sigma$ for $\sigma\in\Gamma_0$ and ${}^\tau(\sigma J)=\sigma\sigma_\tau J$, with
$\psi_\pm(\sigma\sigma_\tau J)=\pm\chi(\sigma)\chi(\sigma_\tau)=\psi_\pm(\sigma J)$. So conjugation by $\tau$
permutes the terms of \eqref{eq:lat-epm}, and $\tau e_\pm\tau^{-1}=e_\pm$. Finally
$\langle e_-a,e_+b\rangle=\langle a,e_-e_+b\rangle=0$, and $H_\ell\otimes\Ql$ is the orthogonal direct sum of
$W_\ell$, $U_\ell$ and the image of $1-e_\chi$, so the form, being nondegenerate on the whole space, is
nondegenerate on each summand.

(2) $M_W$ is saturated because it is the intersection of $H_\ell$ with a subspace; its rank is $\dim W_\ell$.
For $h\in H_\ell$ and $m\in M_W$, $\langle e_-h,m\rangle=\langle h,e_-m\rangle=\langle h,m\rangle\in\Zl$, so
$e_-(H_\ell)\subset M_W^\vee$. Conversely let $v\in M_W^\vee$. The linear form $\langle v,\cdot\rangle$ on $M_W$
extends to a linear form on $H_\ell$, because $M_W$ is a direct summand, and this form is
$\langle h,\cdot\rangle$ for some $h\in H_\ell$, because the cup product is perfect; then
$\langle v,m\rangle=\langle h,m\rangle=\langle e_-h,m\rangle$ for all $m\in M_W$, hence $v=e_-h$. By
\eqref{eq:lat-epm}, $32e_-$ is a combination with integer coefficients of the $\gamma^*$, so it maps $H_\ell$
into $H_\ell\cap W_\ell=M_W$. The same holds for $U$.

(3) By \cref{lem:lat-divisors}, $M_W^\vee/M_W\cong\bigoplus_i(\ZZ/\ell^{k_i})^2$, and this group is killed by $32$
by~(2). If $\ell$ is odd, $32$ is a unit, so $M_W^\vee=M_W=e_-(H_\ell)$, likewise for $U$, and $e_\pm$ and
$1-e_\chi$ preserve $H_\ell$.
\end{proof}

The inverse pairings of the forms on $W_\ell$ and $U_\ell$ are denoted
$P_W\in(W_\ell\otimes W_\ell)(3)$ and $P_U\in(U_\ell\otimes U_\ell)(3)$. For a smooth projective variety $Z$
over $\QQ$, a class in $H^{2c}_{\et}(Z_{\Qbar},\Ql(c))$ is called
\emph{algebraic over $\QQ$ with coefficients in a subring $R\subset\Ql$}
if it is an $R$-linear combination of classes of cycles of codimension
$c$ on $Z$ defined over $\QQ$. We view integral classes modulo torsion
as a lattice in this rational space. At $\ell=2$, allowing coefficients
in $\ZZ[1/2]$ is a statement in the rational space.

For precision, the external product identifies the torsion-free part
of the integral cohomology of $Y^m$ with the graded tensor power of
the torsion-free cohomology of $Y$. Indeed comparison over $\CC$
reduces this to the integral K\"unneth sequence for finite CW complexes
with coefficients in the principal ideal domain $\Zl$. The sequence
splits as a sequence of modules, though the splitting need not be
canonical. Its $\operatorname{Tor}$ terms are torsion, so the external
product induces an isomorphism after quotienting both sides by torsion.
Iterating gives $H_\ell^{\otimes m}$ as a direct summand in degree $3m$.

\begin{lemma}[Cycle classes of the projectors]\label{lem:lat-cycle}
Assume \cref{hyp:lat-geom}. Let $\Delta_\gamma\subset Y_K\times Y_K$ be the graph of $\gamma\in\Gamma'$ and
$E_\pm=\sum_{\gamma\in\Gamma'}\psi_\pm(\gamma)\,\Delta_\gamma$.
\begin{enumerate}
\item $E_+$ and $E_-$ are cycles with integer coefficients on $Y\times Y$ defined over $\QQ$.
\item The class of $E_-$ in $H^6_{\et}((Y\times Y)_{\Qbar},\Zl(3))/\textup{torsion}$ lies in the summand
 $H_\ell\otimes H_\ell$ and equals $\epsilon\,32\,P_W$; the class of $E_+$ equals $\epsilon\,32\,P_U$. Here
 $\epsilon\in\{1,-1\}$ depends only on the sign conventions for the K\"unneth isomorphism.
\end{enumerate}
In particular $P_W$ and $P_U$ are algebraic over $\QQ$ with coefficients in $\ZZ[1/2]$, and $32P_W$, $32P_U$
are algebraic over $\QQ$ with coefficients in $\ZZ$.
\end{lemma}
\begin{proof}
(1) An element $\tau\in\Gal(K/\QQ)$ maps $\Delta_\gamma$ to $\Delta_{{}^\tau\gamma}$, and
$\psi_\pm({}^\tau\gamma)=\psi_\pm(\gamma)$ as in the proof of \cref{lem:lat-MWU}(1). So the cycle $E_\pm$ on
$Y_K\times Y_K$ is invariant under $\Gal(K/\QQ)$: it is a combination with integer coefficients of sums of
Galois orbits of prime cycles. The sum of the conjugates of a prime cycle of $(Y\times Y)_K$ is the base
change of a prime cycle of $Y\times Y$, namely its image, with multiplicity one because $K/\QQ$ is separable.

(2) For a cycle $Z$ of codimension three on $Y\times Y$ with class $[Z]$ let
$Z^*(a)=\mathrm{pr}_{1*}([Z]\cup\mathrm{pr}_2^*a)$ for $a\in H^k_{\et}(Y_{\Qbar},\Ql)$. If $\iota_\gamma\colon
Y\to Y\times Y$ is $y\mapsto(y,\gamma y)$, then $[\Delta_\gamma]=\iota_{\gamma*}1$ and the projection formula
gives $\Delta_\gamma^*(a)=\mathrm{pr}_{1*}\iota_{\gamma*}(\iota_\gamma^*\mathrm{pr}_2^*a)=\gamma^*a$. Hence
$E_\pm^*=32\,e_\pm$ in every degree, and this is zero in degrees $k\ne3$ by (G2), since $e_\pm=e_\chi\cdot\frac12(1\pm J^*)$.
Decompose $[E_-]=\sum_kc_k$ with $c_k$ in the K\"unneth component $H^k\otimes H^{6-k}$. For
$c'\otimes c''\in H^k\otimes H^{6-k}$ and $a\in H^{k'}$ the class
$\mathrm{pr}_{1*}((c'\otimes c'')\cup\mathrm{pr}_2^*a)$ is zero unless $k'=k$, and equals
$\pm\langle c'',a\rangle\,c'$ for $k'=k$, where $\langle\ ,\ \rangle$ is the Poincar\'e duality pairing and the
sign depends only on $k$. As this pairing is perfect, $c_k=0$ if and only if $E_-^*$ is zero on $H^k$. Hence
$[E_-]=c_3\in H^3\otimes H^3$, and $c_3=\sum_\kappa c'_\kappa\otimes c''_\kappa$ is the unique tensor with
$\sum_\kappa\langle c''_\kappa,a\rangle c'_\kappa=\pm32\,e_-(a)$ for all $a$. By \cref{lem:lat-P}(1),
$(\id\otimes\langle\cdot,a\rangle)(P_W)=-a$ for $a\in W_\ell$, and this is zero for $a$ orthogonal to
$W_\ell$; so $P_W$ is the tensor whose associated operator is $-e_-$, and $c_3=\pm32\,P_W$. The class of an
integral cycle lies in the image of the cohomology with $\Zl$-coefficients, so $c_3\in H_\ell\otimes H_\ell$ by
the K\"unneth formula. The same argument applies to $E_+$.
\end{proof}

The Tate classes are controlled by the following hypothesis on the Galois image. It is used only where
explicitly stated.

\begin{hypothesis}[Monodromy at $\ell$]\label{hyp:lat-mon}
The Zariski closure of the image of $\GQ$ in $\GL(W_\ell)\times\GL(U_\ell)$ contains
$\Sp(W_\ell)\times\SL(U_\ell)$.
\end{hypothesis}

\begin{remark}\label{rem:lat-goursat}
\Cref{hyp:lat-mon} holds as soon as the Zariski closure $G_W$ of the image of $\GQ$ in $\GL(W_\ell)$ contains
$\Sp(W_\ell)$ and the closure $G_U$ of the image in $\GL(U_\ell)$ contains $\SL(U_\ell)$. Indeed let $G$ be the
closure of the image in $\GL(W_\ell)\times\GL(U_\ell)$ and $G'$ the derived group of its identity component.
The projections of $G$ are $G_W$ and $G_U$; the projection of the identity component of $G$ to $G_W$ has finite
index, hence contains the connected group $\Sp(W_\ell)$, and likewise for $U$. Since $\GQ$ acts on $W_\ell$ and
$U_\ell$ by similitudes, $G_W\subset\GSp(W_\ell)$ and $G_U\subset\GL(U_\ell)$, whose derived groups are
$\Sp(W_\ell)$ and $\SL(U_\ell)$; as these two groups are perfect, the projections of $G'$ are exactly
$\Sp(W_\ell)$ and $\SL(U_\ell)$. The kernels of the two projections of $G'$ are of the form $1\times N_U$ and
$N_W\times1$ with $N_W$, $N_U$ normal in $\Sp(W_\ell)$, $\SL(U_\ell)$, and
$\dim G'=55+\dim N_U=3+\dim N_W$. So $\dim N_W\ge52$, and $N_W=\Sp(W_\ell)$ because a proper normal algebraic
subgroup of $\Sp(W_\ell)$ is finite. Hence $G'\supset\Sp(W_\ell)\times1$, and then $G'=\Sp(W_\ell)\times\SL(U_\ell)$.
\end{remark}

\begin{lemma}[Tate classes in a block]\label{lem:lat-tate}
Assume Hypotheses~\ref{hyp:lat-geom} and~\ref{hyp:lat-mon}. Let $a,b\ge0$ with $a+b=2r'$. An element of
$(W_\ell^{\otimes a}\otimes U_\ell^{\otimes b})(3r')$ is fixed by an open subgroup of $\GQ$ if and only if it
lies in
\[
 \bigl(W_\ell^{\otimes a}\bigr)^{\Sp(W_\ell)}\otimes\bigl(U_\ell^{\otimes b}\bigr)^{\Sp(U_\ell)} ,
\]
and then it is fixed by $\GQ$. This space is zero if $a$ or $b$ is odd.
\end{lemma}
\begin{proof}
Let $\rho(\tau)$ denote the action of $\tau\in\GQ$ on $W_\ell^{\otimes a}\otimes U_\ell^{\otimes b}$ without the
twist; the action on the twisted module is $\mathrm{cyc}_\ell(\tau)^{3r'}\rho(\tau)$. The group $\GQ$ acts on
$W_\ell$ and on $U_\ell$ by similitudes of multiplier $\mathrm{cyc}_\ell^{-3}$, so by \cref{lem:lat-P}(4) it
multiplies $P_W$ and $P_U$ by $\mathrm{cyc}_\ell^{-3}$, and $\rho(\tau)$ multiplies a product of $r_W$ tensors
$P_W$ and $r_U$ tensors $P_U$, $r_W+r_U=r'$, by $\mathrm{cyc}_\ell(\tau)^{-3r'}$. By \cref{thm:lat-basis}(1)
these products span the displayed space, which is zero if $a$ or $b$ is odd; note that $\SL(U_\ell)=\Sp(U_\ell)$
since $U_\ell$ has dimension two. So all its elements are fixed by $\GQ$ in the twisted module.

Conversely let $\xi$ be fixed by an open subgroup, the group of a finite extension $K'$ of $\QQ$. Then
$\rho(\tau)\xi=\mathrm{cyc}_\ell(\tau)^{-3r'}\xi$ for $\tau\in G_{K'}$. The elements of
$\GL(W_\ell)\times\GL(U_\ell)$ preserving the line $\Ql\xi$ form an algebraic subgroup $\mathcal{S}$, which
contains the Zariski closure of the image of $G_{K'}$. This closure has finite index in the closure of the image
of $\GQ$, so it contains its identity component, hence the connected group $\Sp(W_\ell)\times\SL(U_\ell)$ by
\cref{hyp:lat-mon}. The action of $\mathcal{S}$ on the line is a character of the algebraic group
$\mathcal{S}$. On a transvection $t_{u,c}$ of $W_\ell$ or of $U_\ell$ its value is a polynomial function $f(c)$
of $c\in\Ql$ with $f(c+c')=f(c)f(c')$ and $f(0)=1$, hence $f=1$. By \cref{lem:lat-transv} the group
$\Sp(W_\ell)\times\Sp(U_\ell)$ fixes $\xi$. Finally the invariants of $\Sp(W_\ell)\times\Sp(U_\ell)$ in
$W_\ell^{\otimes a}\otimes U_\ell^{\otimes b}$ are $(W_\ell^{\otimes a})^{\Sp(W_\ell)}\otimes(U_\ell^{\otimes
b})^{\Sp(U_\ell)}$, as one sees by taking first the invariants of the second factor.
\end{proof}

For $a=2r_W$ and $b=2r_U$ let $P^W_N$ and $P^U_{N'}$ denote the tensors of \cref{def:lat-matchings} for the
lattices $M_W$ (with $g=5$, in the first $a$ slots) and $M_U$ (with $g=1$, in the last $b$ slots), and let
\begin{equation}\label{eq:lat-block}
 L^{a,b}=L^W_{r_W}\otimes L^U_{r_U},\qquad
 \Lambda^{a,b}=\bigl(M_W^{\otimes a}\otimes M_U^{\otimes b}\bigr)\cap
 \Bigl(\bigl(W_\ell^{\otimes a}\bigr)^{\Sp(W_\ell)}\otimes\bigl(U_\ell^{\otimes b}\bigr)^{\Sp(U_\ell)}\Bigr),
\end{equation}
with $n_W=n(5,r_W)$ and $n_U=n(1,r_U)$, so that $L^{a,b}$ is free of rank $n_Wn_U$ with basis the products
$P^W_N\otimes P^U_{N'}$, $N\in\mathcal{N}_5(r_W)$, $N'\in\mathcal{N}_1(r_U)$.

\begin{lemma}\label{lem:lat-mixed}
$\Lambda^{a,b}=\Lambda^W_{r_W}\otimes\Lambda^U_{r_U}$, where $\Lambda^W_{r_W}$ and $\Lambda^U_{r_U}$ are the
lattices of integral invariant tensors of $M_W$ and $M_U$. In particular $\Lambda^{a,b}\subset L^{a,b}$, with
equality if both forms are perfect, and
$v_\ell[L^{a,b}:\Lambda^{a,b}]=n_U\,v_\ell[L^W_{r_W}:\Lambda^W_{r_W}]+n_W\,v_\ell[L^U_{r_U}:\Lambda^U_{r_U}]$.
\end{lemma}
\begin{proof}
$\Lambda^W_{r_W}$ is saturated in $M_W^{\otimes a}$, hence a direct summand, and likewise for $U$; so
$\Lambda^W_{r_W}\otimes\Lambda^U_{r_U}$ is a direct summand of $M_W^{\otimes a}\otimes M_U^{\otimes b}$. It is
contained in $\Lambda^{a,b}$ and has the same rank, and a direct summand that has finite index in a submodule
is equal to it. The inclusion in $L^{a,b}$ and the case of perfect forms follow from \cref{thm:lat-basis}. For
the index, take bases $\Phi_{\mathsf{T}}$, $\Phi_{\mathsf{T}'}$ of $L^W_{r_W}$, $L^U_{r_U}$ and
$m_{\mathsf{T}}\Phi_{\mathsf{T}}$, $m_{\mathsf{T}'}\Phi_{\mathsf{T}'}$ of the two lattices as in
\cref{thm:lat-index}; the index is $\prod_{\mathsf{T},\mathsf{T}'}m_{\mathsf{T}}m_{\mathsf{T}'}$.
\end{proof}

\begin{theorem}[Blocks of $W$ and $U$ at odd primes]\label{thm:lat-odd}
Assume \cref{hyp:lat-geom} and let $\ell$ be an odd prime. Let $a=2r_W$, $b=2r_U$ and $r'=r_W+r_U$.
\begin{enumerate}
\item The forms on $M_W$ and $M_U$ are perfect.
\item $\Lambda^{a,b}=L^{a,b}$: the lattice of integral $\Sp(W_\ell)\times\Sp(U_\ell)$-invariant tensors in the
 block $M_W^{\otimes a}\otimes M_U^{\otimes b}$ is free with basis
 \[
  P^W_N\otimes P^U_{N'},\qquad N\in\mathcal{N}_5(r_W),\ N'\in\mathcal{N}_1(r_U),
 \]
 of rank $n(5,r_W)\,n(1,r_U)$, and it is a direct summand of
 $H^{6r'}_{\et}(Y^{2r'}_{\Qbar},\Zl(3r'))/\textup{torsion}$.
\item Every element of this basis is, up to sign, the class of the cycle
 \[
  32^{-r'}\prod_{(o,q)\in N}\mathrm{pr}_{o,q}^*E_-\ \cdot\prod_{(o,q)\in N'}\mathrm{pr}_{o,q}^*E_+
 \]
 on $Y^{2r'}$, where $\mathrm{pr}_{o,q}\colon Y^{2r'}\to Y\times Y$ is the projection to the factors $o$ and
 $q$; this cycle is defined over $\QQ$ and has coefficients in $\ZZ[1/2]$. Hence $\Lambda^{a,b}(3r')$ is
 generated by classes that are algebraic over $\QQ$ with coefficients in $\Zl$.
\item If moreover \cref{hyp:lat-mon} holds, then $\Lambda^{a,b}(3r')$ is the module of all elements of
 $(M_W^{\otimes a}\otimes M_U^{\otimes b})(3r')$ fixed by an open subgroup of $\GQ$; these are fixed by $\GQ$
 and algebraic over $\QQ$ with coefficients in $\Zl$. For exponents $a,b$ with $a+b$ even and $a$ or $b$ odd,
 no nonzero element of $(M_W^{\otimes a}\otimes M_U^{\otimes b})(\frac32(a+b))$ is fixed by an open subgroup of
 $\GQ$.
\end{enumerate}
For example the module of~\textup{(2)} has rank $3$ for $W^{\otimes4}$, rank $1$ for $W^{\otimes2}\otimes
U^{\otimes2}$, and rank $15\cdot2=30$ for $W^{\otimes6}\otimes U^{\otimes4}$.
\end{theorem}
\begin{proof}
(1) is \cref{lem:lat-MWU}(3). (2) follows from \cref{lem:lat-mixed} and \cref{thm:lat-basis}(3); the equality
$\Lambda^{a,b}=L^{a,b}$ also follows from \cref{prop:lat-nakayama} applied to $M_W$ and $M_U$. The block
$M_W^{\otimes a}\otimes M_U^{\otimes b}$ is a direct summand of $H_\ell^{\otimes2r'}$, because $M_W$ and $M_U$
are direct summands of $H_\ell$, and $H_\ell^{\otimes2r'}$ is a direct summand of the cohomology of $Y^{2r'}$
modulo torsion by the K\"unneth formula; $\Lambda^{a,b}$ is saturated in the block. (3) The cycle is an
exterior product of cycles on disjoint pairs of factors, hence well defined, and the class of an exterior
product is the product of the classes; the reordering of the K\"unneth factors, which have odd degree,
introduces a sign. By \cref{lem:lat-cycle} the class of $E_-$ is $\pm32P_W$ and that of $E_+$ is $\pm32P_U$.
(4) follows from \cref{lem:lat-tate} and (2), (3).
\end{proof}

\subsection{Tensor blocks of \texorpdfstring{$W$}{W} and \texorpdfstring{$U$}{U} at
\texorpdfstring{$\ell=2$}{l=2}}\label{ss:lat-two}

At $\ell=2$ the projectors $e_\pm$ have the denominator $32$ and the forms on $M_W$ and $M_U$ need not be
perfect. This subsection states what the preceding results give in this case, and reduces the determination
of the exact indices to a small number of $2$-adic invariants of $Y$, which are computed geometrically below. Throughout, $\ell=2$, \cref{hyp:lat-geom} is assumed, and
\[
 2^{k^W_1}\mid2^{k^W_2}\mid\dots\mid2^{k^W_5}\qquad\text{and}\qquad2^{k^U}
\]
denote the elementary divisors of the forms on $M_W$ and $M_U$.

\begin{definition}\label{def:lat-nu}
$\nu_W$ is the least integer $v\ge0$ such that $2^vP_W$ is algebraic over $\QQ$ with coefficients in $\ZZ_2$,
and $\nu_U$ is defined in the same way with $P_U$. For $a=2r_W$, $b=2r_U$, the \emph{lattice of pairing cycles}
of the block is
\[
 \mathrm{Alg}^{a,b}_{\mathrm{pair}}=2^{\,\nu_Wr_W+\nu_Ur_U}\,L^{a,b} .
\]
\end{definition}

By \cref{lem:lat-cycle}, $\nu_W\le5$ and $\nu_U\le5$. Every element of $\mathrm{Alg}^{a,b}_{\mathrm{pair}}$ is
algebraic over $\QQ$ with coefficients in $\ZZ_2$: it is a combination of classes of exterior products of
cycles representing $2^{\nu_W}P_W$ and $2^{\nu_U}P_U$, as in \cref{thm:lat-odd}(3).

\begin{proposition}[Blocks of $W$ and $U$ at $\ell=2$]\label{prop:lat-two}
Let $\ell=2$ and assume \cref{hyp:lat-geom}. Let $a=2r_W$, $b=2r_U$, $r'=r_W+r_U$, $n_W=n(5,r_W)$,
$n_U=n(1,r_U)$.
\begin{enumerate}
\item $0\le k^W_1\le\dots\le k^W_5\le\nu_W\le5$ and $0\le k^U\le\nu_U\le5$.
\item The lattice $\Lambda^{a,b}$ of \eqref{eq:lat-block} is a direct summand of
 $H^{6r'}_{\et}(Y^{2r'}_{\Qbar},\ZZ_2(3r'))/\textup{torsion}$ and has the $\ZZ_2$-basis
 \[
  m_{\mathsf{T}}\,m_{\mathsf{T}'}\ \Phi^W_{\mathsf{T}}\otimes\Phi^U_{\mathsf{T}'},\qquad
  \mathsf{T}\in\mathcal{T}_5(r_W),\ \mathsf{T}'\in\mathcal{T}_1(r_U),
  \qquad v_2(m_{\mathsf{T}}m_{\mathsf{T}'})=\sum_{i=1}^5k^W_{6-i}\,\mu_i(\mathsf{T})+k^U\,r_U ,
 \]
 and
 \begin{equation}\label{eq:lat-two-index}
  v_2\bigl[L^{a,b}:\Lambda^{a,b}\bigr]=n_U\sum_{i=1}^5k^W_{6-i}\,B_i(5,r_W)+n_W\,n_U\,r_U\,k^U .
 \end{equation}
\item $\mathrm{Alg}^{a,b}_{\mathrm{pair}}\subset\Lambda^{a,b}\subset L^{a,b}$ and
 \begin{equation}\label{eq:lat-two-pair}
  v_2\bigl[\Lambda^{a,b}:\mathrm{Alg}^{a,b}_{\mathrm{pair}}\bigr]
  =n_U\sum_{i=1}^5\bigl(\nu_W-k^W_{6-i}\bigr)B_i(5,r_W)+n_W\,n_U\,r_U\bigl(\nu_U-k^U\bigr).
 \end{equation}
 The least integer $e$ with $2^e\Lambda^{a,b}\subset\mathrm{Alg}^{a,b}_{\mathrm{pair}}$ is
 $e=r_U(\nu_U-k^U)+\max_\mu\sum_{i=1}^5(\nu_W-k^W_{6-i})\mu_i$, the maximum over the partitions $\mu$ of $r_W$
 with at most five parts. In particular, for every $\lambda\in\Lambda^{a,b}$ the class
 $2^{\,\nu_Wr_W+\nu_Ur_U}\lambda$, and a fortiori $2^{5r'}\lambda$, is algebraic over $\QQ$ with coefficients in
 $\ZZ_2$.
\item For $r'=1$: $\Lambda^{2,0}=\ZZ_2\,2^{k^W_5}P_W$ and the classes in $\Lambda^{2,0}$ that are algebraic over
 $\QQ$ with coefficients in $\ZZ_2$ form the submodule $\ZZ_2\,2^{\nu_W}P_W$, of index $2^{\nu_W-k^W_5}$;
 likewise $\Lambda^{0,2}=\ZZ_2\,2^{k^U}P_U$, with algebraic classes $\ZZ_2\,2^{\nu_U}P_U$.
\item If \cref{hyp:lat-mon} holds for $\ell=2$, then $\Lambda^{a,b}(3r')$ is the module of all elements of
 $(M_W^{\otimes a}\otimes M_U^{\otimes b})(3r')$ fixed by an open subgroup of $\GQ$, and the module
 $\mathrm{Alg}^{a,b}$ of the classes in this block that are algebraic over $\QQ$ with coefficients in $\ZZ_2$
 satisfies
 \[
  \mathrm{Alg}^{a,b}_{\mathrm{pair}}\subset\mathrm{Alg}^{a,b}\subset\Lambda^{a,b},
  \qquad
  v_2\bigl[\Lambda^{a,b}:\mathrm{Alg}^{a,b}\bigr]\le\text{the right-hand side of \eqref{eq:lat-two-pair}},
 \]
 with equality if and only if $\mathrm{Alg}^{a,b}=\mathrm{Alg}^{a,b}_{\mathrm{pair}}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The bounds $k^W_5\le5$ and $k^U\le5$ are \cref{lem:lat-MWU}(3), and $\nu_W,\nu_U\le5$ by
\cref{lem:lat-cycle}. If $2^vP_W$ is the class of a cycle with coefficients in $\ZZ_2$, it lies in
$M_W\otimes M_W$, so $v\ge k^W_5$ by \cref{cor:lat-cases}(1); the same holds for $U$.

(2) follows from \cref{lem:lat-mixed}, \cref{thm:lat-index} for $M_W$ ($g=5$) and for $M_U$ ($g=1$, where
$m_{\mathsf{T}'}=2^{k^Ur_U}$ and $B_1(1,r_U)=r_Un_U$), and the K\"unneth argument of \cref{thm:lat-odd}(2).

(3) $\Lambda^{a,b}\subset L^{a,b}$ is \cref{lem:lat-mixed}. Since $\nu_W\ge k^W_5$ and $\nu_U\ge k^U$,
$2^{\nu_Wr_W+\nu_Ur_U}$ is divisible by every $m_{\mathsf{T}}m_{\mathsf{T}'}$, which gives the first inclusion.
The index of $\mathrm{Alg}^{a,b}_{\mathrm{pair}}$ in $L^{a,b}$ is $2^{(\nu_Wr_W+\nu_Ur_U)n_Wn_U}$, and
$r_Wn_W=\sum_iB_i(5,r_W)$; subtracting \eqref{eq:lat-two-index} gives \eqref{eq:lat-two-pair}. In the bases of
(2), $\Lambda^{a,b}/\mathrm{Alg}^{a,b}_{\mathrm{pair}}$ is the direct sum of the cyclic groups of orders
$2^{\nu_Wr_W+\nu_Ur_U}/(m_{\mathsf{T}}m_{\mathsf{T}'})$, whose largest exponent is the stated $e$, because
$\nu_Wr_W-v_2(m_{\mathsf{T}})=\sum_i(\nu_W-k^W_{6-i})\mu_i(\mathsf{T})$ and every partition $\mu$ of $r_W$ with at
most five parts occurs. The last assertion follows from $\Lambda^{a,b}\subset L^{a,b}$ and
\cref{def:lat-nu}.

(4) is \cref{cor:lat-cases}(1) and the definition of $\nu_W$, $\nu_U$. (5) The first assertion is
\cref{lem:lat-tate} together with the definition of $\Lambda^{a,b}$. A class that is algebraic over $\QQ$ is
fixed by $\GQ$, so $\mathrm{Alg}^{a,b}\subset\Lambda^{a,b}$; the rest follows from~(3).
\end{proof}

\subsection{Computing the two elementary divisor lists}\label{ss:boundary}
We now use the actual cover, beyond the two abstract rational blocks.
Let $C_i$ be the smooth completion of $y_i^2=f_i(z_i)$, a projective line, and
$C_i^\circ$ its complement of the four points over zero and infinity. The argument
works for all nondegenerate reciprocal four-row covers with the staircase resolution
of \cref{ss:setting} and $\prod\gamma_i=1$. Nondegeneracy means distinct nonzero
slopes in each row and no transversal product equal to one.

\begin{theorem}\label{thm:boundary}
The groups $H_j(Y(\CC),\ZZ)$ are free abelian. In order of increasing
degree from zero to six their ranks are $1,0,37,12,37,0,1$.
The projector $e_\chi$ acts as the identity in degree three.
The two ranks for $J$ are two on the plus space and ten on the minus space. For the unimodular middle
$\ZZ_2$-lattice $H$ we have
\[
 (k^W_1,k^W_2,k^W_3,k^W_4,k^W_5)=(0,0,0,0,1),\quad k^U=1,\quad
 H/(M_W\oplus M_U)\simeq(\ZZ/2)^2 .
\]
In particular
$v_2[L^{a,b}:\Lambda^{a,b}]=n_U B_1(5,r_W)+n_Wn_Ur_U$.
\end{theorem}
\begin{proof}
\emph{The open fibre.} Put $B=\prod_i C_i^\circ$, $f=\prod_i z_i:B\to\CC^\times$
and $Y^\circ=f^{-1}(1)$. In degrees $j\le2$ the inclusion of $Y^\circ$ in the
pullback $\widetilde B$ of the universal cover of $\CC^\times$ induces an
isomorphism on integral homology. We justify this for the nonproper map $f$.

Compactify the graph over $t\in\CC^\times$ by resolving $\prod z_i=t$ torically
(scale one coordinate by $t$), then pulling back the four double covers. This is
proper over the base. At the boundary the vanishing and polar coordinates are
unbranched. The remaining finite nonzero coordinates are independent torus
coordinates on the stratum, possibly with an extra torus coordinate over a
two-zero, two-pole point. Indeed their characters form a primitive direct summand
in the character lattice of the orbit, as one can omit a boundary index in the
relation $\prod z_i=t$. In a smooth fan chart the boundary equations are coordinate
hyperplanes. The free coordinates are units with independent differentials along
the orbit, and together with $t$ can be included among the local coordinates.
At each branch replace the corresponding free local parameter by its square root.
Thus the boundary is relatively normal crossing. In the interior the only critical
points occur when all four rows ramify. There are sixteen, all nondegenerate since
$\log f$ is a sum of one-variable functions with simple critical points. None lies
over $1$.

On the universal cover write $t=\exp w$ and exhaust by closed discs centred at
zero with regular radii. On each compactified inverse image $|w|^2$ has, away from
its minimum fibre, only the interior critical points described above. The real
quadratic term there is the real part of a nondegenerate complex quadratic form,
of real index four. Near the boundary lift the radial field in the relative
coordinates above, tangent to every boundary face. Patch the lifts by a partition
of unity with a gradient-like field in the interior. The Morse deformations
preserve the complement, since the flows exist on compact strips and preserve
each face in both directions. A small disc retracts to the minimum fibre by
the same lifting argument. At a critical radius one attaches disjoint real
four-handles in the interior, even for coincident critical values. Passing to
the union proves the assertion. Compare \cite[Section~5]{DPScover}.

Each punctured line retracts to a bouquet of three circles. Choose a free basis
mapping by $z_i$ to $1,0,0$ in $\ZZ$, multiplying the other generators by powers
of a meridian over zero. Over $A=\ZZ[t,t^{-1}]$ the cellular complex of
$\widetilde B$ is the tensor product of four two-term complexes $A^3\to A$ with
row $(t-1,0,0)$. Selecting a zero edge in each of $k$ rows gives a shifted Koszul
complex on $4-k$ copies of $t-1$. Subtracting the first generator from the others
leaves one nonzero differential. For $j\le2$ the homology over all choices is free
over $\ZZ$ of rank
$\sum_{k=0}^j \binom4k 2^k \binom{3-k}{j-k}$.
It injects into $H_j(B,\ZZ)$ by $t=1$, since the surviving wedges specialise to part
of an integral basis. The ranks in degrees one and two are $11$ and $43$.

\emph{Filling the boundary.}
Write $V_i=\ZZ^4/\langle(1,1,1,1)\rangle$ with meridians $e_{ia}$ labelled
$a=0,1$ over zero and $a=2,3$ over infinity. Put $V=\bigoplus V_i$.
The image of $H_1(Y^\circ,\ZZ)$ is the kernel in $V$ of the map taking the
first two meridians in each row to $1$ and the other two to $-1$, by the
description of the cyclic cover. The group $H_2(Y^\circ,\ZZ)$ embeds in
$\bigoplus_{i<j}V_i\otimes V_j$. The rays of the small resolution give $48$
boundary components indexed by edges $e=((i,a),(j,b))$ with $i\ne j$,
$a<2\le b$. Each open stratum has the other two rows free, so it is connected.
Its meridian maps to $m_e=e_{ia}+e_{jb}$ since both local orders are one.
Two edges with one shared labelled endpoint and three distinct row indices meet
along a curve. The local linking torus maps to the projection of $m_e\wedge m_{e'}$
onto the distinct-row summands by the cross product on the product of bouquets.
It bounds in $Y$ by filling one meridian disc.

Here are the finite integer calculations used below. A unit entry means an invariant
factor equal to one. The complete matrices are generated by \file{boundary.py}.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Rows of the matrix & size & rank & unit entries\\
\midrule
$m_e$ & $48\times12$ & 11 & 11\\
Projected wedges for the indicated pairs & $192\times54$ & 43 & 43\\
Signed squares on four distinct rows & $96\times48$ & 33 & 33\\
\bottomrule
\end{tabular}
\end{center}
Explicitly replace $e_{i3}$ by $-e_{i0}-e_{i1}-e_{i2}$. In the second matrix
use all two by two minors of the two rows with columns in distinct blocks. In the
last use the alternating coefficients $1,-1,-1,1$ on a rectangle of two zeros
and two poles on four different rows with either label at every vertex.
Integral Smith reduction gives the displayed numbers. The first two spans
are primitive of full required rank in their ambient free groups, hence
generate the two open homology groups.

By excision and Thom isomorphism, $H_j(Y,Y^\circ;\ZZ)=0$ for $j<2$ and
$H_2(Y,Y^\circ;\ZZ)=\ZZ^{48}$. Intersections of boundary components have real
codimension at least four, so chains through dimension three can avoid them
by transversality. The boundary map sends a normal disc to its meridian.
The linking tori kill the image of $H_2(Y^\circ,\ZZ)$. Thus
\[
 H_1(Y,\ZZ)=0,\qquad H_2(Y,\ZZ)=\ker(\ZZ^{48}\longrightarrow V),\quad e\mapsto m_e .
\]
The coordinates of a curve in the last description are intersections with the
boundary divisors. Duality and the universal coefficient theorem give torsion
freeness in all degrees.

\emph{Ranks and the involution.}
The open Euler characteristic is $-64$. Expand the product of the four counts
$2-\mathbf1_{\rm branch}$ on the torus by Euler integration. Fewer than three
fixed branch coordinates leave a positive-dimensional torus, exactly three give
$-4\cdot2^3\cdot2$, and four do not occur. For unordered types of the numbers
of zero and polar coordinates $(1,1),(2,1),(3,1),(2,2)$ the boundary contributions,
including both orders, are $192,-384,128,192$ respectively. Each fixed position
has two labels, each free punctured line has Euler characteristic $-2$, and each
two-by-two node is replaced by a line. Thus $\chi(Y)=64$ and $b_3=12$.
The quotient by any one deck involution has no odd rational cohomology.
Over each toric orbit the free coordinates split off as torus factors as above.
Pulling back the other three covers replaces some factors by punctured lines and
some boundary labels by finite sets. These pieces have compactly supported
cohomology of diagonal Hodge type. The filtration by orbits gives this property
for the quotient. Its cohomology is pure, being the invariant part of the
smooth projective cover with rational coefficients. Thus odd degrees vanish
and every deck involution acts by $-1$ on $H^3$.

Choose the pole labels so that $J$ exchanges $a$ and $a+2$ for $a<2$.
It reverses every edge, exchanging the two types of labels. On $V$ its trace is
$-4$, and on the cyclic quotient of $V$ it acts by $-1$. Its trace on $H^2(Y,\QQ)$
is therefore $0-(-4+1)=3$. Fixed points must lie in the torus. There
$z_i=\pm1/\gamma_i$ and neither value is a branch point. The condition on $y_i$
forces the plus sign in every row. The sixteen independent choices of the four
$y_i$ give isolated fixed points with derivative $-1$ on the tangent space.
Lefschetz gives $\Tr(J\mid H^3)=2+2\cdot3-16=-8$.

\emph{Integral gluing.}
Use $\FF_2$ coefficients and put $s=\operatorname{rank}(1+J\mid H^3)$.
Then $s\le2$ from the rational rank. By the dual presentation, $H^2$ is the
edge space modulo the column span of the meridian matrix $M$. If $P$ is the
edge permutation above, binary elimination gives
$\operatorname{rank}[M\mid I+P]-\operatorname{rank}M=27-11=16$.
Consider the Borel cohomology spectral sequence for $\langle J\rangle$, inverting
the degree-one generator $u$ of $H^*(B\langle J\rangle,\FF_2)$ and extending
scalars to $\FF_2(u)$. Equivalently work in sufficiently high total degree, since
there are only seven rows. The periodic resolution gives
$\ker(1+J)/\operatorname{im}(1+J)$ in each stable row. By duality the dimensions
from row zero to row six are
\[
                 1,\quad0,\quad5,\quad12-2s,\quad5,\quad0,\quad1 .
\]
The limiting dimension is sixteen. Indeed remove small invariant balls around
the fixed points. The complement and boundary spheres are free, so their
equivariant cohomology is that of finite-dimensional quotients. After inverting
$u$ in Mayer--Vietoris only the fixed-point contributions survive.

Row zero survives by a fixed section, and row six by the equivariant Gysin class
of a fixed point, restricting on the fibre to a point class. At least four
dimensions survive in row two. On each $C_i\simeq\PP^1$ the involution is diagonal
in suitable coordinates with eigenvalues $1,-1$. Pull back a linearised
$\mathcal O(1)$ from each row. Its equivariant first Chern class restricts at
the fixed points to $u^2$ times the corresponding Boolean coordinate, since the
complex sign line has mod-two first Chern class $u^2$. These four functions are
independent modulo constants on the full Boolean cube. After multiplication by
any sufficiently high power of $u$, a relation dropping into rows below two would
be impossible, as only the constant row survives there.

The only differentials left are $d_2$ from row four to three and from three to
two, and $d_3$ from four to two. The two $d_2$ maps have equal rank by the product
rule on rows four and three, whose product vanishes in degree seven. Indeed the
pairings of complementary stable rows are perfect since $1+J$ is self-adjoint
and its image is the annihilator of its kernel. Total incoming rank at row two
is at most one. Hence all differentials together have rank at most two, whence
$16\ge24-2s-4$. Thus $s=2$.

Finally the two intersections are primitive in $H$ and are each other's
orthogonal complements. Projection onto $U$ maps $H$ onto $M_U^\vee$ by
extension of linear forms from a primitive summand. Therefore
$(1+J)H=2M_U^\vee\subset M_U$. Its reduction has dimension two and
$M_U/2M_U$ injects into $H/2H$. Nakayama gives equality with $M_U$, so $k^U=1$.
Projection onto either summand identifies $H/(M_W\oplus M_U)$ with its discriminant
group. This gives the list for $W$. Comparison with singular cohomology and
\eqref{eq:lat-two-index} finish the proof.
\end{proof}

\begin{corollary}[Uniform descent for every tensor degree]\label{cor:descent-eight}
For rational rows as above, with the resolution of \cite[Section~4]{SevenVIII},
let $a=2r_W$, $b=2r_U$, $r'=r_W+r_U$ and $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$.
Every element of $\Lambda^{a,b}(3r')$ is the class of a cycle over $K$ with
$\ZZ_2$-coefficients. The quotient
\[
 \Lambda^{a,b}(3r')\big/
 \big(\Lambda^{a,b}(3r')\cap\operatorname{im}\operatorname{cl}_{\QQ}\big)
\]
is killed by $[K:\QQ]$, which
divides eight. In particular $1\le\nu_W,\nu_U\le 1+v_2([K:\QQ])\le4$.
\end{corollary}
The numerator is the indicated pairing lattice. Identifying it with the entire
Tate module of the block requires the monodromy hypothesis of \cref{lem:lat-tate},
available at two for \eqref{eq:lift}.
\begin{proof}
The boundary divisors, defined over $K$, span integral $H^2$ by the dual
meridian presentation. We verify the corresponding assertion for curves.
For a vector in the kernel of the meridian map the sums of its edge coefficients
at the four vertices in row $i$ all equal an integer $c_i$, by the defining
relation of $V_i$. For a curve this is its degree under projection to $C_i$,
since the pullback of a puncture is the sum of the incident divisors with
multiplicity one. To realise the $i$-th coordinate vector fix a zero and a pole
in two other rows and a nonpunctured $K$-point in the fourth. Vary the $i$-th
point freely. There is no two-by-two node on this curve. Each $C_j$ is rational
over $K$ since it has a point over zero.

The subgroup with all $c_i=0$ has rank $37-4=33$. Above a two-by-two node
the exceptional line has intersection vector the corresponding signed square
up to overall sign. Indeed the local equation is $xy=uv$ after multiplying a
coordinate by a unit. In the small resolution the four toric rays satisfy the
rectangle relation with coefficients $1,-1,-1,1$. The two divisors off the
chosen diagonal each meet the line transversely at one end, and the other two
degrees follow from the principal coordinate divisors. The row covers are
unramified at the node. All $96$ lines are defined over $K$ and the third
Smith calculation proves that their span is primitive of rank $33$. They
therefore generate this subgroup integrally.

Choose integral dual bases of divisors and curves over $K$. Subtract from the
diagonal the exterior products for these bases in both orders and the two end
terms from a $K$-point (for example a rational point on a split exceptional line). What remains represents the pure middle projector,
equivalently the tensor $P_H=P_W+P_U$ up to sign. Composing with $1+J$ gives
$2P_U$. Both are integral algebraic classes over $K$.

On any column of even size expand the Pfaffian of $P_W=P_H-P_U$. Group terms
by the subset paired using $P_U$. Their contribution is a signed product of
two Pfaffians, by expanding the matchings with no factorial denominator.
The $U$-Pfaffians of size greater than two vanish since $\dim U=2$.
Consequently twice every nonempty $W$-column Pfaffian is algebraic over $K$,
using just $P_H$ and $2P_U$. There are $\mu_1(\mathsf T)$ columns.
The basis in \cref{prop:lat-two} now has exactly the needed powers
$2^{\mu_1(\mathsf T)+r_U}$, up to units. All these twisted classes are fixed
over $\QQ$ since the rational pairing tensors are. Pushing the cycles down
therefore multiplies each class by $[K:\QQ]$ once, independently of the number
of columns or factors. The lower bounds follow from \cref{prop:lat-two}.
\end{proof}

\subsection{The full integral middle lattice through twelve slots}\label{ss:glued}

The projections onto the rational summands do not preserve $H$ at two. The
preceding block results therefore leave a separate question even for the
distinguished fibre. Write $h=P_H$ and $\beta=2P_U$ as tensors in $H^{\otimes2}$,
with the twists suppressed. Both are pure integral cycle classes over $K$.

\begin{theorem}[The glued lattice]\label{thm:glued}
For $0\le r\le6$ the integral lattice
\[
 H^{\otimes 2r}\cap\big((H\otimes\QQ_2)^{\otimes 2r}\big)^{\Sp(W_2)\times\SL(U_2)}
\]
is spanned by products of $h$ and $\beta$ on disjoint pairs of slots. For $r\le5$
a basis is obtained as follows. Choose any $2k$ slots, $0\le k\le r$.
On those slots take a nonnesting matching with $\beta$ and on the rest take
any matching with $h$. For $r=6$ omit just one tensor in this list: fix a pair
of slots carrying the sole $\beta$ and omit any one matching on the other ten slots.
\end{theorem}
\begin{proof}
The inclusion $M_U\subset H$ is primitive. In a basis $e_1,e_2$ for $M_U$
with pairing $2$ the tensor $\beta$ is, up to sign,
$e_1\otimes e_2-e_2\otimes e_1$. Modulo two these two vectors span a totally
isotropic plane $D$ of dimension two in the symplectic space $\bar H$.
Complete them to a symplectic basis using partners $f_1,f_2$ and a symplectic
complement $A$ of dimension eight. Extend the residue field to its algebraic
closure. Scaling $D$ by $t$, its partner plane by $t^{-1}$ and fixing $A$
leaves $\bar h$ fixed and multiplies $\bar\beta$ by $t^2$. Hence a linear
relation among the reductions splits according to $k$.

At $k=0$ all matchings in the indicated range are independent for a perfect
rank-twelve space by the perfect-form basis theorem, including after reduction.
For $k>0$ and $r-k\le4$, project a prescribed set of $2k$ slots onto $D$
along the chosen complementary coordinates and the remaining slots onto $A$.
Only terms with the prescribed $\beta$-slots survive. The two sets of matching
tensors are separately independent on $D$ and $A$, by the rank-two and rank-eight
perfect-form cases. On $D$ use the alternating tensor given by $\bar\beta$,
not the zero restriction of the ambient form. Tensoring the bases proves
independence for all such $k$.

It remains to treat $r=6$, $k=1$. Under the same projection the ten residual
slots have just one relation on $A$, the ten-slot Pfaffian. Indeed the rank-eight
basis removes just the single completely nested matching, and the coefficient
of that matching in the Pfaffian is a unit. This works modulo two by saturation.
Thus any residual relation is a sum with coefficients $c_{ij}$ of
\[
 \bar\beta_{ij}\operatorname{Pf}_{\{1,\ldots,12\}\setminus\{i,j\}}(\bar h)
 \qquad (i<j).
\]
Use unordered subscripts in characteristic two. Choose three distinct slots
$i,j,k$ and put $e_1,e_1,e_2$ there. Put $f_1$ in a fourth slot and put each
of the eight symplectic basis vectors of $A$ once in the other slots. The
coordinate at this word is $c_{ik}+c_{jk}$, since in each surviving Pfaffian
the residual letters have a unique pairing. The coefficients are therefore
constant on incident pairs, hence constant everywhere. For the one omitted
matching the original coefficient is zero, which forces its Pfaffian coefficient
to be zero. This proves the claimed independence.

Finally the rational dimension is the sum over $k$ of
$\binom{2r}{2k}n(1,k)n(5,r-k)$ by the rational decomposition. Up to five pairs
it equals the full list size, since every matching is allowed on the $W$-slots.
At six pairs only $k=0$ loses one dimension there. Thus our shortened list
has the correct size, even though we omitted a tensor at $k=1$. Independence
in the ambient reduction makes the list primitive, proving the theorem.
\end{proof}

\begin{corollary}[All codimensions through the thirteenth power]\label{cor:thirteen}
For the fibre \eqref{eq:lift}, $n\le13$ and all $c$, every class in
$H^{2c}_{\et}(Y_{\Qbar}^n,\ZZ_2(c))$ fixed by an open subgroup of $\GQ$ is
algebraic over $K$ with $\ZZ_2$-coefficients. The cokernel of the cycle map
over $\QQ$ into the $\GQ$-fixed group is killed by eight.
More generally the same statements apply in every degree on any power to
the sum of the K\"unneth components with at most twelve middle slots.
\end{corollary}
\begin{proof}
Integral K\"unneth has no torsion terms by \cref{thm:boundary}. The even
cohomology has integral bases of algebraic classes over $K$ by the proof of
\cref{cor:descent-eight}. The only odd degree is three, so an even total
degree uses an even number of middle slots. In the specified range this is
at most twelve. After restriction to $K$ and removal of the even Tate twists,
the derived group acting on the middle slots is $\Sp(W_2)\times\SL(U_2)$
by \cref{thm:B}. It is unchanged by passing to any finite extension,
by connectedness. Thus every class under consideration has coefficients
in the lattice of \cref{thm:glued} relative to the even bases. All of its
generators are products of cycles over $K$. Transfer for a class fixed over
$\QQ$ now gives the result.
\end{proof}

The linear algebra proof works unchanged for a unimodular symplectic lattice of
rank $2g+2$ with a primitive plane of pairing $2$ and its orthogonal complement,
$g\ge1$. Replace eight by $2g-2$, ten by $2g$ and twelve by $2g+2$.
The last-coordinate argument uses the empty word in the complement when $g=1$.
It proves saturation through $2g+2$ slots. No assertion on all glued tensor
degrees follows from the separate block calculation.

\subsection{An integral generation theorem in every tensor degree}\label{ss:allpairs}

We now remove the restriction on the number of slots. The argument uses two
auxiliary vector variables. Their pairing is nonzero in characteristic zero
and can vanish in the residue field. The specialization to this last fibre
is the point of the proof.

\begin{theorem}[A primitive alternating plane]\label{thm:allpairs}
Let $R$ be a discrete valuation ring with fraction field $F$ of characteristic
zero, and $H$ a free unimodular alternating lattice of rank $2n\ge4$ over $R$.
Let $s,t$ span a primitive plane, meaning that $Rs+Rt$ has rank two
and $H/(Rs+Rt)$ is torsion-free. Assume $d=\langle s,t\rangle\ne0$.
Put $U=Fs+Ft$, $W=U^\perp$. For every $r\ge0$ the lattice
\[
 H^{\otimes 2r}\cap
 \left((H\otimes F)^{\otimes 2r}\right)^{\Sp(W)\times\SL(U)}
\]
is generated by products on disjoint pairs of the two tensors
$P_H$ and $dP_U$. In particular the assertion holds when the residue
characteristic is two and $d$ has arbitrary positive valuation.
\end{theorem}

We supply the invariant-theoretic details to control reduction at small primes.
In the proof, tensor invariants are identified with multilinear forms using
the perfect form on $H$. Up to harmless signs the two generators then become
\[
 h_{ij}=\langle v_i,v_j\rangle,\qquad
 b_{ij}=\langle v_i,s\rangle\langle v_j,t\rangle
       -\langle v_i,t\rangle\langle v_j,s\rangle .
\]
Indeed projecting to $U$ uses the inverse of its two-by-two form matrix.
The minor $b_{ij}$ equals $d$ times the pairing of the projections.

\begin{lemma}[Two auxiliary letters]\label{lem:twoaux}
Over any algebraically closed field $k$, use independent vector variables
$v_1,\ldots,v_m,s,t$ in a standard symplectic space of dimension $2n$.
Let $B$ be the subalgebra of the polynomial ring generated by all pairings
of these variables. Let $D_j$ be the $\SL_2$-invariants in $B$ of degree
one in each $v_i$ and total degree $2j$ in $s,t$, with $\SL_2$ acting by
linear combinations on the two auxiliary letters. Write $d=\langle s,t\rangle$
for the variable pairing. In this lemma $m,j\ge0$, $n\ge2$ and
$a_{-1}=0$. Evaluation leaves the $v_i$ as variables.
\begin{enumerate}
\item $a_j=\dim D_j$ is independent of the characteristic. The space $D_j$
is spanned by products of $h_{il},b_{il}$ on pairs partitioning the $m$ slots,
with a power of $d$ supplying the remaining degree.
\item Evaluation at a fixed ordered independent isotropic pair $(s_0,t_0)$
has kernel $dD_{j-1}$ on $D_j$, with $D_{-1}=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{An integral combinatorial basis.}
Take the polynomial ring $A$ of entries above the diagonal of the formal
alternating matrix indexed by the ordered letters $v_1<\cdots<v_m<s<t$.
There is an equivariant surjection $A\to B$. For each semistandard tableau
(weak rows and strict columns) with even column lengths take the product
of the principal Pfaffians on its columns. These form a basis in $A$.
For the count, monomials in a fixed multidegree are symmetric nonnegative
integer matrices of the given row sums with zero diagonal. Under ordinary
matrix Robinson--Schensted--Knuth insertion each symmetric matrix
corresponds to a single semistandard tableau of that content.
Knuth's trace formula \cite[Theorem~4]{Knuth} identifies the sum of the
diagonal entries with the number of columns of odd length. Thus a zero
diagonal is equivalent to even column lengths. See also \cite{StanleyEC2}.

For independence evaluate first on a symplectic space large enough for every
column and order its coordinates in successive symplectic pairs. Filter by
the lexicographic multidegree counting total occurrences of coordinates
$1,2,\ldots$ in all vectors, taking the lexicographically largest part.
For a column of length $l$ this part is the flag minor using the first $l$
coordinates and the indicated letters. Indeed the Pfaffian of the Gram
matrix expands as the sum of the minors using $l/2$ complete symplectic pairs.
This identity follows by expanding the exterior power over characteristic
zero and then using its integer coefficients. In each flag minor the leading
monomial for the coordinate-first order, earlier letters first within a
coordinate, is the diagonal. The product records exactly the multiset in
each tableau row, which recovers the tableau. Thus the products are independent
in every characteristic. On evaluating in dimension $2n$, those with a column
longer than $2n$ vanish and all the others remain independent by the same
leading terms. This describes bases of $B$ and of the kernel of $A\to B$.

\emph{A filtration stable under the auxiliary group.}
Fix the total auxiliary degree and the ordinary multidegree. We show that
the pieces of $A$, its kernel and $B$ have filtrations with quotients tensor
products of symmetric powers of the standard two-dimensional module, with a
list independent of the field. For $A$ and the kernel use the large-space
evaluation, and for $B$ the dimension-$2n$ evaluation. The preceding coordinate
multidegree filtration is stable under mixing $s,t$. Its leading multidegree
specifies the row lengths of the tableau, hence its shape. The leading products
of flag minors for a shape are independent, so they identify the corresponding
graded piece.

Filter each such piece a second time by the lexicographic counts of the
\emph{ordinary} letters in coordinates $1,2,\ldots$. This is again stable.
The largest part of a flag minor places the ordinary letters in the initial
coordinates of that column, leaving its last zero, one or two positions for
auxiliary letters. The resulting count gives the ordinary subshape. Fix an
ordinary subtableau. Its contribution is the product of its flag minors.
A column with two remaining places, in rows $i,i+1$, contributes the fixed
determinant $s_i t_{i+1}-s_{i+1} t_i$. A single remaining place in row $i$
contributes $s_i$ or $t_i$. In any row the forced $s$ entries lie to the
left of the single places and the forced $t$ entries to their right. This
follows from the decreasing column lengths of both shapes. Thus if there
are $u_i$ single places in row $i$, their monomials run once through all
$s_i^b t_i^{u_i-b}$, $0\le b\le u_i$, independently in every row. The
ordinary flag products are independent by their diagonal monomials. The
fixed determinant factors are nonzero and common for the two shapes.
This proves independence in the second grading and gives, for each ordinary
subtableau, precisely $\bigotimes_i\operatorname{Sym}^{u_i}(k^2)$, up to
the self-duality of the standard module. The description also applies to
the kernel since the excluded column condition depends only on the shape.

\emph{Exactness on these filtrations.}
The tensor product of symmetric powers of degrees $a,b>0$ maps onto the
symmetric power of degree $a+b$ by multiplication. Its kernel is the
product in degrees $a-1,b-1$ multiplied by the two-vector determinant:
the determinant kills the diagonal restriction and dimensions agree.
Induction therefore refines all the filtrations to individual symmetric
powers, with the same multiplicities in all characteristics.

For clarity, a fixed vector in a quotient lifts to a fixed vector whenever
the kernel has such a filtration. It suffices to prove this for one symmetric
power, realised as forms of degree $b\ge0$ on $k^2$ with
$(gP)(v)=P(g^{-1}v)$. For a lift $w$ put $c(g)=gw-w$.
Choose $w$ fixed by the diagonal torus using its weight decomposition.
Write $e=(1,0)$ and $u(x)$ for the upper unipotent matrix. The polynomial
$f(x)=c(u(x))(e)$ satisfies $f(z^2x)=z^{-b}f(x)$ by conjugation, and $f(0)=0$.
It is zero. Consequently $L(g^{-1}e)=c(g)(e)$ is well defined on the punctured
plane: the stabiliser of $e$ is the upper unipotent subgroup and
$c(gh)=c(g)+g c(h)$. This is a regular function, as one can complete a nonzero
vector to a determinant-one matrix regularly on either coordinate chart. It
extends across zero since the intersection of the two coordinate localisations
in the rational function field is the polynomial ring. Left multiplication of
$g$ by diagonal matrices shows that $L$ is homogeneous of degree $b$. The
cocycle identity gives $L(h^{-1}v)-L(v)=c(h)(v)$, so $w-L$ is fixed.
Iteration proves the lifting assertion. In particular the dimension of the
invariants counts the degree-zero symmetric powers because a positive-degree
form fixed by $\SL_2$ is constant on the punctured plane and hence zero.

It follows that $\dim D_j$ is independent of the field, and every element
lifts to an invariant in $A$. In the abstract variables, first fix the pairs
of ordinary letters already matched to one another and the exponent of $d$.
The other letters each supply one copy of the two-dimensional representation,
from their two pairings with $s,t$. Its multilinear invariants are spanned
by matchings of determinants by the symplectic first fundamental theorem
in rank two, \cref{prop:lat-fft}. This proves (1).

\emph{The isotropic fibre.}
If a polynomial in $D_j$ evaluates to zero at the chosen pair for all ordinary
vectors, it vanishes at every independent pair of pairing zero by symplectic
change of basis. These pairs are dense in $d=0$: the bilinear polynomial $d$
is irreducible since its coefficient matrix has rank greater than one, and the
independent locus is nonempty for $2n\ge4$. Thus the polynomial is divisible by
$d$ in the ambient polynomial ring. We verify divisibility inside $B$ itself.
In the tableau basis, those products with a column consisting just of $s,t$
are precisely the multiples by $d$ of basis products of the lower degree.
Appending this column on the right preserves the row order, since every first
row entry has a strictly larger entry below it. Subtract these products. If
any remainder were nonzero, its leading monomial in the order above would
lack $s_1$, since a first row entry $s$ forces the column $s,t$. But the
leading monomial of $d$ is $s_1t_2$, a contradiction. The quotient in $B$ is
invariant since $d$ is invariant and the ring is a domain. This proves (2).
\end{proof}

\begin{proof}[Proof of \cref{thm:allpairs}]
If $d$ is a unit the integral lattice splits orthogonally, since the
plane pairing has determinant $d^2$. In each allocation of slots to the
two summands, the pairing products for each summand have the same rank
over the two fibres. Indeed their span in a fixed even number of slots
is the multilinear part of the pairing algebra $B$ in \cref{lem:twoaux}
with auxiliary degree zero. Its tableau basis, whose proof works also
in dimension two, depends only on the dimension. Odd allocations have
no invariants in characteristic zero by the central signs. Tensoring
the even bases and taking the direct sum preserves the ranks. The
symplectic first fundamental theorem over the fraction field gives
the whole rational invariant space, and the rank equality proves
saturation by a unit minor. The plane and complement pairings are
$P_U$ and $P_H-P_U$, generated integrally by the stated tensors.

Otherwise put $m=2r$.
Primitivity makes the reductions of $s,t$ an independent isotropic pair.
Work over an algebraic closure of the residue field, which preserves matrix
ranks. By \cref{lem:twoaux} the span of products with exactly $j$ minor
factors $b$ and $r-j$ factors $h$ has dimension $a_j-a_{j-1}$ at the
reduced pair, since positive powers of the variable pairing vanish there.
These spans are independent as $j$ varies. Indeed a symplectic torus can
scale the isotropic plane by $z$ and its partner plane by $z^{-1}$, acting
trivially on the remaining coordinates. The corresponding weights on the
products are $2j$ up to a common sign convention. Characters of an algebraic
torus remain distinct in positive characteristic. The rank after reduction
of the whole list is therefore $\sum_{j=0}^r(a_j-a_{j-1})=a_r$.

In characteristic zero the rational invariants are generated by products
of the two summand pairings by the symplectic first fundamental theorem.
Equivalently they are generated by $h$ and $b$, since $d$ is nonzero in $F$.
Each such product with $j$ minor factors is, up to a nonzero scalar, an
evaluation of a member of $D_r$: multiply it by the variable pairing to the
power $r-j$. The rational rank is thus at most $a_r$ by characteristic
independence. It cannot be smaller than the reduced rank. We have equality,
so a maximal minor is a unit. Select the columns of this minor. Projection
to its rows is an isomorphism from their span onto $R^{a_r}$, with
inverse given by the inverse minor. Every integral vector in the
rational span therefore has integral coordinates in the selected
columns, proving saturation. The empty product gives the claim at
$r=0$.
\end{proof}

\begin{corollary}[An explicit basis in all degrees]\label{cor:glued-basis}
Use the notation of \cref{thm:allpairs} with $m=2r$.
For each $0\le j\le r$, take the shapes and ordinary subtableaux in the proof
of \cref{lem:twoaux} of total auxiliary degree $2j$ and column heights at most
$2n$. Exclude columns consisting just of $s,t$. Write $u_i$ for the number of
single auxiliary places in row $i$. For each such datum choose in turn every
semistandard tableau of two rows of equal length and content $(u_i)_i$.
Regard each column $i<i'$ of this last tableau as a pair of single places.
Assign occurrences of each row index to its single places from left to right,
reading the columns of the two-row tableau from left to right.

A column of the original shape with ordinary list $I$ and no auxiliary place
contributes $\operatorname{Pf}(I)$. A column with two such places contributes
$\operatorname{Pf}(I,s,t)$. Each pair of single places, in columns with
ordinary lists $I,J$ respectively, contributes
\[
 \operatorname{Pf}(I,s)\operatorname{Pf}(J,t)
 -\operatorname{Pf}(I,t)\operatorname{Pf}(J,s).
\]
Here the Pfaffians are taken on the indicated lists in the Gram matrix.
Multiply these contributions and evaluate at the fixed plane basis.
The resulting multilinear forms, identified with tensors by the perfect
pairing, form an $R$-basis of the intersection in \cref{thm:allpairs}.
\end{corollary}

\begin{proof}
We recall a two-row calculation over any algebraically closed field.
For row vectors $(s_i,t_i)$ write $[i\,i']=s_i t_{i'}-t_i s_{i'}$.
Their $\SL_2$-invariant polynomials of multidegree $(u_i)$ have basis the
products of brackets indexed by the indicated two-row tableaux.
Indeed the Pl\"ucker relation straightens products of brackets. After sorting
by first indices and then second indices within ties, an inversion has
the form $[a\,d][b\,c]$ with $a<b<c<d$. Replace it by
$[a\,c][b\,d]-[a\,b][c\,d]$. The sorted list of first indices either increases
lexicographically or stays fixed with fewer inversions in the second list.
The standard products are independent by their distinct diagonal monomials.
To see that they span all invariants, localise at $[1\,2]$ and carry the
first two vectors to $(1,0),(0,[1\,2])$ by a determinant-one matrix.
The remaining transformed coordinates are $[i\,2]/[1\,2]$ and $[1\,i]$,
so every invariant belongs to the localised bracket algebra. If a polynomial
in the bracket algebra is divisible by $[1\,2]$ in the ambient ring, the
same holds inside the bracket algebra. Subtract the standard terms containing
$[1\,2]$. A nonzero remainder would have a leading diagonal monomial lacking
$t_2$, since a second index $2$ forces first index $1$, contradicting
divisibility. This removes all denominators. With fewer than two vectors
there are only constant invariants.

Temporarily allow the pure $s,t$ columns. In degree $2j$ the displayed
construction gives invariants already in the formal ring $A$. In the second
grading of \cref{lem:twoaux}, the symbol is the ordinary flag product times
the fixed determinants of the double places times the chosen bracket product
in the single rows. These symbols are a basis of the invariants of each
graded piece. In particular the symbol of any invariant can be subtracted
using these lifts. Descending through the finite filtration proves that the
lifts form a basis of $D_j$ in every characteristic.

Appending a pure $s,t$ column on the right multiplies a lift by the variable
$d$ and does not change the assignment of the single places. Thus the list
without pure columns gives a basis of $D_j/dD_{j-1}$. At an independent
isotropic pair \cref{lem:twoaux} and the separate torus weights in the proof
of \cref{thm:allpairs} give independence of the evaluated list across all $j$.
Without pure columns, the number of auxiliary positions is at most $m$,
since each column has at least as many ordinary as auxiliary positions.
At a pair of nonzero pairing multiply each lift by $d^{r-j}$ before
evaluation, a nonzero rescaling. These augmented lifts are exactly the basis
of $D_r$. Evaluation is injective in that fixed degree. Indeed symplectic
change of basis and simultaneous rescaling of the two vectors reach every
pair of nonzero pairing over an algebraic closure, a dense open set.

The same list therefore has rank $a_r$ in both fibres of the discrete
valuation ring. All forms are integral and belong rationally to the invariant
space by their construction. Every product of the generators of
\cref{thm:allpairs} is rationally a scalar multiple of the evaluation of
a member of $D_r$, by multiplying by the variable pairing to reach auxiliary
degree $2r$. Hence the rational dimension is at most $a_r$. The independence
in both fibres proves that the list is a basis of the saturated intersection.
\end{proof}

\begin{corollary}[All powers, all codimensions]\label{cor:allpowers}
For \eqref{eq:lift}, all $m,c\ge0$, every element of
$H^{2c}_{\et}(Y_{\Qbar}^m,\ZZ_2(c))$ fixed by an open subgroup of $\GQ$
is the class of an algebraic cycle over $K$ with $\ZZ_2$-coefficients.
The cokernel of the cycle map over $\QQ$ into the $\GQ$-fixed group
is killed by eight. For any odd $\ell$ with $h_\ell=1$ the corresponding
cycle map over $\QQ$ onto $\GQ$-invariants is surjective.
\end{corollary}
\begin{proof}
Use integral K\"unneth as in \cref{cor:thirteen}. The primitive plane of
\cref{thm:boundary} has $d=2$, and the two pure middle tensors of
\cref{thm:allpairs} are cycles over $K$ by \cref{cor:descent-eight}.
There is now no bound on the number of middle slots. At odd primes the
plane is unimodular and the same argument works whenever the monodromy
is full. On a class fixed over $\QQ$ the transfer of a representing cycle
multiplies its class by $[K:\QQ]$, a divisor of eight and an odd-adic unit.
\end{proof}

The conclusion for all powers uses the full integral middle lattice. It gives a uniform exponent bound on the
cokernel over $\QQ$. It does not determine the least descent multiplier at two.

\subsection{A quartic descent bound and an exact boundary calculation}
\label{ss:r4descent}

Use the rational nondegenerate reciprocal rows and resolution of
\cref{thm:boundary}. Suppose that $[K:\QQ]=8$, as for \eqref{eq:lift},
where $2,-1,7$ are independent square classes. Write
\[
 G=\Gal(K/\QQ)=\{(\epsilon_1,\ldots,\epsilon_4)\in\{\pm1\}^4:
                   \textstyle\prod\epsilon_i=1\},\qquad
 \tau=(-1,-1,-1,-1).
\]
Put $F=K^{\langle\tau\rangle}$. The character $\epsilon_j$ records the action on the two poles of $C_j$.
Both zeroes are rational. Put
\[
 D=H^2_{\et}(Y_{\Qbar},\ZZ_2(1)),\qquad
 L=H^4_{\et}(Y_{\Qbar},\ZZ_2(2))=D^\vee .
\]
By \cref{thm:boundary,cor:descent-eight}, $L$ consists of the integral
edge vectors with four equal incident sums in each row. The action permutes
pole labels, as follows by intersecting with the boundary divisors.

\begin{theorem}[Descent in a K\"unneth component]\label{thm:r4four}
For \eqref{eq:lift}, fix any K\"unneth component in degree $2c$ of $Y^m$,
twisted by $c$. Let $a,b$ count the degree-two and degree-four slots,
$s=a+b$, and let $t$ be the rank of the integral Tate tensors in the
middle slots, with $t=1$ if there are none. Write $C$ for the module of
$\GQ$-fixed classes in this component modulo classes represented by $\ZZ_2$-linear combinations of cycles
over $\QQ$ with class in the component.
\begin{enumerate}
\item If $s$ is odd, every such fixed class is algebraic over $F$, and $4C=0$.
\item For $s>0$ one has $4C=0$ also if $\min(a,b)=0$, or if
$\min(a,b)=1$ and $\max(a,b)>1$.
\item For $a=b=1$ one has $\dim_{\FF_2}(4C)\le t$. With no middle slots
one has $4C=0$ in this case.
\item For even $s$ in general, $\dim_{\FF_2}(4C)\le 3^s t$.
\end{enumerate}
For all other rows with $[K:\QQ]=8$ the same conclusions hold under the same full joint
monodromy hypothesis at two as for \eqref{eq:lift}. Without middle slots
no monodromy hypothesis is needed. If $[K:\QQ]<8$, the bound $4C=0$
already follows by transfer from $K$ under the corresponding assumptions.
\end{theorem}

\begin{proof}
\emph{Three sign directions.}
Let $E_0$ be free on the $48$ edges. The positive part for $\tau$ has
rank $24$. The negative part consists of four groups of six coordinates,
one for each pole row, with opposite entries at the second pole.
In $L$ the six entries in each group sum to zero. Thus $L^-$ has rank
$20$ and $L^+$ has rank $17$. For a $\tau$-lattice $N$ put
$B(N)=N^-/(1-\tau)N$. In $L^-$ write $x_{ia,j}$ for the entries at the
first pole in row $j$, where $i\ne j$ and $a=0,1$ labels zeroes. There is
an isomorphism
\[
 B(L)\ \longrightarrow\
 V=\{r\in\FF_2^4:\textstyle\sum_i r_i=0\},\qquad
 r_i=\sum_{j\ne i}\sum_{a=0,1} x_{ia,j}\pmod2 .
\]
Indeed the sum for $(1-\tau)y$ reduces to the sum at both zeroes of row
$i$ in $y$, an even integer. Vectors supported in group $j$ map onto
$V_j=\{r\in V:r_j=0\}$ by choosing $1,-1$ in two different zero rows
other than $j$. These planes span $V$.

To check injectivity, every $\tau$-lattice decomposes into trivial,
sign and regular summands over $\ZZ_2$. The quotient by $N^+\oplus N^-$
is killed by two and embeds in each $N^\pm/2N^\pm$ by $1\pm\tau$,
since $(1\pm\tau)x=2y$ with $y\in N^\pm$ forces $x-y\in N^\mp$. Choose bases lifting corresponding
bases of both images and extend to full bases. For each matching pair $u,v$
the elements $(u+v)/2,(u-v)/2$ belong to $N$ by the definition of the
images and are exchanged. These pairs and the remaining basis vectors
generate $N$ and are independent. For $L$ the number of regular summands
is the binary rank of $1+\tau$, equal to $17$. For this calculation use
the nonzero rows of a row Hermite reduction of the $192$ curve vectors
given below. Add each row to its pole-swapped row and reduce modulo two,
as in \file{descent4.py}. Thus there are no trivial summands and three
sign summands, proving injectivity. Duality gives $B(D)=V^\vee$ by
pairing modulo two.

\emph{The norm test.} Put $M=D^{\otimes a}\otimes L^{\otimes b}$.
Any tensor product containing a regular summand is free over
$\ZZ_2[\langle\tau\rangle]$, since on the summand indexed by $g$ one
may untwist the other factors by $g^{-1}$. Thus
\[
 M^\tau/(1+\tau)M \simeq
 \begin{cases}
 0 & s\ \text{odd},\\
 (V^\vee)^{\otimes a}\otimes V^{\otimes b} & s\ \text{even}.
 \end{cases}
\]
For even $s$ the identification is induced by tensoring negative
representatives and respects duality modulo two, as is seen on the sign
summands. The middle tensors form a free module fixed pointwise by $\GQ$
by \cref{thm:allpairs} and the rational pairings. The number of middle
slots is even by parity of the total degree. Slots of degrees zero and
six carry the trivial action. Taking first the invariants under the
subgroup fixing $K$ and then $G$-invariants therefore gives $t$ copies
of $M^G$. All elements before the latter step are algebraic over $K$
by the K\"unneth argument of \cref{cor:allpowers}.

An element of $M^G$ in $(1+\tau)M$ is realized over $F$ by transfer.
A second transfer to $\QQ$ multiplies it by four. This proves (1)
and (4), since the map taking a fixed class to its quadruple in $C$
factors through the indicated binary quotient.

If $x\in M^G$ pairs evenly with every $y\in(M^\vee)^G$, then $4x$
belongs to the image of the norm operator $\sum_{g\in G}g$ on $M$.
Indeed the functional $y\mapsto\langle x,y\rangle/2$ on the primitive
sublattice $(M^\vee)^G$ extends to $M^\vee$. Represent it by $z\in M$.
The norm of $z$ pairs as $4x$ with all invariant functionals, which
separate invariant vectors over $\QQ_2$ by averaging. Hence $4x$ too
is represented over $\QQ$ by transfer.

\emph{Restrictions from the four characters.}
For even $s>0$ the reduction of an invariant tensor gives a multilinear
map $V^a\to V^{\otimes b}$. Evaluate it on vectors in
$V_{j_1},\ldots,V_{j_a}$ by lifting each to the corresponding
negative group of $L$. These lifts have the characters
$\epsilon_{j_1},\ldots,\epsilon_{j_a}$. For scalar output the value is
zero unless their product is trivial. Fix all but the first argument
in such planes. At most one first label is allowed and the other planes
span $V$. Thus the whole reduction vanishes if $b=0$.

For $b=1$ the output lies in $V_k$ if the product is $\epsilon_k$,
since that eigenspace in $L$ is supported in group $k$. For an odd
number of inputs their product is always one of the four characters.
If $a=1$ the induced endomorphism preserves all four planes, hence is
scalar. Indeed its dual preserves each coordinate line generated by
$r_i$. The only relation among the four coordinate forms is their sum,
so all four scalars agree.

Suppose $a>1$. Use the spanning vectors $e_i+e_j$ of $V$. Each can be
labelled by either of the two indices outside $\{i,j\}$. If two input
pairs share exactly one index, varying their two labels independently
makes the product run through all four odd characters. Indeed the two
ratios are distinct nonidentity elements of the group of four characters
trivial on $\tau$. The output belongs to $\bigcap_k V_k=0$. Otherwise
the input pairs are all identical or complementary. Replace the first
$e_i+e_j$ by $(e_i+e_l)+(e_l+e_j)$ with $l\notin\{i,j\}$. Each new pair
shares exactly one index with the second input pair. Multilinearity
finishes the proof. With the roles reversed apply the dual norm test,
since the corresponding dual reductions are zero. This proves (2) and
the dimension bound in (3). The last assertion of (3) follows from the
next proposition, since the identity of $L$ induces the nonzero scalar
on $V$.
\end{proof}

\begin{proposition}[Boundary method and its limit]\label{prop:r4boundary}
For $[K:\QQ]=8$ the identity in $D\otimes L$ has a quadruple represented
over $\QQ$. Within the span of the orbit products specified below the
least positive multiplier is exactly four. One has
\[
 4P_H\in\operatorname{im}\operatorname{cl}_{\QQ},\qquad
 (\nu_W,\nu_U)\in\{1,2\}^2\cup\{(3,3),(4,4)\}.
\]
\end{proposition}
\begin{proof}
\emph{Curve generators.}
Write $e_{ia,jb}$ for the edge with zero $a$ in row $i$ and pole $b$
in row $j$, now using labels $0,1$ on both sides. Take the $96$ signed
squares of \cref{thm:boundary} and the $96$ curves with row $i$ free,
a fixed zero $c$ in row $k$, a fixed pole $b$ in row $j$ and a rational
nonpunctured point in the last row. Here $i,k,j$ are distinct. Their
vectors are
\[
 e_{i0,jb}+e_{i1,jb}+e_{kc,i0}+e_{kc,i1}-2e_{kc,jb}.
\]
In fact the moving zeroes and poles meet the four indicated divisors
transversely. The only other incident divisor contains the curve and
its coefficient follows by equality of incident sums. These curves span
$L$ by \cref{cor:descent-eight}.

Fix $j$ and put $G_j=\ker\epsilon_j$. Let $A_j$ be the span of the
sums over the distinct $G_j$-translates of each of the $192$ vectors.
These are curve classes over $\QQ(\gamma_j)$, since the curves are
defined over the fields of their labels. For the square vectors the
two pole labels are recovered from the support. For the free curves
the fixed pole is recovered from the coefficient $-2$. Hence the orbit
sum counts each curve with the required multiplicity one.
The orbit products in the statement are the transfers to $\QQ$ of
the class of an edge divisor $e_{ia,j0}$ times a curve in $A_j$ in the
other slot. In particular they can be accompanied by any number of
degree-zero and degree-six classes, choosing a point over $\QQ(\gamma_j)$
on a free curve with that fixed pole.

\emph{Constructing four times the identity.}
The elementary divisors of the $G_j$-orbit sums in $E_0$ are eighteen
ones and four twos. The fixed rank is $22$, namely $17$ plus the
five negative coordinates of group $j$. Thus $2L^{G_j}\subseteq A_j$.
The integer calculation is specified below.

Construct an equivariant map $R:E_0\to L$ restricting to twice the
identity on $L$. First send $x+\tau x$ into $L^+$ by any integral
retraction from $E_0^+$, possible by primitivity and equivariant since
the action there is trivial. For $x-\tau x$, in each negative group
subtract the sum of its six coordinates from the first, retaining the
opposite entries at the other pole. This retracts each group onto its
sum-zero part, equivariantly since each group has a single character.
Add the two answers. Since $2R(e_{ia,j0})\in A_j$, summing the orbit
products with these curves gives $2R|_L=4\id_L$ by the edge-coordinate
interpretation of divisor evaluation.

\emph{Finite check of the lower bound within this method.}
The following exact calculations are reproduced by \file{descent4.py}.
For each $j$ take the distinct orbit sums above as rows with $48$
columns and apply integer Smith reduction to get the stated entries.
Let $x$ run through the $37$ nonzero rows in a row Hermite form of all
$192$ curves. Record vectors in $L$ by the $37$ pivot coordinates of
this form, an injective projection. For each of the $24$ first-pole
edges $e$ take the $22$ Hermite basis rows $v$ of the appropriate $A_j$.
Form one row by concatenating over $x$ the recorded coordinates of
\[
                  x_e v+x_{\tau e}\tau v.
\]
The resulting $528$ by $1369$ matrix has rank $389$. For the target
concatenate the recorded coordinates of $2x$. Modulo four there are
$324$ unit pivots. Eliminate these in the target and the other rows,
delete the pivot rows and divide the remaining even entries by two,
working now modulo two. The $64$ new pivots leave a nonzero target
residue. This proves nonmembership over $\ZZ_2$. The optional full
row Hermite reduction also tests the multipliers one, two and four
directly. This obstruction concerns only the specified products.

Subtract from four times the diagonal the two dual even tensors just
constructed and the end tensors using a zero-cycle of degree four
available already by transfer from a split-pole quadratic field.
The remaining class is $\pm4P_H$. Finally $P_H=P_W+P_U$, so if
either individual multiplier has valuation at most two, both do.
If one has valuation larger than two, a smaller valuation for the other
would contradict minimality by subtraction. Apply the upper and lower
bounds of \cref{cor:descent-eight}.
\end{proof}

In particular on $Y^2$ for \eqref{eq:lift} the only generator still to
test for the uniform multiplier four is $2P_U$. The two middle
generators are $P_H,2P_U$ and the extreme even classes use a point
over a quadratic field. Thus the full cokernel there is killed by
four if and only if $\nu_U\le3$. The argument gives no obstruction
against other correspondences representing smaller multiples.

\subsection{A trace test in arbitrary tensor degree}
\label{ss:r5trace}

A deformation in characteristic two gives a further restriction on the
boundary obstruction. It applies uniformly in the number of factors.
Keep $D=L^\vee$, $G$, $a,b,t,C$ from \cref{thm:r4four}.

\begin{theorem}[Reduction to balanced components]\label{thm:r5balanced}
Under the hypotheses of \cref{thm:r4four}, if $a\ne b$ then $4C=0$.
If $a=b$ then $\dim_{\FF_2}4C\le t$. More precisely, modulo the image
of the $G$-norm the fourth multiples of invariant boundary tensors
are zero when $a\ne b$. For $a=b$ they form a group of order two
generated by four times the tensor of $a$ identity maps of $L$,
with the empty product interpreted as $1$.
\end{theorem}

Here the norm statement is for the boundary module
$D^{\otimes a}\otimes L^{\otimes b}$ and $[K:\QQ]=8$. With smaller
degree the fourth multiple is already a norm. The norm obstruction
is only an upper bound on the cycle obstruction. For example,
\cref{prop:r4boundary} realises the quadruple identity despite its
nonzero norm obstruction.

\begin{proof}
Suppose $[K:\QQ]=8$. We prove the following trace identity. For
$G$-maps $u:L^{\otimes a}\to L^{\otimes b}$ and
$v:L^{\otimes b}\to L^{\otimes a}$,
\begin{equation}\label{eq:r5trace}
 \tr(vu)\equiv
 \begin{cases}
 0 & a\ne b,\\
 \tr(u)\tr(v) & a=b
 \end{cases}
 \pmod2 .
\end{equation}
All traces in the argument up to the last step are computed after
reduction to $k=\overline{\FF}_2$.

\emph{Step 1. The linear maps on the boundary lattice.}
Let $g_i\in G$ for $i=1,2,3$ interchange the poles of rows $i$ and $4$.
These are three commuting generators. Write
$Y_0=L^-/2L^-$ after scalar extension to $k$, and write
$Y_0=\bigoplus_{j=1}^4 Y_j$ according to the four groups of negative
coordinates for $\tau$ in \cref{thm:r4four}.
The injection $Y_0\hookrightarrow L\otimes k$ follows from primitivity.
Every $g_i$ acts trivially on $Y_0$. The action of $1-\tau$ identifies
$(L\otimes k)/Y_0$ with
\[
 W_0=\ker\left(\bigoplus_j Y_j\xrightarrow{\ \sum r_j\ } V_k\right),
 \qquad
 V_k=\{(v_1,v_2,v_3,v_4)\in k^4:\ \textstyle\sum_jv_j=0\}.
\]
Indeed the computation of $B(L)$ in \cref{thm:r4four} identifies the
image with this kernel, where $r_j$ is the restriction of the map
there to $Y_j$ and has image $V_j=\{v\in V_k:v_j=0\}$. Its dimension
as a map on the quotient is $20-3=17=37-20$. For each row interchanged
by $g_i$, the corresponding coordinates of $(1-g_i)x$ coincide with
those of $(1-\tau)x$. On the other rows they vanish.

Choose a vector space splitting $L\otimes k=W_0\oplus Y_0$. Write
$z_4=z_1+z_2+z_3$ and set
\[
 \partial(z)=\sum_{i=1}^3 z_i(1-g_i).
\]
This operator kills $Y_0$ and sends $(w_j)\in W_0$ to $(z_jw_j)\in Y_0$.
Split each $Y_j$ into $\ker r_j$ and a copy of $V_j$. The resulting
decomposition of $W_0\oplus Y_0$ respects all the $g_i$. There are
two-term summands $\ker r_j\xrightarrow{z_j}\ker r_j$, and the remaining
summand has map
\begin{equation}\label{eq:r5steiner}
 X=\ker\left(\bigoplus_j V_j\xrightarrow{\ \sum\ }V_k\right)
 \ \xrightarrow{\operatorname{diag}(z_1,z_2,z_3,z_4)}\
 Y'=\bigoplus_j V_j .
\end{equation}
The two dimensions in \eqref{eq:r5steiner} are five and eight.
Call the remaining summand $N=X\oplus Y'$.

\emph{Step 2. The vector bundle of the remaining summand.}
On the projective plane with coordinates $[z_1:z_2:z_3]$ delete the
six intersections of two of the four lines $z_j=0$, and denote the
resulting open set by $U_0$. The map in \eqref{eq:r5steiner}, viewed
as a map $X\otimes\mathcal O(-1)\to Y'\otimes\mathcal O$, is injective
on each fibre over $U_0$. In fact a kernel vector can have at most
one nonzero component, and its sum vanishes. Its cokernel is the
restriction of the bundle
\[
 \mathcal E=\ker\left(\mathcal O(2)^4
       \xrightarrow{(z_1,z_2,z_3,z_4)}\mathcal O(3)\right).
\]
To see this, send $(v_i)\in Y'$ to the vector with components
\[
 u_j=\sum_{i\ne j}(v_i)_j\prod_{l\notin\{i,j\}}z_l .
\]
The sum $\sum_j z_j u_j$ vanishes because each $v_i$ has coordinate
sum zero. The map kills \eqref{eq:r5steiner} since $\sum_i w_i=0$.
Off the four lines it has rank three, by writing
$u_j=(\prod_l z_l)z_j^{-1}(\sum_i v_i/z_i)_j$.
If only $z_i=0$, the entries other than $u_i$ are supplied by
$v_i\in V_i$ and have rank two. Another $v_l$ supplies $u_i$
independently. This proves the asserted identification.

Let $\mathcal Q$ be the universal quotient of rank two on the
projective plane, given by
$\mathcal O(-1)\to\mathcal O^3\to\mathcal Q\to0$
with first map the coordinate column.
Using $z_4=z_1+z_2+z_3$ and
$\mathcal Q^\vee=\mathcal Q(-1)$, one obtains
\begin{equation}\label{eq:r5bundle}
  \mathcal E\simeq\mathcal O(2)\oplus\mathcal Q(1).
\end{equation}

\emph{Step 3. Passing to tensor powers.}
On a tensor power use the diagonal action of the group, and form
$\partial(z)$ from that action. It has square zero because the
generators commute, have order two and the characteristic is two.
We use homology in the sense $\ker\partial/\operatorname{im}\partial$.
On $N^{\otimes a}$ order the summands by the number of $Y'$-factors.
The operator increases this number by at least one. Its part increasing
it by one is the ordinary tensor differential obtained from
\eqref{eq:r5steiner} by applying the map at one place and summing over
the places. This follows by expanding $g_i$ at each place as
$1+(g_i-1)$. Higher terms act at several places at once.

Over $U_0$ the homology of the ordinary differential is concentrated
at the last place of this filtration, with all factors in $Y'$.
Indeed locally one can split the injection and discard its
contractible pairs in the tensor product. The homology for the
actual differential is the same, canonically via the top terms.
For clarity, on a chart use an affine representative of $z$. In a
cycle its lowest component is closed under the ordinary differential.
If it occurs before the top, subtract an actual boundary with this
lowest component, using exactness in the lower degree, and repeat.
If an actual boundary is entirely in the top degree, apply the same
elimination to its preimage while its lowest component is below the
penultimate degree. What remains gives an ordinary boundary at the top.
Thus the inclusion of $(Y')^{\otimes a}$ identifies the quotient
bundle $\mathcal E^{\otimes a}$ with homology on $U_0$. This description
is independent of the affine representative. The assertion includes
the zeroth tensor power with zero differential.

At the generic point the discarded two-term summands of Step~1
are exact. The same filtration applied to all summands shows that the
inclusion and projection for $N^{\otimes a}$ give inverse isomorphisms
on homology there. Hence a $G$-map $u$ gives a bundle map
$\mathcal E^{\otimes a}\to\mathcal E^{\otimes b}$ on $U_0$ by including
the source and projecting the target. This rule preserves composition
at the generic point and therefore on $U_0$. Each bundle map extends
uniquely across the deleted points. In local trivialisations its entries
are rational functions regular at every prime divisor, hence regular
in the regular local rings of the plane. We denote the resulting
bundle map by $\widetilde u$.

For an endomorphism, trace on homology at the generic point equals
trace on the original tensor power. Indeed the image of a square-zero
differential and the quotient by its kernel are isomorphic via that
differential, so their traces cancel in characteristic two. It follows
that $\tr(vu)=\tr(\widetilde v\widetilde u)$.

\emph{Step 4. The only summand contributing to the trace.}
By \eqref{eq:r5bundle} each summand of $\mathcal E^{\otimes a}$ has
the form
\[
 \mathcal Q^{\otimes d}(2a-d),\qquad 0\le d\le a,
\]
and the term with $d=0$ occurs once. A bundle map from this summand to
$\mathcal Q^{\otimes e}(2b-e)$ can be evaluated on the open set of
surjective matrices $A:k^3\to k^2$. Use $\ker A$ as the point of
the plane, $A$ to identify its quotient with $k^2$, and the determinant
to identify $\mathcal O(1)=\det\mathcal Q$ with $\det k^2$.
In these frames the map has regular entries. The nonsurjective locus
has codimension two, so the entries extend to polynomials on all
matrices. Under $A\mapsto c A$ the entries have degree
\[
 e+2(2b-e)-d-2(2a-d)=4(b-a)+d-e .
\]
Consequently the map is zero if this is negative. In degree zero
the entries are constant and the matrix intertwines the changes
of frame by $\GL_2(k)$.

In particular an endomorphism of an individual summand with $d>0$
has trace zero. In the usual tensor basis the matrix commutes with
the permutation interchanging the two letters everywhere. The
determinant twist is scalar and does not affect commutation.
The permutation has no fixed word, so diagonal entries cancel in
pairs. Only the unique line $\mathcal O(2a)$ contributes to the
trace. For $a=b$ every endomorphism preserves this line by the
negative-degree test. Its scalar there is its trace, proving the
second case of \eqref{eq:r5trace}. If $a>b$ the whole map
$\widetilde u$ kills the line. If $a<b$ interchange the maps by
cyclicity of trace. This proves the first case.

\emph{Step 5. Applying the norm test.}
The duality between $D^{\otimes a}\otimes L^{\otimes b}$ and its dual
identifies the invariant pairing with $\tr(vu)$. For $a\ne b$ it is
always even, so the norm test of \cref{thm:r4four} gives the result.
For $a=b$ subtract $\tr(u)$ times the identity from $u$. Its pairing
with every invariant dual tensor is even by \eqref{eq:r5trace}.
On the other hand four times the identity is not a norm, since it
pairs with the identity to $4\cdot37^a$, and the pairing of any norm
with any invariant dual tensor is divisible by eight. Eight times the
identity is itself a norm. This proves the precise norm assertion.

Finally, after taking invariants under the subgroup fixing $K$, all
middle tensors and end factors used in \cref{thm:r4four} are fixed
over $\QQ$ as cohomology classes and algebraic over $K$. Tensoring
with such classes commutes with the norm, and their rank is $t$.
Every norm is realised by transfer of an algebraic cycle. This gives
the asserted cycle bounds.
\end{proof}

For any $m$ with no middle slots and unequal numbers of degree-two
and degree-four slots the argument uses only the geometric boundary
lattice. The proof also gives a test within every balanced component:
after writing its fixed class in a basis of the middle tensors, it
suffices that all the corresponding endomorphisms have even trace.
For the remaining scalar components it would be necessary to use
more than the norm from $K$. In particular the proof does not decide
whether $8P_U$ is represented over $\QQ$.

\subsection{Realising the balanced trace by cycles}
\label{ss:r5specialize}

The single trace obstruction of \cref{thm:r5balanced} for boundary
tensors can in fact be removed. It suffices to specialise along a
line through one deleted point of the plane. This replaces an identity
in arbitrarily many slots by powers of a single explicit pair of
cycles over a quartic field.

\begin{theorem}[Quartic descent for the boundary and the full pairing]
\label{thm:r5quartic}
For rational nondegenerate rows as in \cref{thm:boundary}, let $x$
be any $\GQ$-invariant integral $2$-adic tensor in the even-degree
K\"unneth factors of a power of $Y$, with the Tate twist of half its
degree. Then $4x$ is represented by a cycle over $\QQ$. The same
conclusion holds after adjoining any number of factors $P_H$ in
disjoint pairs of middle slots, in any order, and taking linear
combinations. This assertion requires no monodromy hypothesis.
\end{theorem}

\begin{proof}
If $[K:\QQ]\le4$ use \cref{cor:descent-eight} and the boundary
generators over $K$, followed by transfer. Suppose $[K:\QQ]=8$.
Let $\eta=g_1g_2$ interchange the poles in rows one and two, and
$\theta=g_3$ those in rows three and four. Put
$K_0=K^{\langle\eta\rangle}=\QQ(\gamma_3,\gamma_4)$.

\emph{Step 1. Two cycles over $K_0$.}
Use the edge indices of \cref{prop:r4boundary}. Define $y\in L$ to
have $1,-1$ at the two poles of row three from zero $(1,0)$, and
$-1,1$ there from zero $(2,0)$, all other entries zero. This is a
difference of two signed squares, using the same fixed pole $(4,0)$
and opposite choices in row three. The corresponding exceptional
lines are defined over $K_0$ and their signs can be chosen separately.
Let $d\in D$ be the sum of the four boundary divisors
\[
                  e_{1a,j0},\qquad a=0,1,\quad j=3,4,
\]
also defined over $K_0$. We have $d(y)=1$. Modulo two,
\begin{equation}\label{eq:r5dual}
          (1-\theta)d\in(1-\eta)(D\otimes k).
\end{equation}
Indeed the sum of all edges leaving either zero of row one is the
same divisor class, pulled back from a point of $C_1$. The sum for
both zeroes vanishes modulo two. The part with pole in row two is
in the image of $1-\eta$, proving \eqref{eq:r5dual}.

\emph{Step 2. The specialisation of homology.}
For an involution $s$ on a vector space in characteristic two write
$H_s=\ker(1-s)/\operatorname{im}(1-s)$. The natural map
$H_s(A)\otimes H_s(B)\to H_s(A\otimes B)$ for the diagonal action
is an isomorphism. A Jordan decomposition reduces this to trivial
modules and regular modules of rank two. Tensoring any regular module
with another module gives a free module by untwisting the action in
the other factor. The isomorphism respects all commuting actions.

Consider the line $(z_1,z_2,z_3,z_4)=(1,1,q,q)$ with local parameter
$q$. On any tensor power the differential of the previous proof is
\[
 \partial(q)=g_1(1-\eta)+q(1-\theta).
\]
The constant operator has the same kernel and image as $1-\eta$.
The induced next differential on $H_\eta$ is $1-\theta$.
On $L\otimes k$ the first homology has dimension $17$ and the next
has dimension three, as follows directly from Step~1 of the previous
proof. In fact $W_0\to Y_1\oplus Y_2$ is surjective since
$V_3+V_4=V_k$. Its kernel has dimension seven, and lies in
$Y_3\oplus Y_4$ when written in the $W_0$ coordinates. Thus
$H_\eta$ is the direct sum of that kernel and $Y_3\oplus Y_4$,
and $1-\theta$ embeds the former in the latter by the coordinate
inclusion. By the tensor isomorphism just proved,
$H_\theta H_\eta((L\otimes k)^{\otimes a})$ has dimension $3^a$.
This is also the generic homology dimension on the line by
\eqref{eq:r5steiner} and Step~3 of the previous proof.

We record the consequence of dimension equality that will be used.
If a polynomial cycle for $\partial(q)$ is a boundary over $k(q)$,
its reduction at zero has zero class in $H_\theta H_\eta$.
To check this, work over $k[[q]]$. Split off all unit pairs for the
differential: whenever a vector $v$ has differential nonzero modulo
$q$, the two vectors $v,\partial v$ extend to a basis and span a
contractible summand. A commuting retraction onto them is
$w\mapsto f(\partial w)v+f(w)\partial v$, where
$f(\partial v)=1$ and $f(v)=0$. In the remaining free summand the
differential is divisible by $q$, and its reduction after division
by $q$ is the map induced by $1-\theta$ on $H_\eta$. Indeed the
coefficient of $q$ on any lift of a constant cycle differs from
$(1-\theta)$ of that cycle by a constant-operator boundary.
Split off unit pairs again for the divided differential.
The remaining rank is now the dimension of $H_\theta H_\eta$.
The differential there is zero because any positive generic rank
would contradict the dimension equality. A generic boundary has
zero projection to this last free summand, which proves the claim.

\emph{Step 3. Evaluating trace over the quartic field.}
In the spaces $Y_j$ of the preceding proof the reduction of $y$
has $r_3(y)=(1,1,0,0)$. Choose $y'\in Y_1$ with
$r_1(y')=(0,0,1,1)$ and put $w=y+y'$ modulo two.
The element $y'$ vanishes in $H_\eta$ by the surjectivity in Step~2.
Over $k(q)$ the homology class of $w$ spans the distinguished line
$\mathcal O(2)$ of \eqref{eq:r5bundle}. Indeed applying the displayed
formula for $u_j$ in Step~2 of the preceding proof gives
$(q,q,q,q)$. The line of constant equal entries is exactly the
kernel summand from the relation $\sum_j z_j=0$.

At the generic point of this line all four $z_i$ are nonzero.
The discarded summands of Step~1 of the preceding proof are thus still
acyclic. The inclusion and projection identify the actual homology with
$\mathcal E^{\otimes a}$ there. Thus we may specialise the formula
for the trace on the distinguished line to this generic point of the line.

Let $u$ be any invariant endomorphism of $L^{\otimes a}$.
The proof of \eqref{eq:r5trace} shows that the induced map on this
line to the $a$-th tensor power acts by $\tr(u)\bmod2$. Therefore
\[
             u(w^{\otimes a})-\tr(u)w^{\otimes a}
\]
is a generic boundary. It is a cycle for all $q$ because each $Y_j$
is fixed modulo two by all generators. Applying Step~2 gives zero
in the double homology, where $w$ can be replaced by $y$.
The functional $d$ is fixed by $\eta$ and induces a $\theta$-fixed
functional on $H_\eta$ by \eqref{eq:r5dual}. Thus $d^{\otimes a}$
can be evaluated on this equality by the tensor isomorphism and the
natural duality. Since $d(y)=1$, we obtain
\begin{equation}\label{eq:r5rankone}
       d^{\otimes a}\bigl(u(y^{\otimes a})\bigr)\equiv\tr(u)\pmod2 .
\end{equation}

\emph{Step 4. Transfer.}
Let $z$ be the rank-one endomorphism given by $y^{\otimes a}$
and $d^{\otimes a}$. It is represented over $K_0$. For every invariant
dual tensor $u$ the difference
\[
     4\id_{L^{\otimes a}}-\sum_{g\in G/\langle\eta\rangle}g z
\]
pairs with $u$ to an element of $8\ZZ_2$, by \eqref{eq:r5rankone}.
Hence this difference is a $G$-norm. Explicitly divide its pairing
with the primitive lattice of invariant functionals by eight, extend
integrally, and take the norm of the representing vector as in
\cref{thm:r4four}. Both terms needed to realise the quadruple identity
are therefore transfers of algebraic cycles. End slots are harmless:
a $K_0$-point is available on one of the exceptional lines of Step~1.
The norm assertion of \cref{thm:r5balanced} now treats every tensor
in even-degree slots.

The end slots can be inserted in the products over $K_0$
and $K$ before taking either transfer. Their classes are fixed,
so this changes neither the norm test nor its multiplier.

Finally induct on the number of copies of $P_H$. Tensor a cycle
already obtained with the diagonal of $Y$. The even K\"unneth terms
of the diagonal are integral invariant boundary and end tensors.
Subtract their contributions using the induction hypothesis with
those two extra even slots. The remaining term is the desired
additional $P_H$ up to sign. This proves the theorem.
\end{proof}

The remaining question for the full middle lattice is the descent
of tensors involving the second generator $2P_U$. In particular
the preceding transfer uses $d$ and $y$ over $K_0$, whereas the
construction of $2P_U$ used the involution over $K$. The trace test
by itself cannot replace that field of definition.

\begin{corollary}[One quartic-field test for every power]\label{cor:r5quartictest}
Use the full joint monodromy hypothesis at two and suppose
$[K:\QQ]=8$. If over $K_0$ a cycle with $\ZZ_2$-coefficients has
pure middle class
\[
             B=c P_H+e(2P_U),\qquad c\in\ZZ_2,\quad e\in\ZZ_2^\times ,
\]
then for every power of $Y$ in every codimension the cokernel of
the rationally defined cycle map into $\GQ$-invariants with
$\ZZ_2$-coefficients is killed by four. Any pair of distinct pole
rows can be used to define $K_0$.
\end{corollary}
\begin{proof}
Both classes in the displayed expression are fixed over $\QQ$ in
cohomology. Tensor every transfer of Step~4 with any number of copies
of $B$, using exterior products before transfer over $K_0$ or $K$.
The same argument works because these factors are fixed and represented
over the two fields. Induction with the diagonal now adjoins arbitrary
copies of $P_H$ while retaining the $B$-factors. The two classes
$P_H,B$ generate the same lattice as $P_H,2P_U$ since $e$ is a unit.
Apply \cref{thm:allpairs} to the middle factors and integral
K\"unneth as in \cref{cor:allpowers}. Relabelling the rows in the
proof of \cref{thm:r5quartic} permits any pair.
\end{proof}

The proof uses purity to avoid extra even components in the transfer.
In \cref{thm:quarticprojection} we remove this requirement by
controlling the actions of a correspondence and its transpose on
the classes of curves.

\begin{corollary}[Size and stability of the remaining obstruction]
\label{cor:r5stability}
Assume the full joint monodromy hypothesis at two as in
\cref{thm:r4four}. Fix $2r$ middle slots and fixed numbers of
degree-zero and degree-six slots. For $a\ge0$ let $C_a$ denote $C$
with $a$ degree-two and $a$ degree-four slots. Then
\[
  \dim_{\FF_2}4C_a\le
  \sum_{j=0}^r\binom{2r}{2j}n(1,j)n(5,r-j)-n(6,r).
\]
The spaces $4C_a$ are successive quotients of a common binary
vector space of this dimension. There are natural surjections
$4C_{a+1}\to4C_a$, hence they are eventually isomorphisms for fixed
$r$ and fixed end slots. For two middle slots the bound is one.
\end{corollary}
\begin{proof}
Let $T$ be the middle Tate lattice and $T_0$ the sublattice generated
by complete matchings with $P_H$. Splitting over $\QQ_2$ according to
the slots occupied by the two-dimensional factor gives the sum in
the display for the rank of $T$, by \cref{thm:lat-basis}. Since $H$
has a perfect alternating form of rank twelve, the same theorem
shows that $T_0$ is saturated even in the ambient tensor lattice and
has rank $n(6,r)$. The proof of \cref{thm:r5balanced} gives a
surjection $T\to4C_a$ by adjoining the identity on $L^{\otimes a}$
and the prescribed end classes and then multiplying by four.
The kernel contains $2T$ by transfer from $K$ and contains $T_0$
by \cref{thm:r5quartic}. This proves the bound.

Pull back along the diagonal in the last two paired boundary slots
and integrate over that factor. This operation is defined on cycles
over $\QQ$ and on the indicated integral K\"unneth components. It
sends the last identity to $37$, the rank of $L$. Dividing by this
$2$-adic unit gives a homomorphism $4C_{a+1}\to4C_a$ compatible
with the surjections from $T/(2T+T_0)$. It is therefore surjective.
The dimensions are nondecreasing and bounded. For $r=1$ the ranks
of $T$ and $T_0$ are two and one, respectively.
\end{proof}

\subsection{Testing a middle projection over the quartic field}
\label{ss:projectiontest}
The purity hypothesis of \cref{cor:r5quartictest} can be removed.
The difficulty is that a correspondence with the desired projection
can also act on even cohomology. We isolate its two possible residual
actions and treat their products before transferring to $\QQ$.

\begin{theorem}[A test on the action in degree three]\label{thm:quarticprojection}
Keep the hypotheses on the rows, the field $K$ and monodromy of
\cref{cor:r5quartictest}. Suppose a correspondence in
$\CH^3(Y_{K_0}\times Y_{K_0})\otimes\ZZ_2$ acts on $H^3$ as
\[
                  c\,\id+e(1+J^*),\qquad
                   c\in\ZZ_2,\quad e\in\ZZ_2^\times .
\]
There is no restriction on its action in any other degree.
Then on every power of $Y$, in every codimension, the cokernel of
the cycle map over $\QQ$ to the integral $2$-adic invariants is
killed by four. Any one of the six fields $K_0$ suffices.
\end{theorem}

\begin{proof}
Take $\eta,\theta,K_0,y,d$ as in \cref{thm:r5quartic}. All finite
vector spaces below are over $\FF_2$, with extension to
$k=\overline{\FF}_2$ for the bundle argument. Put
\[
                 V_* = L^\eta/(1+\eta)L .
\]
We need the following explicit description of the part of $V_*$
coming from curves.

\emph{Step 1. Two possible missing directions.}
The positive and negative ranks on $L$ for $\eta$ are $27,10$,
respectively. In fact the negative part consists of the two
sum-zero groups at the two interchanged pairs of poles. The rank
of $1+\eta$ modulo two is ten by Step~2 of \cref{thm:r5quartic}.
Thus the involution lattice decomposition of \cref{thm:r4four}
gives ten regular and seventeen trivial summands. In particular
$V_*=H_\eta(L/2L)$ under reduction. The analogous quotient for $D$
is $V_*^\vee$. In the tensor product the only surviving summands
modulo the $\eta$-norm are the products of trivial summands, since
each product containing a regular summand is free. Hence
\[
            (D\otimes L)^\eta/(1+\eta)(D\otimes L)
                         \simeq \End(V_*).
\]
This is the map induced by action on $V_*$.

For $x\in L^\eta$ use the edge labels of \cref{prop:r4boundary}
and define two linear forms on $V_*$ by
\[
       \lambda_3(x)=\sum_{a=0,1} x_{3a,40}\bmod2,\qquad
       \lambda_4(x)=\sum_{a=0,1} x_{4a,30}\bmod2 .
\]
Both use fixed edges, so they annihilate norms. Let
$S_0'=\ker(\lambda_3,\lambda_4)$. The fixed edge divisors span
$V_*^\vee$, and the fixed curves among the $192$ generators in
\cref{prop:r4boundary} span $S_0'$ of dimension fifteen.
Here are the binary calculations in detail. The fixed edges have
pole row $3$ or $4$. For the fixed curves take the sixteen signed
squares with these two pole rows and the forty-eight free curves
whose specified pole row is $3$ or $4$. All are defined over $K_0$.
Both sums vanish on each such curve by its coordinate formula.
Use a basis of $L$ from the nonzero rows of the Hermite form of the
$192$ vectors. Put $P=1+\eta$ on the $48$ edge coordinates modulo
two, and $B$ equal to the reduction of that basis as a row matrix.
Form the matrix $F$ whose rows are the $64$ fixed curves and
$E$ whose columns are the $24$ fixed coordinate vectors. Elimination
by successive nonzero binary pivots gives
\[
             \rk(BP)=10,\quad \rk(BE)=22,\quad \rk(FE)=15 .
\]
To see the claimed dual spanning directly, take rows of $B$
in the kernel of the map to $BP$, allowing linear combinations:
for a row basis $A$ of the left kernel of $BP$, one gets
$\rk(ABE)=17$. This tests evaluation on $\ker P$ inside $L/2L$.
These small calculations are reproduced in \file{projection.py}.
Independence of the two forms can also be seen by taking the
negative vectors of the pole groups $Y_3,Y_4$ from
\cref{thm:r5balanced}, using opposite entries $1,-1$ on two
different zero rows, one in $\{1,2\}$ and the other in $\{3,4\}$.
In each group the remaining row in $\{3,4\}$ must be used as
the zero row. These are integral $\eta$-fixed vectors. Thus the
kernel has the asserted dimension.

Let $S\subset V_*$ be the image of all curve classes over $K_0$.
It contains $S_0'$. Thus $R_*=V_*/S$ has dimension at most two.
Every correspondence over $K_0$ preserves $S$ on $V_*$ because
pushforward after intersection takes curves to curves. Furthermore,
any $\eta$-invariant class in $D\otimes L$ inducing a map with
image in $S$ is represented over $K_0$ in this pure component.
Indeed modulo norms it is a sum of products of curves over $K_0$
and fixed edge divisors by the preceding description. The residual
norm lifts by transfer from $K$ using \cref{cor:descent-eight}.
The transposed assertion holds in $L\otimes D$.

\emph{Step 2. Reduction by composition.}
Subtract $c$ times the diagonal and divide by $e$ to obtain a
correspondence $Z$ with middle action $1+J^*$. Write $A,B'$ for the
endomorphisms of $R_*$ induced on curves by $Z,Z^{\rm t}$,
respectively. Replace $Z$ by $Z+Z^7$, using composition, and
divide by the unit $1+2^6$. This preserves the middle action since
$(1+J^*)^2=2(1+J^*)$. On $R_*$ it replaces each matrix $X$ by
$X+X^7$. On the invertible part this is zero since the invertible
group in dimension at most two over $\FF_2$ has order dividing six.
On the nilpotent part it preserves $X$, whose square vanishes.
Thus we can assume both matrices square to zero.

If both are nonzero and different then the dimension is two.
Each has rank one with image equal to kernel. Distinct nonzero
square-zero maps have distinct image lines over $\FF_2$. Using
these two lines as coordinate axes shows that
$AB'A=A$ and $B'AB'=B'$. Replace $Z$ by
$(Z+ZZ^{\rm t}Z)/5$. The middle action is unchanged, since
$J$ is an involutive isometry and the transpose has the same
middle action. Both residual maps now vanish.
In all cases either both vanish or all the nonzero ones equal
a single rank-one square-zero map, denoted by $N$.

If the maps vanish, Step~1 removes both even boundary components.
The extreme degree components can be removed using a $K_0$-point,
so \cref{cor:r5quartictest} applies. We treat the remaining case.
Here $S=S_0'$. Choose $x\in L^\eta$ lifting a generator of the
image of $N$ using the two negative vectors of Step~1.
Write $N=\bar x\otimes\lambda$ on $R_*$, so $\lambda(\bar x)=0$,
and lift $\lambda$ by the indicated combination of the two sums of
fixed edge divisors to $f\in D^\eta$. For each nonzero residual map
subtract the difference from the rank-one representative $x\otimes f$
using Step~1, transposing the two factors for the other component.
Remove the extreme terms as above. The resulting cycle has, after a
possible common sign change, middle class $\beta=2P_U$ and each
remaining component is zero or, up to sign and order, $x\otimes f$.
This assertion concerns the class of the whole cycle. At this point
$x\otimes f$ itself need not be algebraic over $K_0$.

\emph{Step 3. A vanishing against all invariant functionals.}
For $i\ge1$ and $a\ge0$ we claim that
\begin{equation}\label{eq:nilpair}
 (f^{\otimes i}\otimes d^{\otimes a})
       u(x^{\otimes i}\otimes y^{\otimes a})\equiv0\pmod2
\end{equation}
for every $G$-equivariant endomorphism $u$ of $L^{\otimes(i+a)}$.
We use the double homology and the line $(1,1,q,q)$ in the proof
of \cref{thm:r5quartic}. The classes of $x,y$ in
$H_\theta H_\eta(L/2L)$ are independent. Indeed the first
homology is the sum of the seven-dimensional kernel in
$Y_3\oplus Y_4$ and a copy of $Y_3\oplus Y_4$ into which the next
differential embeds that kernel. Thus the double homology on
the latter copy is identified by $r_3+r_4$ with the three-dimensional
space $V$ of \cref{thm:r4four}. The two forms $\lambda_3,\lambda_4$
there read the third and fourth coordinates. They vanish on the
embedded kernel and induce functionals on double homology. The
class of $y$ maps to $(1,1,0,0)$, while the class of $x$ has at
least one of its last two coordinates nonzero. In particular $f$
kills both classes, and $d$ also yields a functional there by
\eqref{eq:r5dual}.

Replace $y$ by $w=y+y'$ as in Step~3 of \cref{thm:r5quartic}.
Both $w,x$ are constant cycles along the line and their classes
at the second homology at zero are still independent. They are
also independent in generic homology: a relation can be cleared of
denominators with one coefficient a unit at zero, contradicting
Step~2 of \cref{thm:r5quartic} upon reduction. The class of $w$
spans the line $\mathcal O(2)$ in \eqref{eq:r5bundle}.

In the generic fibre of that bundle, the image under $\widetilde u$
of $x^{\otimes i}\otimes w^{\otimes a}$ lies in the sum of two
subspaces. They are the spans of the following tensors.
\begin{enumerate}
\item tensors containing at least $a+1$ copies of $w$, with arbitrary
entries in all other places,
\item words in $x,w$ having exactly $i$ copies of $x$.
\end{enumerate}
Indeed decompose with respect to the line and the rank-two quotient
as in Step~4 of \cref{thm:r5balanced}. The number of quotient factors
cannot increase. On the blocks having exactly $i$ quotient factors the
maps intertwine $\GL_2$ up to a common determinant twist.
The pure power of the projection of $x$ spans the corresponding
weight space of weight $(i,0)$ after removal of this twist, in a
basis starting with that projection. Thus its image on each such
block is proportional to the same power. Replacing the projection by
$x$ in the full tensor only introduces terms with fewer quotient
factors. This proves the stated two-subspace assertion.

Choose a third constant cycle $z$ in $Y_3\oplus Y_4$ giving a
complementary basis vector of the double homology. In generic homology
the words in $w,x,z$ form a basis. Indeed their specialisations form
a basis in double homology by its tensor rule, so the same
denominator-clearing argument shows independence and the dimensions
agree. Every coefficient of the image in this word basis is regular
at $q=0$. Otherwise multiply the relation by the least positive power
of $q$ clearing all poles and specialise the resulting generic boundary.
The left side becomes zero and some right-hand coefficient remains
nonzero, a contradiction. Here one can multiply by a polynomial
denominator that is a unit at zero before applying the specialisation
criterion. We may therefore apply the two-subspace assertion in double
homology. Each word in the first subspace has at least one $w$ in the
first $i$ slots. Every word in the second subspace has either $w$ or
$x$ there. Both are killed by $f$. The functional $d$ descends as above.
The tensor rule and compatibility of the double homology with duality
now give \eqref{eq:nilpair}.

\emph{Step 4. Transfer in every power.}
Use the product over $K_0$ of $a$ copies of $y\otimes d$ with any
positive number $r$ of copies of the modified cycle of Step~2.
Degree-zero and top-degree classes can be inserted using a $K_0$-point.
Transfer to $\QQ$. In its cohomological expansion every term using
$i>0$ residual even pairs before transfer contains a factor, up to
permutation and sign,
\[
          (x\otimes f)^{\otimes i}\otimes(y\otimes d)^{\otimes a}.
\]
The sum over $G/\langle\eta\rangle$ of this factor pairs with every
invariant dual tensor in a multiple of eight by \eqref{eq:nilpair}.
It is a $G$-norm by the integral duality argument of \cref{thm:r4four}.
The other factors $\beta$ are fixed over $\QQ$ and realised over $K$.
Thus this term is separately represented by transfer from $K$ and
can be subtracted. For $i=0$, \eqref{eq:r5rankone} gives the product
of four times the identity on $L^{\otimes a}$ with $\beta^{\otimes r}$
modulo another norm, also realised over $K$.

The trace identity of \cref{thm:r5balanced} now gives all fourth
multiples of invariant boundary tensors with $\beta^{\otimes r}$,
including unequal numbers of slots by the norm test. The case $r=0$
is \cref{thm:r5quartic}. Induction with the diagonal adjoins every
number of $P_H$ factors as in its last step. Finally
\cref{thm:allpairs} generates the full middle lattice, proving the
claim.
\end{proof}

The theorem still requires a correspondence over $K_0$ with the
specified action. The graph of $J$ over $K$ and its transfer furnish
twice the required coefficient over $K_0$. They alone do not supply
the unit in the hypothesis.

\subsection{One binary pairing and a geometric obstruction}
\label{ss:binaryquartic}
We give a scalar test on the middle action, then analyse a natural
source of possible witnesses obtained by grouping the rows in pairs.

\begin{corollary}\label{cor:binaryquartic}
In the setting of \cref{thm:quarticprojection} choose $s,t$ a basis
of the primitive plus plane with $\langle s,t\rangle=2$ after
trivialising the twist. There are classes $\bar v,\bar w\in H/2H$
such that
\[
 \langle\bar v,\bar w\rangle=0,\qquad
 \begin{pmatrix}
 \langle\bar v,\bar s\rangle&\langle\bar v,\bar t\rangle\\
 \langle\bar w,\bar s\rangle&\langle\bar w,\bar t\rangle
 \end{pmatrix}=I_2 .
\]
The hypothesis on the middle action is equivalent to the existence
of a correspondence $Z$ over $K_0$ satisfying just
\[
                 \langle Z_*\bar v,\bar w\rangle=1 .
\]
Equivalently the image of integral correspondences on $H/2H$
contains a nonscalar operator. One may test a single irreducible
cycle, even over an odd-degree extension of $K_0$.
\end{corollary}
\begin{proof}
The reductions of $s,t$ span a totally isotropic plane by
\cref{thm:boundary}. Choose dual vectors by unimodularity and
add a suitable multiple of $\bar s$ to $\bar w$ to arrange the first
equality. The connected joint monodromy is unchanged by finite
extension, so \cref{thm:allpairs} with $r=1$ gives the integral
commutant $\ZZ_2\id+\ZZ_2(1+J^*)$. The second generator corresponds
up to sign to $s\otimes t-t\otimes s$. Its reduction has rank two
and the test pairing reads precisely its coefficient modulo two.
Additivity reduces the test to an irreducible cycle. Every conjugate
has the same action, since both generators commute with the absolute
Galois group. Transfer from odd degree preserves the test.
\end{proof}

We now exclude a class of candidates for this pairing. Use rows
$1,2$ for the involution defining $K_0$ and project by $u=z_1z_2$.
For any pair $i,j$ let $C_{ij}(u)$ be the smooth projective generic
curve given by the two row covers and $z_i z_j=u$. Write
\[
 C=C_{12}(u),\quad D=C_{34}(1/u),\qquad
 \iota(u)=1/(A_1A_2u),
\]
and put $C'=C_{12}(\iota(u))$, $D'=C_{34}(1/\iota(u))$ over
$F=K_0(u)$. The row maps induce isomorphisms
$J_C:C\to C'$ and $J_D:D\to D'$ over $K(u)$.

\begin{proposition}[Divisors on the two curve factors]\label{prop:fibreobstruction}
Suppose $[K:\QQ]=8$.
Every divisor correspondence on $C\times C'$ over $F$ induces
an even multiple of the map of Jacobians of $J_C$.
Every even multiple occurs.

Suppose in addition that $a_i/b_i$ for the four rows are pairwise
distinct up to inversion, as in \eqref{eq:lift}. On the graph of
$\iota$ take a product of two divisors, one on $C\times C'$ and
one on $D\times D'$, each defined over $F$. Spread it out over a
nonempty open of the base and take its closure on $Y\times Y$ via
the open torus, discarding components missing that open.
The resulting correspondence acts on $H^3$ as an even multiple of
$J^*$. No $\ZZ_2$-linear combination of such products, diagonals and
correspondences supported over individual fibres or the boundary
passes the test of \cref{cor:binaryquartic}. The conclusion holds
for every relabelling of the rows.
\end{proposition}

\begin{proof}
Each generic curve has genus one by the degree-four cover of the
line branched at four points with inertia of order two. Its geometric
Jacobian endomorphism ring is $\ZZ$. Indeed the quotient by the
simultaneous change of the two signs is an elliptic curve up to
choice of origin, with branch points
$1/a_i,1/b_i,a_j u,b_j u$ in the $z_i$-line for the parameter $u$.
The Legendre formula gives a pole of $j$ at zero. A degree-two
isogeny out of a constant elliptic curve can have only finitely
many targets up to isomorphism, and a complex multiplication
$j$-invariant is algebraic over $\QQ$. This proves the assertion,
also with $1/u$ in place of $u$.

Over $K_0((u))$ the curve $C$ has a point. Choose a nonpunctured
$K_0$-point on the first row with finite nonzero coordinate $z_1$,
and use $z_2=u/z_1$ and the square root with constant term one.
By contrast $C'$ has no point over an odd-degree extension of this
complete field. The residue field still has odd degree over $K_0$,
so neither row has a rational pole there, since both pole pairs
are exchanged by $\eta$. The two coordinates on $C'$ map to the
closed graph $z_1z_2=\iota(u)$ in the product of the projective
lines. Specialisation in the proper row curves forces at least one
pole, including for points outside the affine chart. This proves
the claim.

Any divisor on $C\times C'$ induces a map $C'\to\mathrm{Pic}^n(C)$
by restriction to the slices, for some $n$. Over $K_0((u))$ the
target has a point. If the Jacobian multiplier were odd, this
map would have odd degree, the square of the multiplier, since
over an algebraic closure it is a translate of the homomorphism
of the transposed correspondence. Its fibre over a rational point
would give a point over an odd-degree extension, a contradiction.
Conversely the two conjugates of the graph of $J_C$ differ by the
simultaneous sign change on two rows. This is a translation, since
it acts freely on the genus-one curve. Thus their sum gives twice
the desired map.

We include details that justify passing from the generic products
to the threefold. Use rational Betti cohomology, then comparison
and torsion freeness. Remove finitely many parameters, keeping
a nonempty $\iota$-stable affine open $B$ on which the curve
products form a smooth proper family $S\to B$. Let $V$ be the
common open of $S$ and $Y$ over $B$ where all $z_i$ are finite
and nonzero. The pullback of $H^3(Y)$ to a smooth projective
model of any component of $Y\setminus V$ is zero. Indeed the
boundary surfaces are rational, being birational to products of
the two remaining row conics. For a fixed nonzero finite parameter,
the model is birational to the product of the normalised row-pair
curves. Each pair has at most one branch collision by the ratio
assumption. Its cover remains connected since each row retains a
branch point of its own, and the normalisation has genus zero in
case of a collision. In all cases $H^3$ of the product is a sum
of $H^1$ of one curve times $H^2$ of the other. It has no product
sign character, whereas $H^3(Y)$ has only that character by
\cref{thm:boundary}. The argument is equivariant on the dense
open and hence on smooth models by birational invariance of $H^3$
for smooth projective surfaces. Lower dimensional supports have
zero third cohomology on resolution.

In particular supports of this kind on the source act by zero,
by resolving and pulling back to a smooth model of the support.
Also $H^3(Y)\to H^3(V)$ is injective. Indeed the restriction to
$Y\setminus V$ is zero by purity of the image and the injection
of the top weight in degree three of a proper variety into
cohomology of a resolution \cite{R6HodgeIII}. Duality and the
exact sequence for cohomology with compact support give the
injection. The same argument disposes of supports on the target.

The graph of the birational identification, closed in $Y\times S$,
defines a pullback $H^3(Y)\to H^3(S)$ since its projection to $S$
is proper. It respects the deck actions. Composing with the
relative product correspondence on $S$ and restricting to $V$
computes the action of the stated closure restricted to $V$.
Indeed the two cycles agree on $V\times V$, and any difference
in $Y\times V$ is supported on the excluded source, already
treated above. Here the composition is proper over the target
since the family over $B$ is proper and $\iota$ is an isomorphism.

The product sign piece of $H^3(S)$ lies in Leray filtration one,
since the fibre $H^3$ has no such character. The base has
cohomological dimension one for local systems. Thus filtration
one identifies with $H^1(B,R^2)$, writing $R^2$ for the relative
cohomology sheaf. On its product sign summand only the tensor of
the two first cohomologies occurs. Relative correspondences act
here by their fibre maps, with the common base change $\iota$,
by functoriality of Leray for pullback, cup product and integration
on proper smooth fibres. The first divisor acts by an even multiple
of the first row-pair isomorphism and the second by an integral
multiple of the second, by the Jacobian calculation. Their action
on this summand is therefore an even multiple of the action of $J$.
The graph of $J$ itself agrees with the product of the two graphs
on the common open. Injectivity of restriction and $J^2=1$
finish the proof.
\end{proof}

This obstruction concerns products of two individually defined
divisors over the indicated base graph. It does not cover arbitrary
codimension-two cycles on the generic product of the four curves,
or correspondences with a different relation between the parameters.

\begin{remark}[Remaining descent questions]\label{rem:lat-open}
What remains open for this cover is integral algebraicity over $\QQ$.
\begin{enumerate}
\item Which of the six pairs in \cref{prop:r4boundary} is
$(\nu_W,\nu_U)$?
\item For $r'\ge2$, the module $\mathrm{Alg}^{a,b}$ itself. Already for $W^{\otimes4}$ the lattice
 $\Lambda^{4,0}$ contains $2^{k^W_4+k^W_5}\,\mathrm{Pf}_{\{1,2,3,4\}}$, which is not in
 $\mathrm{Alg}^{4,0}_{\mathrm{pair}}=4^{\nu_W}L^{4,0}$ unless $k^W_4=k^W_5=\nu_W$; whether such classes are
 algebraic with $\ZZ_2$-coefficients is an integral question of Tate type, not settled by the existence of the
 pairing cycles.
\end{enumerate}
Torsion classes are not considered. The same arguments do not evaluate the intersection number that governs
the denominator in \cite[Theorem~A]{SevenXV}.
\end{remark}

In the following variant $X$ denotes a new threefold, distinct from
the toric base in \cref{ss:setting}. A candidate application would be
a resolution of the double quotient by $\ker\chi$. The quotient map
has generic degree eight. That fact alone establishes neither a
morphism to a resolution nor the comparison required below.
Under the stated hypothesis a single integer governs the elementary
divisors on $X$.

\begin{hypothesis}[Comparison with a threefold $X$]\label{hyp:lat-X}
$X$ is a smooth, projective, geometrically irreducible threefold over $\QQ$, and $\Pi$ is a cycle of
codimension three on $X\times Y$ with integer coefficients, defined over $\QQ$, such that the map
\[
 t\colon H^3_{\et}(X_{\Qbar},\Ql)\to H^3_{\et}(Y_{\Qbar},\Ql)
\]
induced by $\Pi$ is injective with image $W_\ell\oplus U_\ell$ and satisfies
$\langle ta,tb\rangle_Y=8\,\langle a,b\rangle_X$ for the cup products of $Y$ and $X$.
\end{hypothesis}

Let $H_{X,\ell}=H^3_{\et}(X_{\Qbar},\Zl)/\text{torsion}$, with its perfect alternating cup product, let
$W_X=t^{-1}(W_\ell)$, $U_X=t^{-1}(U_\ell)$, $M_{W,X}=H_{X,\ell}\cap W_X$, $M_{U,X}=H_{X,\ell}\cap U_X$, and let
$t^\dagger$ be the adjoint of $t$, defined by $\langle ta,b\rangle_Y=\langle a,t^\dagger b\rangle_X$. Since
$\Pi$ has integer coefficients, $t(H_{X,\ell})\subset H_\ell$; since the cup product of $X$ is perfect,
$t^\dagger(H_\ell)\subset H_{X,\ell}$; and $t^\dagger t=8$.

\begin{proposition}[The double cover]\label{prop:lat-X}
Assume Hypotheses~\ref{hyp:lat-geom} and~\ref{hyp:lat-X}.
\begin{enumerate}
\item $H^3_{\et}(X_{\Qbar},\Ql)=W_X\oplus U_X$ is an orthogonal decomposition, and there is an integer
 $\kappa_X=\kappa_X(\ell)\ge0$ such that the elementary divisors of the form on $M_{W,X}$ are
 $1,1,1,1,\ell^{\kappa_X}$ and the elementary divisor of the form on $M_{U,X}$ is $\ell^{\kappa_X}$. Moreover
 $\ell^{\kappa_X}$ divides $2^8$; so $\kappa_X=0$ for odd $\ell$ and $\kappa_X\le8$ for $\ell=2$; and
 $\kappa_X=0$ if and only if $H_{X,\ell}=M_{W,X}\oplus M_{U,X}$.
\item The classes $2^8P_{W_X}$ and $2^8P_{U_X}$ of the inverse pairings of $W_X$ and $U_X$ are classes of
 elements of the Chow group of cycles of codimension three on $X\times X$ over $\QQ$, with integer
 coefficients.
\item For $a=2r_W$, $b=2r_U$ the lattice of integral invariant tensors in
 $M_{W,X}^{\otimes a}\otimes M_{U,X}^{\otimes b}$ has the basis
 $\ell^{\kappa_X(\mu_1(\mathsf{T})+r_U)}\,\Phi_{\mathsf{T}}\otimes\Phi_{\mathsf{T}'}$,
 $\mathsf{T}\in\mathcal{T}_5(r_W)$, $\mathsf{T}'\in\mathcal{T}_1(r_U)$, where $\mu_1(\mathsf{T})$ is the number of
 columns of $\mathsf{T}$; its index in the span of the products of pairing tensors is $\ell$ to the power
 $\kappa_X\bigl(n_UB_1(5,r_W)+n_Wn_Ur_U\bigr)$; and $2^{8r'}$ times any element of it is a combination with
 coefficients in $\Zl$ of classes of elements of the Chow group of $X^{2r'}$ over $\QQ$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The decomposition holds because $t$ is injective with image $W_\ell\oplus U_\ell$, and it is orthogonal
because $8\langle a,b\rangle_X=\langle ta,tb\rangle_Y=0$ for $a\in W_X$, $b\in U_X$. Let $\mathrm{pr}_W$ and
$\mathrm{pr}_U=1-\mathrm{pr}_W$ be the two projectors; they are self-adjoint. As in the proof of
\cref{lem:lat-MWU}(2), $M_{W,X}^\vee=\mathrm{pr}_W(H_{X,\ell})$ and $M_{U,X}^\vee=\mathrm{pr}_U(H_{X,\ell})$. The
kernel of the surjection $H_{X,\ell}\to M_{W,X}^\vee/M_{W,X}$ induced by $\mathrm{pr}_W$ consists of the $h$
with $\mathrm{pr}_Wh\in H_{X,\ell}$, equivalently $\mathrm{pr}_Uh=h-\mathrm{pr}_Wh\in H_{X,\ell}$; it is
$M_{W,X}\oplus M_{U,X}$, and it is also the kernel of the surjection onto $M_{U,X}^\vee/M_{U,X}$ induced by
$\mathrm{pr}_U$. Hence
\[
 M_{W,X}^\vee/M_{W,X}\ \cong\ H_{X,\ell}/(M_{W,X}\oplus M_{U,X})\ \cong\ M_{U,X}^\vee/M_{U,X}.
\]
By \cref{lem:lat-divisors} the group on the left is $\bigoplus_{i=1}^5(\ZZ/\ell^{k_i})^2$ and the group on the
right is $(\ZZ/\ell^{k})^2$, where $\ell^{k_i}$ and $\ell^k$ are the elementary divisors of the two forms. The
group on the right is generated by two elements, so at most one $k_i$ is positive; thus $k_1=\dots=k_4=0$, and
then $k_5=k$. This defines $\kappa_X=k$, and the last assertion of~(1) follows from the displayed
isomorphisms. For $a\in H^3_{\et}(X_{\Qbar},\Ql)$ one has $ta=e_-ta+e_+ta$ and
$t^\dagger(e_-ta)=t^\dagger t(\mathrm{pr}_Wa)=8\,\mathrm{pr}_Wa$, so
\begin{equation}\label{eq:lat-X}
 2^8\,\mathrm{pr}_W=t^\dagger\circ(32\,e_-)\circ t,\qquad2^8\,\mathrm{pr}_U=t^\dagger\circ(32\,e_+)\circ t .
\end{equation}
The right-hand sides preserve $H_{X,\ell}$, hence $2^8M_{W,X}^\vee\subset M_{W,X}$ and $\ell^{\kappa_X}$ divides
$2^8$.

(2) Let $\Pi^{\mathrm{t}}$ be the transpose of $\Pi$, a cycle on $Y\times X$, which induces $t^\dagger$ up to
sign. The composition of the three correspondences $\Pi$, $E_-$, $\Pi^{\mathrm{t}}$, in the order in which it
acts on the cohomology of $X$ by $\pm t^\dagger\circ E_-^*\circ t$, is an element of the Chow group of
$X\times X$ with integer coefficients, defined over $\QQ$; here $t$ denotes the map induced by $\Pi$ in every
degree. As $E_-^*$ is
zero outside degree three and equals $32e_-$ in degree three, this operator is zero outside degree three and
equals $\pm2^8\mathrm{pr}_W$ in degree three by \eqref{eq:lat-X}. The argument of \cref{lem:lat-cycle}(2) shows
that its class is $\pm2^8P_{W_X}$. The same holds for $U$.

(3) By (1) and \cref{thm:lat-index} for $M_{W,X}$, with $(k_1,\dots,k_5)=(0,0,0,0,\kappa_X)$, the multiplier of
$\mathsf{T}$ is $m_{\mathsf{T}}=\ell^{\kappa_X\mu_1(\mathsf{T})}$, because $m_j=\ell^{\kappa_X}$ for every
$j\ge1$; for $M_{U,X}$ it is $\ell^{\kappa_Xr_U}$. The basis and the index follow as in \cref{lem:lat-mixed},
using $\sum_{\mathsf{T}}\mu_1(\mathsf{T})=B_1(5,r_W)$. The last assertion follows from~(2) and from the fact
that integral invariant tensors have integral coordinates in the products of pairing tensors
(\cref{thm:lat-basis}(2)).
\end{proof}

\subsection{Machine verification}\label{ss:lat-verify}

The combinatorial statements of this section were tested by exact computation before being written down, and
the two theorems were checked on all small cases within reach. The verification is independent of the proofs:
it works with the full matrices of coordinates of the tensors $P_N$.

\begin{computation}\label{comp:lat-verify}
The script \file{verify_lattice.py} (Python with exact integer linear algebra; log in
\file{verify_lattice.log}: 467 checks, no failure) verifies the following, for the ranges indicated.
\begin{enumerate}
\item The number of elements of $\mathcal{N}_g(r)$ for $g\le5$, $r\le6$, against an independent count of
 oscillating tableaux~\cite{Sundaram,ChenDengDuStanleyYan}; the exact rank of the span of all $P_N$, which
 equals $\#\mathcal{N}_g(r)$, for fifteen pairs $(g,r)$ with $g\le4$ and $r\le5$; the Pfaffian
 relation at every word for $g\le3$; \cref{lem:lat-rainbow} on random sets; the straightening of
 \cref{prop:lat-straight} as an identity of tensors.
\item The failure of the colouring of \cref{rem:lat-depth}: for $r=g+1$ it exceeds $g$ on $1$ of the $14$
 elements of $\mathcal{N}_2(3)$, on $5$ of the $104$ elements of $\mathcal{N}_3(4)$, on $23$ of $944$ for $g=4$ and
 on $119$ of $10394$ for $g=5$; the height never exceeds $g$.
\item The unitriangularity of the matrix \eqref{eq:lat-minor} for all $g\le5$ and $r\le6$ (size up to $10394$).
\item For perfect forms, the saturation of $L_r$ at every prime (Hermite normal form with determinant one) in
 seven cases with $r\le5$.
\item The exact index $[L_r:\Lambda_r]$, computed from all the conditions \eqref{eq:lat-criterion} by Hermite
 normal forms, for $79$ sets of data $(g,\ell,k_1,\dots,k_g,r)$ with $g\le4$, $r\le5$, $\ell\in\{2,3\}$,
 including repeated elementary divisors; in every case it equals the value given by \eqref{eq:lat-index}.
 The explicit description of $\Lambda_2$ in \cref{cor:lat-cases}(3) is confirmed by enumeration of residues
 in five cases.
\item \Cref{lem:lat-count} and the hook length expressions of $n(g,r)$ and $B_i(g,r)$ for $g\le5$, $r\le6$,
 through the Robinson--Schensted correspondence applied to all matchings.
\item \Cref{thm:lat-index} for $(g,r)\in\{(1,3),(1,4),(2,2),(2,3),(2,4),(3,3),(3,4),(4,4)\}$ and several sets of
 elementary divisors: the coordinates of the $\Phi_{\mathsf{T}}$ are $0,\pm1$, their matrix in the basis $P_N$
 has determinant $\pm1$, the tensors $m_{\mathsf{T}}\Phi_{\mathsf{T}}$ are integral and independent modulo
 $\ell$. The triangularity on leading words used in \cref{prop:lat-indep} is checked for eleven pairs $(g,r)$ with
 $g,r\le5$. The script
 \file{probe_saturation.py} (log in \file{probe_saturation.log}) repeats the test of independence modulo $\ell$
 on leading words in $23$ cases with $g\le6$, of which $19$ have $r=5$ or $r=6$.
\item The comparison of \cref{rem:lat-colbound}: the bound \eqref{eq:lat-colbound} is an equality for $r\le5$
 and $g\le5$, and for $r=6$ it falls short of the index by $28$ for $g=2$, $(k_1,k_2)=(0,1)$, and by $112$ for
 $g=5$, $(k_i)=(0,1,3,7,15)$. The analogous bound from above obtained from Pfaffian monomials attached to
 partitions of a matching into families of mutually nested arcs is not exact either: for $r=6$, $g=4$ and
 $(k_i)=(0,1,2,3)$ it exceeds the index by $8$.
\end{enumerate}
In all these computations the number $\sum_{N\in\mathcal{N}_g(r)}\lambda_i(N)$, where $\lambda(N)$ is the shape
of the Robinson--Schensted tableau of the sequence of closings of $N$ in the order of the openings, was found
equal to $B_i(g,r)$ for $g\le5$ and $r\le6$; this is not used.
\end{computation}

\section{Transfer to an arbitrary number field}
\begin{corollary}\label{cor:tate}
Let $\ell$ be a prime with $h_\ell=1$, and let $a,b\ge0$ and $k$ be integers. The space of elements of
$(W_\ell^{\otimes a}\otimes U_\ell^{\otimes b})(k)$ fixed by an open subgroup of $\GQ$ is zero unless $a$ and $b$
are even and $k=\frac32(a+b)$; in that case it is the space of invariants of $\Sp(W_\ell)\times\SL(U_\ell)$,
spanned by the products of $\frac a2$ inverse pairings of $W_\ell$ and $\frac b2$ inverse pairings of $U_\ell$,
and all its elements are fixed by $\GQ$ and are classes of algebraic cycles on $Y^{a+b}$ defined over $\QQ$.
\end{corollary}
\begin{proof}
The eigenvalues of $F_p$ on $(W_\ell^{\otimes a}\otimes U_\ell^{\otimes b})(k)$ have absolute value
$p^{\frac32(a+b)-k}$, and an element fixed by an open subgroup is fixed by a power of $F_p$; so the space is zero
unless $k=\frac32(a+b)$, and then $a+b$ is even. By \cref{thm:B}, \cref{hyp:lat-mon} holds. By
\cref{lem:lat-tate} the space is then $(W_\ell^{\otimes a})^{\Sp(W_\ell)}\otimes(U_\ell^{\otimes b})^{\Sp(U_\ell)}$,
which is zero if $a$ or $b$ is odd, and all its elements are fixed by $\GQ$. By \cref{thm:lat-basis}(1) it is
spanned by the products of inverse pairings, and these are classes of algebraic cycles defined over $\QQ$, with
coefficients in $\ZZ[\frac12]$, by \cref{lem:lat-cycle}.
\end{proof}

\begin{corollary}\label{extension}
Let $M$ be a number field and put $G_M=\Gal(\overline M/M)$. At every odd $\ell$ for which $h_\ell=1$,
the integral cycle class map on $Y_M^m$ is onto the $G_M$-invariants
in every codimension. At two its cokernel is killed by eight.
\end{corollary}
\begin{proof}
By \cref{cor:allpowers} and its construction, the even boundary
generators and the generators in the middle slots are realised over
$K$. If a class is fixed by $G_M$, represent it over $MK$ by base
change. Push the cycle down to $M$. The sum of its conjugate classes
equals $[MK:M]$ times the original class. This index divides eight
since $K$ is obtained by adjoining three square roots. It is a unit
for odd $\ell$.
\end{proof}
\section{Scope and open questions}
For the fixed threefold, does every integral invariant over $\QQ$
at two come from a cycle over $\QQ$? Restriction followed by transfer
only gives an annihilator. The norm obstruction in \cref{thm:r5balanced}
concerns a specified source of cycles and gives no lower bound on
the cokernel of the full cycle map. Is there a correspondence over
one of the quartic fields in \cref{thm:quarticprojection} with the
prescribed odd coefficient in its middle action? Its existence would
improve the uniform bound from eight to four.

The pairing lattices are computed without deciding whether $h_\ell=1$
at every odd prime. Their identification with \emph{all} Tate classes
at such a prime uses that hypothesis. For the fixed tuple \eqref{eq:lift}, the
all-prime result of \cite[Corollary~13.1]{Ramification} supplies
this hypothesis via arithmetic tensor curve reciprocity. Indeed
the four ordered rows and the character projector defining
$W_\ell$ agree. The algebraic monodromy group there is
$\GSp_{10}$, so \cref{thm:B} gives $h_\ell=1$. With this external
input \cref{thm:E}(4) gives surjectivity over $\QQ$ for all odd
primes, on every power in every codimension. This comparison
does not alter the integral descent problem at two.

The geometric statements concern
the smooth separate-root cover $Y$. They do not address classes
contributed by a resolution of the singular double quotient.

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883832}{10.5281/zenodo.25883832}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
The trace tables are computed from the sums in \cref{ss:data}.
The directory \file{code/lattice} contains the pairing and saturation
checks. In \file{code/unified}, run \file{boundary.py} for the incidence
and involution matrices and \file{glued_check.py} for sample ranks of
the glued lattice. Additional descent calculations appear in
\file{code/r4} and \file{code/cycles}.
The checks in \cref{ss:lat-verify} use finite matrices.
The arbitrary-degree arguments precede those checks.
\section*{Provenance and verification}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting, computational tests and review. The accompanying archive
separates finite computations from proof dependencies. These arguments
have not been formally verified.

\end{document}